\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,65,110}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Jeffery Kline},pdftitle={A random orthogonal matrix is determined by about half of its entries}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\med}{\operatorname{median}}
\newcommand{\dd}{\mathrm d}
\newcommand{\op}{\mathrm{op}}
\newcommand{\av}[1]{\lvert #1\rvert_2}
\newcommand{\ip}[2]{\langle #1,#2\rangle_n}
\newcommand{\pto}{\xrightarrow{\ \mathbb P\ }}
\newcommand{\orb}{\mathcal O_S}
\newcommand{\Gr}{\mathcal G}
\newcommand{\cov}{\mathcal N}
\newcommand{\miss}{\mathcal M}

\newcommand{\one}{\mathbf 1}
\title{\vspace{-2em}\bfseries A random orthogonal matrix is determined\\ by about half of its entries}
\author{Jeffery Kline}
\date{December 27, 2026\\[3pt]\small Version 1.1.0\quad\href{https://doi.org/10.5281/zenodo.25682922}{doi:10.5281/zenodo.25682922}\\[2pt]First public release and DOI: December 26, 2026 (UTC)}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\begin{document}
\maketitle
\begin{abstract}
An orthogonal matrix of order $n$ has $n^2$ entries but only $n(n-1)/2$ degrees of freedom, so about half of its entries should determine the rest. We prove this for a uniformly random orthogonal matrix and a random set of its entries. We then answer the same question for matrices with any prescribed singular values and uniformly random singular vectors. There are two answers, one for approximate recovery and one for exact recovery.

For approximation, let the singular values $s_i$ be bounded, suppose that the $2n$ numbers $\pm s_i$ have a limiting distribution, and let $w_1,w_2,\dots$ be the masses of its atoms. If a fraction $b$ of the entries is revealed, the matrix can be recovered with vanishing average error when $b\ge d=1-\sum_j w_j^2$, and it cannot when $b<d$. At or above $d$, a polynomial-time algorithm succeeds without being told the singular values, even if a vanishing fraction of the revealed entries is corrupted. Below $d$, about $(d-b)\,n^2\log_2(1/\varepsilon)$ further bits are necessary and sufficient to describe the matrix to accuracy $\varepsilon$. The number $d$ is Voiculescu's free entropy dimension, which He, Chen, Ma, Zhang and Yuan recently found in matrix denoising.

Exact recovery depends on which singular values are equal, however close the others are. Let $D$ be the dimension of the set of matrices with the prescribed singular values. From fewer than $D$ entries, no method recovers the matrix exactly with positive probability. For each fixed $\delta>0$, a random set of $D+\delta n^2$ entries determines it uniquely with probability tending to one. This proof gives no efficient algorithm. A second proof does if the singular values are bounded, the nonzero ones are bounded away from zero, and any two different ones are a fixed distance apart. Then a polynomial-time algorithm, which is not told the singular values, recovers the matrix to any desired accuracy from $D+\delta n^2$ random entries, again with probability tending to one. This second result assumes a recent theorem of Blanchi; for orthogonal matrices an earlier theorem of Jiang and Xu is enough. The approximate threshold is the same for random Gaussian measurements of a fixed matrix, in the worst case over its singular vectors. For random entries, uniqueness from $D+\delta n^2$ entries and the two impossibility results, below $D$ and below $d$, are also proved in Lean~4.
\end{abstract}

\section{Two ways to count}\label{sec:intro}

Take a uniformly random orthogonal matrix of order $n$ and reveal a random set of its entries. The matrix has $n^2$ entries and $n(n-1)/2$ degrees of freedom, so one may hope that slightly more than half of the entries determine the others. We show that they do, that a polynomial-time algorithm then finds the matrix up to a vanishing average error, and that no method can do either with a smaller fraction. Under a hypothesis on random compressions of projections, supplied by recent preprints, the exact matrix can be found in polynomial time as well. We can also say how much is missing below one half. If 40\% of the entries are revealed, then about $\frac1{10}n^2\log_2(1/\eps)$ further bits are needed to describe the matrix to accuracy $\eps$, and that many suffice.

Counting degrees of freedom is the usual guide to how many entries a structured matrix needs. For matrices of low rank it gives the benchmark against which the methods of Cand\`es and Recht \cite{CR} and Cand\`es and Tao \cite{CT} are measured. In this paper the constraint is the whole list of singular values. This covers orthogonal matrices, partial isometries, and matrices of a given rank with any profile of positive singular values. The left and right singular vectors are independent and uniformly random, except in the results that treat fixed matrices (Theorems~\ref{th:convex}, \ref{th:gauss} and~\ref{th:isolated} and their corollaries). For random singular vectors we find that a count of dimensions is right, but that there are two counts, and they can differ.

\subsection{One list of numbers}

Let $S=\diag(s_1,\dots,s_n)$ with $s_i\ge0$, let $U$ and $V$ be independent uniformly random (Haar) matrices in the orthogonal group $O(n)$, and put
\[
 X=USV^\top,\qquad N=n^2 .
\]
A set $\Omega$ of $m$ entries, chosen uniformly and independently of $X$, is revealed. We measure errors by $\av Z=\|Z\|_F/\sqrt n$. Since $\av X^2$ is the mean of the $s_i^2$, an error $\av{\widehat X-X}$ that tends to zero is small on the scale of the matrix itself.

Both counts come from one list. If the $i$th and $j$th singular vectors are rotated into each other, on the left and on the right, then $X$ moves at speeds
\begin{equation}\label{speeds}
 \frac{s_i+s_j}{\sqrt2}\quad\text{and}\quad\frac{|s_i-s_j|}{\sqrt2},\qquad 1\le i<j\le n,
\end{equation}
according to the sense of the two rotations. Let $\lambda_1\ge\lambda_2\ge\dots\ge\lambda_N$ be these $n(n-1)$ numbers in decreasing order, followed by $n$ zeros. A rotation of speed zero does not change $X$, and a rotation of very small speed changes it very little. The first kind matters for exact recovery and the second for approximation.

The \emph{exact count} is the number of nonzero speeds. If $z$ of the singular values are zero and the distinct positive ones have multiplicities $m_1,m_2,\dots$, it equals
\begin{equation}\label{D}
 D=\#\{j:\lambda_j>0\}=n(n-1)-z(z-1)-\tfrac12\sum_j m_j(m_j-1).
\end{equation}
This is the dimension of the set $\orb=\{USV^\top:U,V\in O(n)\}$ of all matrices with the given singular values.

The \emph{approximate count} is the fraction of speeds that stay away from zero as $n$ grows. Suppose that the $2n$ signed singular values have a limiting distribution,
\begin{equation}\label{law}
 \nu_n=\frac1{2n}\sum_{i=1}^n(\delta_{s_i}+\delta_{-s_i})\Longrightarrow\nu .
\end{equation}
Then the fraction of speeds above $t$, as first $n\to\infty$ and then $t\to0$, tends to
\begin{equation}\label{d}
 d(\nu)=1-\sum_x\nu(\{x\})^2 ,
\end{equation}
where the sum runs over the atoms of $\nu$ (Lemma~\ref{counts}). A positive singular value shared by a proportion $w$ of the list contributes two atoms of mass $w/2$, and zero contributes one. The number $d(\nu)$ is the free entropy dimension of a single self-adjoint variable with law $\nu$ \cite{V,Sh}.

The two counts agree when nearly equal singular values are exactly equal, and they differ when distinct singular values merge in the limit.
\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
Singular values & Approximate, $d(\nu)$ & Exact, $\lim D/n^2$\\ \midrule
All equal to $1$ (orthogonal matrices) & $1/2$ & $1/2$\\
Half equal to $1$, half zero & $5/8$ & $5/8$\\
Half of the form $1+i/n^2$, half zero & $5/8$ & $3/4$\\
Half spread over an interval, half zero & $3/4$ & $3/4$\\
All distinct and spread over an interval & $1$ & $1$\\
A proportion $a$ equal to $1$, the rest zero & $2a-\frac32a^2$ & $2a-\frac32a^2$\\
\bottomrule
\end{tabular}
\end{center}
In the third row the positive singular values differ by multiples of $1/n^2$. That is too little to matter for approximation, but it costs a further eighth of the entries if the matrix must be found exactly.

\subsection{Results}

Our first theorem says that $d(\nu)$ is the threshold for approximate recovery. Algorithms are measured in real arithmetic operations, with square roots and singular value decompositions allowed. Below the threshold there is no restriction on computation.

\begin{theorem}[Approximate recovery]\label{th:approx}
Let $0\le s_i\le L$ for a fixed $L$, let $\nu_n\Rightarrow\nu$ and let $m/N\to b$.
\begin{enumerate}
\item[(a)] If $b\ge d(\nu)$, then a randomized polynomial-time algorithm that receives only $n$, $\Omega$ and the revealed values returns $\widehat X$ with $\av{\widehat X-X}\to0$ in probability. The same algorithm serves all $S$, $L$ and $b$. The conclusion still holds if the revealed values $X_{ij}$ are replaced by numbers $Y_{ij}$ for which
\begin{equation}\label{corr}
 h_n=\frac1{m\vee1}\sum_{(i,j)\in\Omega}\min\{1,\,n(Y_{ij}-X_{ij})^2\}\longrightarrow0\quad\text{in probability.}
\end{equation}
The changes may depend on $X$, on $\Omega$ and on the random choices of the algorithm.
\item[(b)] If $b<d(\nu)$, then there is $\eps>0$ such that
\[
 \sup_{\widehat X}\ \PP\{\av{\widehat X-X}\le\eps\}\longrightarrow0 .
\]
The supremum is over all measurable functions of $S$, $\Omega$, the revealed entries of $X$ and an independent random seed.
\end{enumerate}
\end{theorem}

The entries of $X$ have size of order $n^{-1/2}$, which explains the factor $n$ in \eqref{corr}. The condition allows a vanishing fraction of the revealed values to be replaced by arbitrary numbers and the others to carry noise that is small relative to $X$. It cannot be relaxed to a fixed positive fraction of replacements, which defeats every method even when all entries are revealed (Proposition~\ref{wipe}). If $\nu_n$ has several limit points, vanishing error is possible exactly when $b\ge d(\nu)$ for each of them.

Below the threshold one can ask how much the revealed entries leave open. Suppose that an encoder sees $X$ and may send a message to a decoder who holds the revealed entries. Theorem~\ref{th:approx}(b) says that with no message the decoder fails. The next theorem gives the length of the message that is needed.

\begin{theorem}[Missing information]\label{th:bits}
In the setting of Theorem~\ref{th:approx}, let the revealed values be exact and fix an allowed failure probability in $(0,1)$. The least number of bits that lets a decoder who knows $S$, $\Omega$ and the revealed entries return $\widehat X$ with $\av{\widehat X-X}\le\eps$ is
\[
 \bigl[(d(\nu)-b)_++o(1)\bigr]\,n^2\log_2(1/\eps),
\]
where first $n\to\infty$ and then $\eps\to0$. The encoder need not know which entries were revealed. Knowing them does not change the leading term.
\end{theorem}

Thus each revealed entry is worth $\log_2(1/\eps)$ bits, to leading order, until the supply of $d(\nu)n^2$ such amounts is used up. Theorem~\ref{joint} is a sharper statement in which $\eps$ may depend on $n$. It counts the missing bits as $\sum_{j>m}\log_2\max(1,\lambda_j/\eps)$, so the list \eqref{speeds} measures the missing information, to leading order, at every resolution that tends to zero. It also shows that the logarithm of the covering number of the set of matrices consistent with the data has the same leading term.

For exact recovery the closeness of distinct singular values no longer matters.

\begin{theorem}[Exact recovery]\label{th:exact}
For each $n$ let $S$ be any nonnegative diagonal matrix, with no bound on its entries, and let $D$ be the exact count \eqref{D}.
\begin{enumerate}
\item[(a)] If $m<D$, then every measurable function of $S$, $\Omega$, the revealed entries and an independent random seed equals $X$ with probability zero.
\item[(b)] Fix $\delta>0$ and let $m\ge D+\delta n^2$. Then, with probability tending to one, $X$ is the only matrix with singular values $s_1,\dots,s_n$ that has the revealed entries.
\end{enumerate}
\end{theorem}

For $S=I$ the theorem says that a random orthogonal matrix is determined, among all orthogonal matrices, by a random set of slightly more than half of its entries. Part (b) concerns uniqueness. It does not provide an efficient way to find $X$, and it says nothing about stability when the data are inexact. If we assume a recent theorem of Blanchi \cite[Theorem 1.1]{Bl}, an efficient way exists when the singular values are bounded, distinct ones stay apart, and the nonzero ones stay away from zero. It does not need to know them, and it does not need random singular vectors either. The matrix may be fixed, as long as its singular vectors are spread evenly over the coordinates.

To say what this means, let $u_i$ and $v_i$ be the columns of $U$ and $V$ in a singular value decomposition $X=USV^\top$. For a singular value $s$ of multiplicity $m_s$ let $P_s$ be the sum of $u_iu_i^\top$, $Q_s$ the sum of $v_iv_i^\top$ and $\Psi_s$ the sum of $u_iv_i^\top$ over all $i$ with $s_i=s$. The projections $P_s$ and $Q_s$ and, for $s>0$, the matrix $\Psi_s$ depend only on $X$. We call the singular vectors of $X$ \emph{evenly spread} with constants $C$ and $\mu$ if for every singular value $s$ the matrices
\begin{equation}\label{spreadmat}
 P_s-\frac{m_s}nI,\qquad Q_s-\frac{m_s}nI\qquad\text{and, if }s>0,\quad\Psi_s
\end{equation}
have two properties. No entry exceeds $\mu/\sqrt n$ in absolute value, and the fourth powers of the entries in each row and in each column add up to at most $C/n$. Both hold with $\mu=c$ and $C=c^2$ if no entry of these matrices exceeds $c/\sqrt n$, because their rows and columns have length at most one. Random singular vectors are evenly spread with probability tending to one, for $C=16$ and $\mu$ of order $\sqrt{\log n}$, if the singular values are bounded, distinct ones stay apart, and the nonzero ones stay away from zero (Lemma~\ref{flat}).

\begin{theorem}[Exact recovery in polynomial time]\label{th:convex}
Fix $L,\delta,C>0$ and numbers $\mu_n=n^{o(1)}$. For each $n$ let $X$ be a fixed matrix with singular values $s_i\le L$ such that any two distinct numbers among $0,s_1,\dots,s_n$ differ by at least $\delta$, and suppose that its singular vectors are evenly spread with constants $C$ and $\mu_n$. Let $m\ge D+\delta n^2$. Assume \cite[Theorem 1.1]{Bl}. There is a randomized algorithm that receives only $n$, $\Omega$, the revealed entries and a number $\eps\in(0,1)$, takes time polynomial in $n$ and $\log(1/\eps)$, and has the following property. With probability tending to one, for every $\eps\in(0,1)$ the matrix it returns is within $\eps$ of $X$ in Frobenius norm. The same algorithm serves all $X$, $L$, $\delta$, $C$ and $\mu_n$, and for given $L$, $\delta$, $C$ and $\mu_n$ the convergence is uniform in $X$ and $m$.

The same holds if the singular vectors are random, that is, if $X=USV^\top$ with independent Haar matrices $U$ and $V$.
\end{theorem}

The matrix is fixed before the positions are drawn. The theorem does not say that one set of positions serves all matrices at once. The cost is logarithmic in the accuracy, and one set of random choices serves all accuracies.

A random orthogonal matrix can thus be found from any fixed fraction of its entries above one half, and so can every orthogonal matrix whose entries are at most $c/\sqrt n$ for a fixed $c$. A Hadamard matrix divided by $\sqrt n$ is an example. The algorithm is not told that the matrix is orthogonal. For Hadamard matrices one can do better by using that the entries are signs. Kline \cite{HR} recovers each of them in polynomial time from $42.5\%$ of its entries. Without regard to computing time, a random set of order $n^2/\log n$ entries determines each of them among all Hadamard matrices, with probability tending to one \cite[Theorem 1.1]{LC}. A random partial isometry of rank $n/2$ is found from any fixed fraction above $5/8$, and so are explicit ones built from Walsh matrices (Section~\ref{sec:spread}). By Theorem~\ref{th:exact}(a) the count $D$ cannot be lowered for the class of matrices in the theorem, even for a method that knows the singular values, because by Lemma~\ref{flat} a matrix with random singular vectors belongs to it with probability tending to one, if $C\ge16$ and $\mu_n$ is at least a suitable multiple of $\sqrt{\log n}$. Some condition on the singular vectors is needed. If $X$ is diagonal with entries $\pm1$ on the diagonal, then the revealed entries say nothing about the signs of the diagonal entries that are missing.

Theorem~\ref{th:isolated} is more general. It allows some singular values to be close to each other and gives credit only for the multiplicities of the others. In particular, a matrix of unknown rank about $an$ can be found from any fixed fraction above $a(2-a)$ if its positive singular values are bounded and stay away from zero and its singular vectors satisfy a similar condition (Corollary~\ref{unknownrank}). The cited theorem of Blanchi, on random compressions of projections, is a recent preprint, and we use it as a hypothesis. For orthogonal matrices an earlier theorem of Jiang and Xu \cite[Theorem 4.1]{JX}, also a preprint, is enough. Nothing else in the paper depends on either.

The threshold $d(\nu)$ is not special to entries. It is the same when the data are independent Gaussian linear measurements. At or above it one algorithm recovers every fixed matrix approximately, whatever its singular vectors. Below it every method fails for some matrix with the given singular values.

\begin{theorem}[Gaussian measurements]\label{th:gauss}
Let $X$ be a deterministic $n\times n$ matrix with singular values $s_i\in[0,L]$, let $\nu_n\Rightarrow\nu$, and let $B$ be an $m\times N$ matrix of independent $N(0,1/N)$ entries, with $m\le N$ and $m/N\to b$. The data are $B$ and $y=B\operatorname{vec}(X)+e$.
\begin{enumerate}
\item[(a)] If $b\ge d(\nu)$, then one polynomial-time algorithm, which receives only $n$, $B$ and $y$, returns $\widehat X$ with $\av{\widehat X-X}\to0$ in probability whenever $\frac1{m\vee1}\sum_i\min\{1,ne_i^2\}\to0$ in probability. The errors $e$ may depend on $X$ and $B$.
\item[(b)] If $b<d(\nu)$, then there is $\eps>0$ such that, even with $e=0$ and $S$ known,
\[
 \sup_{\widehat X}\ \inf_{X\in\orb}\ \PP\{\av{\widehat X-X}\le\eps\}\longrightarrow0 .
\]
The same holds if the infimum is replaced by the average over independent Haar singular vectors.
\end{enumerate}
\end{theorem}

\subsection{Earlier work}\label{sec:prior}

The formula \eqref{d} has a history. Voiculescu introduced free entropy dimension, and the expression for one variable is classical \cite{V,Sh}. He, Chen, Ma, Zhang and Yuan \cite[Theorem 2]{He} showed in November 2026 that it governs the denoising of large matrices: as the noise tends to zero, the least mean squared error of a denoiser that acts on singular values, divided by the noise variance, tends to $d(\nu)$. They gave a rectangular version as well, assumed that the limiting law has no singular continuous part, and observed that for a repeated singular value the formula agrees with the dimension of the orbit. They also proved that the ratio increases strictly as the noise decreases, so it stays below $d(\nu)$ at every positive noise level. That inequality is what makes our algorithm work at the threshold. We give a different proof that covers every law (Lemma~\ref{room}). When the singular values are known and the data are exact, the positive halves of Theorems~\ref{th:approx} and~\ref{th:gauss} appear to be within reach of existing theorems, by combining \cite{He} with the equivalence theorem of Kline \cite[Theorem 2]{GE} for entries and with that of Berthier, Montanari and Nguyen \cite[Theorem 14]{BMN} for Gaussian measurements. We have not carried out these derivations. The proofs here also handle unknown singular values and corrupted data. In the literature we searched we found no earlier version of the negative halves or of Theorems~\ref{th:bits}, \ref{th:exact} and~\ref{th:convex}. One case of Theorem~\ref{th:bits} has a known relative. When nothing is revealed, it gives the metric entropy of the set of matrices with the given singular values. For self-adjoint matrices the corresponding count follows from the formula for one variable and the description of free entropy dimension by packing numbers, due to Jung \cite{Jung} (see \cite[Section 3.3]{Sh}).

For matrices of given rank, dimension counts have a longer record. A square matrix of rank $an$ has about $a(2-a)n^2$ degrees of freedom. Eldar, Needell and Plan \cite[Theorem 2.2]{ENP} proved that rank minimization, without regard to computing time, recovers a fixed matrix of rank $r$ from $2nr-r^2+1$ random linear measurements. Riegler, Stotz and B\"olcskei \cite{RSB}, later with Koliander \cite{RKSB}, extended such results to general notions of dimension and to other linear measurements. Romanov and Gavish \cite[p.~16]{RG} gave an iterative method whose observed performance is close to the count, and conjectured that the count is asymptotically tight. For random entries, Tanner and Wei \cite{TW} observed in simulations that iterative hard thresholding, which is told the rank, succeeds close to the count. Vu, Chunikhina and Raich \cite{VCR} predicted the rate at which a method of this kind converges near the solution, at every fixed fraction above $a(2-a)$, and Blanchi \cite[Corollary 7.3]{Bl} proved the prediction for random singular vectors. These rates are local. They assume a starting point close to $X$. Theorem~\ref{th:gauss} shows that, for square Gaussian problems with bounded singular values, the fraction $a(2-a)$ is attained in polynomial time with vanishing error and cannot be improved in the worst case (Corollary~\ref{rankcount}). Their conjecture on denoising is not addressed. For minimization of the nuclear norm the threshold is strictly larger. It was located by Amelunxen, Lotz, McCoy and Tropp \cite{ALMT} for Gaussian measurements and by Kline \cite{MC} for random entries of a matrix with random singular vectors. In \cite{MC} success above the threshold assumes a theorem of Blanchi \cite[Theorem 7.1]{Bl}, and failure below it does not. Kline \cite[Theorem 4]{MC} also added a linear term, computed from the sample, to the nuclear norm, and so recovered matrices of rank $an$ exactly from any fixed fraction above $a(2-a)$, for $a\ge\frac12$ and positive singular values close to a known common value, also under a theorem of Blanchi. Theorem~\ref{th:convex} builds on that method. Its convex functions have a corner at every repeated singular value, not only at zero, and this lowers the count from $a(2-a)n^2$ to $D$. The list of programs and the selection among their solutions remove the need to know the singular values.

For fixed matrices, a condition on the singular vectors like ours goes back to Cand\`es and Tao \cite{CT}, who called it strong incoherence. When the multiplicity of $s$ is proportional to $n$, our bound on the entries of the matrices \eqref{spreadmat} is their condition with a parameter $n^{o(1)}$, imposed on each singular value separately. The bound on fourth powers is an addition that we need for exact recovery. Under strong incoherence Kline \cite{SI} located the threshold of nuclear-norm minimization for fixed matrices of rank proportional to $n$. The proof of success above it uses \cite[Theorem 1.1]{Bl}. The threshold is the same as for random singular vectors and lies above $a(2-a)$. That matrices with little or no randomness can act like random ones is also known for other algorithms. Dudeja, Lu and Sen \cite{DLS} proved it for approximate message passing with semi-random matrices, Dudeja, Sen and Lu \cite{DSL} for regularized linear regression with nearly deterministic ones, and Gorini, Jones, Kunisky and Pesenti \cite{GJKP} determined the limiting dynamics of first-order methods on variants of the Walsh--Hadamard and discrete sine and cosine transforms. There the matrix is given and acts on vectors. Here the matrix is unknown, and the algorithm sees a random part of its entries.

Statistical physics has predicted thresholds of the same kind. Kabashima and coauthors \cite{Kab} studied completion with Gaussian factors by an approximation that is known not to be exact when the rank is proportional to the dimension \cite{MKMZ}. Maillard et al.\ \cite{Ma} and Erba et al.\ \cite{BSR} derived noiseless recovery thresholds for related measurement models, and those match a count of degrees of freedom. Xu et al.\ \cite{Xu} proved formulas for the optimal error in matrix sensing at each fixed positive noise level, under assumptions on the prior and on the measurements that single entries do not satisfy.

Theorem~\ref{th:bits} belongs to a line of work that measures the complexity of a source by the bits needed at high resolution. Rate-distortion dimension \cite{KD,Rez} makes this precise for general sources, information dimension plays the same role in compressed sensing \cite{WV,DJM}, and Jalali and Maleki \cite{JM} connect compression to recovery from linear measurements. Vishwanath \cite{Vish} viewed completion as communication over an erasure channel. Side information at the decoder, and the binning argument that exploits it, go back to Wyner and Ziv \cite{WZ}. Covering numbers of homogeneous spaces were studied by Szarek \cite{Sz}. What is measured here is the information that remains after one sample of proportional size has been seen.

Theorem~\ref{th:exact} has relatives in rigidity theory, where the question is whether local uniqueness of a framework implies global uniqueness. Singer and Cucuringu \cite{SC} and Kir\'aly, Theran and Tomioka \cite{KTT} brought these ideas to low-rank completion. Tanigawa \cite{Tan} proved that a framework which stays rigid after the deletion of any vertex is globally rigid. Jackson, Jord\'an and Tanigawa \cite{JJT} studied unique completion at low rank, and Garamv\"olgyi, Jackson, Jord\'an and Vill\'anyi \cite{GJJV} conjectured a deletion criterion for skew-symmetric matrices, for which Mausberg \cite[deletion chapter]{Maus} gives a proof together with a symmetric version. Mausberg \cite[Section 58.6]{Maus} also finds, for ranks proportional to the order, the exact number of random entries at which a generic matrix of given rank becomes uniquely completable. Cruickshank, Mohammadi, Nixon and Tanigawa \cite{CMNT} treat general polynomial measurements of points. In all of these the constraint is a rank or a distance. Our proof also passes from local uniqueness after a deletion to global uniqueness, but the constraint is the full list of singular values, and the global step is a new argument with two rotations.

Five methods are taken from earlier work and are credited where they are used. The first is the design of the iteration in Section~\ref{sec:algo}, which alternates a refill of the revealed entries with a spectral filter whose error is uncorrelated with the noise that it receives. It has the form of the algorithm that Xue, Yuan, Ma and Ma \cite[Algorithm 1]{XYMM} proposed for affine rank minimization and for completion, and He et al.\ \cite[Section III-B]{He} make the same correction to their filter. For completion Xue et al.\ reported that the Gaussian prediction of the error is not accurate. For the filters used here, and for random singular vectors, Lemma~\ref{transfer} proves such a prediction in the limit. The analysis of an iteration that reuses the same random entries follows Kline \cite{MC}, and so does the correction of an approximate certificate with entries that were held back. The step from random to fixed singular vectors extends path estimates of Kline \cite{SI}. The deletion of coordinates one at a time follows Blanchi \cite{Bl}. These comparisons are limited to the sources we searched.

\subsection{How the proofs work}

The negative halves of Theorems~\ref{th:approx}, \ref{th:bits} and~\ref{th:gauss} rest on one estimate. Suppose that a decoder, from the revealed entries, writes down a list of $K$ candidate matrices. We bound the probability that some candidate lies within $\eps$ of $X$. The matrices near a candidate come from a thin tube in the group of singular vectors, whose thickness in each direction is $\eps$ divided by the speed of that direction. A change of variables converts the size of the tube into a probability, provided that the revealed entries respond to most of the fast directions. They do, because a random set of coordinates captures a fixed subspace evenly (Lemma~\ref{pivots}). With $K=1$ the estimate gives Theorem~\ref{th:approx}(b) and Theorem~\ref{th:gauss}(b). With $K=2^{\text{bits}}$ it gives the lower bound in Theorem~\ref{th:bits}. The matching upper bound counts the points of a net that agree with the data and sends a random label that singles out the right one.

For exact recovery we first show that the revealed entries determine $X$ locally, and that this remains true for the rest of the matrix when any two rows or any two columns are deleted. Suppose that $Y$ is another matrix with the same data and the same singular values. Rotate two rows of $X$ by an angle $\theta$ and two columns by an angle $\phi$, and follow $Y$ along. Outside the rotated rows $Y$ cannot respond to $\theta$, and outside the rotated columns it cannot respond to $\phi$. Since the sum of squares of all entries is fixed, comparing Fourier coefficients in the two angles leaves few possibilities for each missing entry of $Y$. It equals the corresponding entry of $X$, or the entry at the opposite corner of a rectangle, up to sign. A second rectangle and a trace identity leave only $Y=X$.

The algorithm alternates two steps, a filter applied to the singular values and a refill of the revealed entries. The same entries are used at every step, so the error could become correlated with the data. Following \cite{XYMM,He}, we choose the filter so that its error is uncorrelated with the current noise. Then the iteration behaves as if the noise were fresh each time. If it uses a fraction $\beta$ of the entries, the error shrinks by a constant factor exactly when the filter removes more than a fraction $1-\beta$ of the noise. The strict inequality mentioned above says that this is possible at every positive noise level when $b\ge d(\nu)$ and $\beta$ is close enough to $b$. The algorithm does not know which filter to use. It tries a growing list of programs, checks each against held-out entries, and combines the results by projecting onto balls.

To find $X$ exactly we minimize a convex function that has a corner at each repeated singular value. The sum of the $r$ largest singular values has such a corner when $r$ falls inside a block of equal ones. A function of this kind charges at first order for the changes of $X$ that are normal to $\orb$, apart from one direction for each block. Above the threshold there are fewer missing entries than normal directions, so no change of the missing entries can avoid the charge. A linear term must cancel the first-order effect in the other directions. The iteration gives an approximation to this term, and entries held back from the iteration are used, in three rounds, to show that a normal direction absorbs the remaining error exactly.

The right numbers $r$ and the right iteration depend on the singular values, which are not known. The algorithm tries a growing list of guesses, and one of the resulting programs has the solution $X$. To recognize it, the algorithm first discards every solution that fails on a second set of held-back entries. The others differ from $X$ in few positions. Such a change destroys part of every large multiplicity, because the singular vectors of $X$ are spread over all coordinates. So among the remaining solutions $X$ is the one that has all the large multiplicities.

In this last part $X$ is a fixed matrix, while the iteration was analyzed for random singular vectors. To pass from one to the other we write the entries of the iterates as sums over paths of matrix entries. If the singular vectors are evenly spread, these sums depend on them only through traces, up to a small error, and the traces are determined by the singular values. So the iteration does the same on $X$ as on a random matrix with the same singular values, row by row.

Section~\ref{sec:geometry} develops the geometry of the list \eqref{speeds}. Section~\ref{sec:bits} proves Theorem~\ref{th:bits} and the negative halves of Theorems~\ref{th:approx} and~\ref{th:gauss}. Section~\ref{sec:exact} proves Theorem~\ref{th:exact}. Section~\ref{sec:algo} gives the algorithm for entries and Section~\ref{sec:gauss} the one for Gaussian measurements. Section~\ref{sec:convex} proves Theorem~\ref{th:convex}, and Section~\ref{sec:open} lists open questions. Four longer arguments are in the appendices. Constants written $C$ or $c$ may change from line to line, and all limits are as $n\to\infty$ unless we say otherwise.

\section{The geometry of a list of singular values}\label{sec:geometry}

This section turns the list of speeds \eqref{speeds} into estimates. We first derive the list and the two counts. We then find how many balls of a given radius cover the set $\orb$, and how the revealed entries see the directions in which $X$ can move.

\subsection{Speeds and counts}

Write $\Gr=O(n)\times O(n)$ with the product Frobenius metric, let $D_0=n(n-1)$ be its dimension, and let $F(U,V)=USV^\top$. The normalized volume on $\Gr$ is the product of the Haar probabilities. A tangent vector at $(U,V)$ has the form $(UA,VB)$ with $A,B$ skew-symmetric, and
\begin{equation}\label{diff}
 \dd F_{(U,V)}(UA,VB)=U\,T(A,B)\,V^\top,\qquad T(A,B)=AS-SB .
\end{equation}
For $i<j$ use the unit skew matrix $(e_ie_j^\top-e_je_i^\top)/\sqrt2$ in each factor and the output entries $(i,j)$ and $(j,i)$. In these coordinates $T$ has the block
\[
 \frac1{\sqrt2}\begin{pmatrix}s_j&-s_i\\-s_i&s_j\end{pmatrix},
\]
whose singular values are the two numbers in \eqref{speeds}. Thus $\lambda_1,\dots,\lambda_{D_0}$ are the singular values of $\dd F$ at every point of $\Gr$.

\begin{lemma}[The two counts]\label{counts}
The set $\orb$ is a compact real analytic manifold of dimension $D=\#\{j:\lambda_j>0\}$, given by \eqref{D}. If the $s_i$ are bounded and $\nu_n\Rightarrow\nu$, then the empirical law of $\lambda_1,\dots,\lambda_N$ converges weakly to a law $\kappa$ with $\kappa((0,\infty))=d(\nu)$.
\end{lemma}
\begin{proof}
The set $\orb$ is an orbit of the compact group $\Gr$, so it is a compact analytic manifold whose dimension is the rank of $\dd F$. A sum $s_i+s_j$ vanishes only if both terms are zero, which happens for $z(z-1)/2$ pairs. A difference vanishes for these pairs and for the $\frac12\sum_jm_j(m_j-1)$ pairs of equal positive values. This gives \eqref{D}.

Let $\mu$ be the law of $|x|$ under $\nu$, and let $s,t$ be independent with law $\mu$. The $n$ appended zeros and the omitted diagonal pairs change averages by $O(1/n)$, so the empirical law tends to
\[
 \kappa=\tfrac12\,\mathcal L\bigl(|s-t|/\sqrt2\bigr)+\tfrac12\,\mathcal L\bigl((s+t)/\sqrt2\bigr).
\]
Its mass away from zero is $1-\mu(\{0\})^2-\frac12\sum_{x>0}\mu(\{x\})^2$. Since $\nu$ is symmetric, each $x>0$ gives two atoms $\nu(\{\pm x\})=\mu(\{x\})/2$, and the expression equals $1-\sum_x\nu(\{x\})^2$.
\end{proof}

\subsection{Volume and covering}

For the rest of this section and the next, $0\le s_i\le L$ with $L$ fixed, and $C$ depends only on $L$ unless we say otherwise. Put $\Lambda=\max(2,\sqrt2L)$, which bounds every speed. For $t>0$ let
\[
 \ell_t(x)=\log_2\max(1,x/t),\qquad
 \Phi(t)=\sum_{j=1}^N\ell_t(\lambda_j),\qquad
 \Phi_m(t)=\sum_{j=1}^m\ell_t(\lambda_j).
\]
The number $\ell_t(\lambda_j)$ is the cost in bits of fixing the $j$th direction at resolution $t$. The next lemma confirms that $\Phi(t)$ is the cost of describing a point of $\orb$, up to $O(N)$ bits. We write $\cov_t(E)$ for the least number of closed balls of radius $t$ in the norm $\av\cdot$ that cover $E$, with centers anywhere in the ambient space. For vectors $y$ of measurements we use the same normalization, $\|y\|/\sqrt n$.

\begin{lemma}[Volume and covering]\label{orbit}
For $0<t\le\Lambda$,
\begin{align}
 C^{-N}2^{-\Phi(t)}&\le\PP\{\av{X-S}\le t\},\label{masslo}\\
 \sup_Y\PP\{\av{X-Y}\le t\}&\le C^N2^{-\Phi(t)},\label{masshi}\\
 \cov_t(\orb)&\le C^N2^{\Phi(t)}.\label{orbitnet}
\end{align}
For $0<t\le1$ and $t\le u\le\Lambda$, the set of $(U,V)\in\Gr$ with $\av{USV^\top-Y}\le t$ can be covered, for every $Y$, by at most
\begin{equation}\label{tube}
 C^N(u/t)^{D_0}\,2^{-\Phi(t)+\Phi(u)}
\end{equation}
balls of Euclidean radius $C(t/u)\sqrt n$ in $\R^{2N}$.
\end{lemma}
\begin{proof}
We need the volume of the group,
\begin{equation}\label{volume}
 C^{-N}n^{-D_0/2}\le\vol_{D_0}(\Gr)\le C^Nn^{-D_0/2}.
\end{equation}
For the map $O(j)\to S^{j-1}$ given by the first column, the horizontal singular values are $1/\sqrt2$ and the fibers are isometric to $O(j-1)$. The coarea formula gives a factor $2^{(j-1)/2}|S^{j-1}|$ at each step, starting from $O(1)$, which has volume two. Now \eqref{volume} follows from the area of the sphere, Stirling's formula and $\sum_{j\le n}j\log(n/j)=O(N)$.

The Cayley transform $c(A)=2(I+A)^{-1}-I$ maps skew-symmetric matrices to orthogonal ones, and
\begin{equation}\label{cayley}
 (I+A)\bigl(c(A)S-S\,c(B)\bigr)(I+B)=-2(AS-SB)
\end{equation}
holds exactly. The factors $(I+A)^{-1}$ and $(I+B)^{-1}$ have operator norm at most one. The derivative of $c$ is $H\mapsto-2(I+A)^{-1}H(I+A)^{-1}$, so on a fixed operator-norm ball the chart and its inverse have bounded derivatives between tangent spaces, and the volume element differs from the Euclidean one by a factor between $C^{-N}$ and $C^N$. Exactness of \eqref{cayley} matters because a first-order expansion would leave a quadratic error that is not small compared with $t$ when speeds are small.

For \eqref{masslo} take independent centered normal coordinates along the $D_0$ right singular directions of $T$, with standard deviations $c\,w_j/\sqrt n$, where $w_j=1/\max(1,\lambda_j/t)$. If the constant $c$ is small, then with probability at least $1/2$ both $A$ and $B$ have operator norm at most one and $\|T(A,B)\|_F\le t\sqrt n/2$. Indeed the expected square of the last norm is at most $c^2D_0t^2/n$. Each bilinear form of $A$ or $B$ in unit vectors has variance at most $c^2/n$, so nets of at most $9^n$ unit vectors on each side and a Gaussian tail bound control the operator norms. By \eqref{cayley} the image lies in the required ball. The Gaussian density is at most $C^Nn^{D_0/2}2^{\Phi(t)}$, and \eqref{masslo} follows from this, the comparison of volumes and \eqref{volume}. By homogeneity the same bound holds around every point of $\orb$. The balls of half the radius around a maximal separated set are disjoint, and $\Phi(t/2)\le\Phi(t)+N$, which proves \eqref{orbitnet}.

For the other two bounds, cover $\Gr$ in the maximum of the two operator norms by at most $9^{2N}$ balls of radius $1/4$ centered in the group. In each ball that meets the preimage of $\{Z:\av{Z-Y}\le t\}$, use one such point as the origin by left translation. The relative orthogonal factors are within $1/2$ of the identity, so their skew coordinates have operator norm at most $1/3$, and \eqref{cayley} with the triangle inequality gives $\|T(A,B)\|_F\le2t\sqrt n$. Together with the bounds on $A$ and $B$, this confines the coordinates $x_j$ along the singular directions to the ellipsoid $\sum_jx_j^2/w_j^2\le Cn$. Its volume is at most $C^Nn^{-D_0/2}2^{-\Phi(t)}$, which proves \eqref{masshi}.

For \eqref{tube} put $a=t/u$ and enlarge every semiaxis $w_j$ to $\max(a,w_j)$. Volume packing at radius $a$ bounds the number of balls by
\[
 C^N\prod_{j\le D_0}\max(1,w_j/a)=C^N(u/t)^{D_0}2^{-\Phi(t)+\Phi(u)} .
\]
The equality can be checked separately for $\lambda_j\le t$, for $t<\lambda_j\le u$ and for $\lambda_j>u$. The map from skew coordinates to the group is Lipschitz, so the cover carries over.
\end{proof}

\subsection{What a sample sees}

We treat two kinds of data together. In the first, $R:\R^{n\times n}\to\R^m$ lists the entries of a matrix in a uniformly random sample without replacement, in random order. In the second, $R$ consists of the first $m$ rows of a Haar orthogonal matrix of order $N$, applied to the vectorized matrix. In both cases $R$ is independent of $X$ and has orthonormal rows. The second kind represents Gaussian measurements: if $B$ is Gaussian, then $(BB^\top)^{-1/2}B$ has the law of $R$ and is independent of $BB^\top$. The first lemma bounds the set of possible observations. It holds for each fixed $R$.

\begin{lemma}[Possible observations]\label{image}
For every $R$ with orthonormal rows and $0<t\le\Lambda$,
\[
 \cov_t(R\orb)\le C^N2^{\Phi_m(t)},\qquad
 \vol_m(R\orb)\le C^Nn^{-m/2}t^m2^{\Phi(t)} .
\]
If each coordinate is rounded to the nearest multiple of $t/\sqrt n$, the rounded vector takes at most $C^N2^{\Phi_m(t)}$ values on $\orb$.
\end{lemma}
\begin{proof}
Project the cover of $\orb$ at a scale $u\ge t$ and cover each projected ball at scale $t$. This costs at most $C^N2^{\Phi(u)}(u/t)^m$ balls, and $u=\max(t,\lambda_m)$ gives the first bound for $m>0$. For the volume, project the cover at scale $t$. A ball of radius $ct\sqrt n$ in $\R^m$ has volume at most $C_c^Nn^{-m/2}t^m$, because $(N/m)^{m/2}\le C^N$. By the same bound, after enlarging the radius by $t\sqrt n$, such a ball meets at most $C_c^N$ cubes of side $t/\sqrt n$. For $m=0$ the image is a point, of volume one.
\end{proof}

The second lemma is the source of every lower bound on the information in a sample. A random set of coordinates captures a subspace of dimension $r$ evenly, provided that no coordinate direction is special for the subspace and that fewer than $r$ coordinates are taken. We state it in the form of elimination pivots.

\begin{lemma}[Successive pivots]\label{pivots}
Let $P$ be an orthogonal projection of order $N$ and rank $r$ with
\[
 \max_{i,j}\bigl|P_{ij}-(r/N)\one_{i=j}\bigr|\le CN^{-1/5}.
\]
Choose $k$ indices one at a time, uniformly without replacement, where $r-k\ge cN$ for a fixed $c>0$. Except with probability $O_{C,c}(N^{-11/5})$, the ratio of each principal minor of $P$ along these indices to the preceding one is at least $c/2$. In particular the final minor is at least $(c/2)^k$ and the compression of $P$ to the chosen coordinates is positive definite.
\end{lemma}

The proof is in Appendix~\ref{app:pivots}. It follows the matrix that remains after each elimination step, which is again a projection. We apply the lemma first to the fast directions of $X$. Fix $0<\delta<1/8$, put $p=\lceil\delta N\rceil$, and let $R_k$ consist of the first $k$ rows of $R$. Constants $C_\delta$ may depend on $\delta$ and $L$ but not on the singular values or on the resolution.

\begin{lemma}[The sample responds to fast directions]\label{jac}
Let $k\le m$ be deterministic with $k+p\le D_0$ and $\lambda_{k+p}>0$. With probability tending to one,
\[
 J_k=\sqrt{\det\bigl(\dd(R_kF)\,\dd(R_kF)^\top\bigr)}\ \ge\ C_\delta^{-N}\prod_{j=1}^k\lambda_{j+p}.
\]
\end{lemma}
\begin{proof}
Fix the first $r=k+p$ left singular directions of $T$ before drawing $U$ and $V$. At $(U,V)$ they are rotated by $Z\mapsto UZV^\top$. Let $P$ be the projection onto the rotated space.

Suppose first that $R$ lists entries. Every element of $P$ has mean $(r/N)\one_{i=j}$, by changes of sign and permutations of the rows and columns. The mean is the same on each component of $\Gr$, because every monomial has degree two in each factor and, for $n>2$, one can flip a row that it does not use. Each element is $2\sqrt2$-Lipschitz in the product Frobenius distance. Concentration of Haar measure on each component \cite[Theorem 5.17]{Meckes} and a union bound over $N^2$ elements give a maximal deviation $O(\sqrt{\log n/n})$ with high probability, which is $O(N^{-1/5})$. Condition on $U$ and $V$ and apply Lemma~\ref{pivots}. If $R$ comes from a Haar matrix, first rotate $P$ by an independent Haar matrix of order $N$ and then choose ordered coordinates uniformly. This gives the right law, and the same argument applies with deviation $O(\sqrt{\log N/N})$. In both cases $\det(R_kPR_k^\top)\ge(\delta/2)^k$ with high probability.

Let $W$ be the $N\times r$ matrix of the rotated directions. Then $J_k^2$ is at least the determinant of the Gram matrix of the rows of $R_kW\diag(\lambda_1,\dots,\lambda_r)$. In its Cauchy--Binet expansion each squared minor of $R_kW$ has weight at least $\prod_{j=1}^k\lambda_{p+j}^2$, and the unweighted sum is $\det(R_kPR_k^\top)$.
\end{proof}

\section{How much information is missing}\label{sec:bits}

We now count the bits that the data leave open. The main result of this section, Theorem~\ref{joint}, holds at a specified resolution and allows the observations themselves to be rounded. It implies Theorem~\ref{th:bits}. A single estimate in its proof, the list bound \eqref{list}, also gives the negative halves of Theorems~\ref{th:approx} and~\ref{th:gauss}.

\subsection{The count at a specified resolution}

Let $R$ be either kind of data from Section~\ref{sec:geometry}. For $h>0$ let $Q_h$ round each coordinate to the nearest multiple of $h/\sqrt n$, with a fixed rule for ties, and let $Q_0y=y$. The decoder holds $R$ and $Q_hRX$. Rounding moves the vector by at most $h\sqrt n/2$, so every matrix with the same rounded data as $X$ lies in
\[
 \mathcal F_h(X,R)=\{Z\in\orb:\ \|R(Z-X)\|\le h\sqrt n\},
\]
and $\mathcal F_0$ is the set of matrices with exactly the same data. Define the number of missing bits by
\begin{equation}\label{missing}
 \miss(\eps,h)=\Phi(\eps)-\Phi_m(\max\{\eps,h\}),\qquad\text{so that}\qquad
 \miss(\eps,0)=\sum_{j>m}\log_2\max(1,\lambda_j/\eps).
\end{equation}
For exact data the count is what one would obtain if the $m$ observations fixed the $m$ fastest directions and gave no information about the others. The theorem says that this is right to leading order, although no observation corresponds to a particular direction.

\begin{theorem}[Missing bits at a given resolution]\label{joint}
Let the singular values be deterministic numbers in $[0,L]$, let $0\le m\le N$, let $\eps=\eps_n\to0$ and $0\le h=h_n\le1$, and put $T=N\log_2(1/\eps)$. Then
\begin{equation}\label{geo}
 \log_2\cov_\eps(\mathcal F_h(X,R))=\miss(\eps,h)+o_{\PP}(T).
\end{equation}
For every fixed $\eta>0$ the following hold.
\begin{enumerate}
\item[(a)] A message of $\lceil\miss(\eps,h)+\eta T\rceil$ bits suffices for the decoder to return $\widehat X$ with $\av{\widehat X-X}\le\eps$ with probability tending to one. The encoder sees $X$ and needs neither $R$ nor the data. The same event covers all changes of $RX$ of Euclidean norm at most $h\sqrt n$.
\item[(b)] With at most $\miss(\eps,h)-\eta T$ bits the probability of success tends to zero for the rounded data, or for the exact data if $h=0$, even if the encoder sees $R$ and the data.
\end{enumerate}
\end{theorem}

Here a code is a pair of measurable maps, possibly with shared randomness independent of $X$ and $R$. It may depend on $S$. At the end of this section we show that the encoder can instead send a short description of $S$.

The order of limits in Theorem~\ref{th:bits} matters when singular values cluster. Take $\lfloor n/2\rfloor$ singular values $1+n^{-\kappa}i/n$ with $\kappa>0$, let the others be zero, and let $m/N\to b$ with exact data. A fraction $5/8$ of the speeds has order one. Another fraction $1/8$ comes from differences of positive singular values and has order $n^{-\kappa}$. If $\eps=n^{-a}$ with $a>0$, then $\miss(\eps,0)/T$ tends to
\[
 (5/8-b)_++(1-\kappa/a)_+\bigl[(3/4-b)_+-(5/8-b)_+\bigr].
\]
At $b=5/8$ nothing is missing, to leading order, until the resolution becomes finer than the width of the cluster. After that the additional speeds must be paid for. This is how the approximate count of Theorem~\ref{th:approx} turns into the exact count of Theorem~\ref{th:exact}.

\subsection{A change of variables}

Fix a row design $R$ and $k\le D_0$, put $f=R_kF$ and $l=D_0-k$, and let $\pi_I$ be the restriction of the pair $(U,V)$ to a set $I$ of $l$ of its $2N$ coordinates. At every point with $J_k>0$,
\[
 J_k\le\sum_{|I|=l}|\det\dd(f,\pi_I)| .
\]
To see this, use an orthonormal tangent basis that ends in a basis of $\ker\dd f$. Each determinant is, in absolute value, $J_k$ times a minor of the kernel basis, and the squares of these minors sum to one.

Each map $(f,\pi_I)$ takes any value at no more than $2^{2N}$ regular points. In the $2N$ unknown entries of $U$ and $V$ this is a square system: the $n(n+1)$ orthogonality equations, the $k$ observations and the $l$ coordinates, all of degree at most two. The orthogonality equations have independent gradients at every orthogonal pair, so a regular point on the group is a nonsingular isolated solution in complex affine space. The B\'ezout bound applies to such solutions even if the system has other components, because any finite set of them persists under a small generic perturbation.

Now let $E$ be a Borel set in $\Gr$ on which $J_k\ge j_*>0$, and suppose that for each $I$ the coordinates $\pi_I$ of the points of $E$ with observation $y$ have $l$-dimensional volume at most $v(y)$. Integrate the determinants by the change of variables formula over countably many regular charts, use the bound on the number of preimages and the $2^{2N}$ choices of $I$, and divide by the volume \eqref{volume}. This gives
\begin{equation}\label{area}
 \PP(E\mid R)\le C^Nn^{D_0/2}j_*^{-1}\int_{\R^k}v(y)\,\dd y .
\end{equation}

We use this inequality twice. The first use bounds the chance that the data fall near a given point. Fix $0<t\le1$, let $r_t=\#\{j:\lambda_j>t\}$, and put $k=\min(m,(r_t-p)_+)$. Let $\mathcal E$ be the event of Lemma~\ref{jac} for this $k$, or the certain event if $k=0$. Then for each fixed $c_1$ and any center $a=a(R)$,
\begin{equation}\label{small}
 \PP\{\mathcal E,\ \|RX-a\|\le c_1t\sqrt n\mid R\}\le C_\delta^N\,2^{-\Phi_m(t)+p\log_2(\Lambda/t)} .
\end{equation}
Indeed the first $k$ observations lie in a ball of volume at most $C^Nn^{-k/2}t^k$, and there $v(y)\le C^Nn^{-l/2}$ since the pair of frames has norm $\sqrt{2n}$. By \eqref{area} and Lemma~\ref{jac} the exponent is $-\sum_{j\le k}\ell_t(\lambda_{j+p})$, which differs from $-\Phi_m(t)$ by at most $p\log_2(\Lambda/t)$. The event $\mathcal E$ does not depend on the center, which will allow us to sum over many centers.

\subsection{The list bound}

The second use of \eqref{area} bounds the success of a list. Consider any measurable list of at most $K$ matrices computed from $R$, $RX$, $S$ and an independent seed. For every $0<\eps\le1$,
\begin{equation}\label{list}
 \PP\{\text{some matrix in the list is within }\eps\text{ of }X\}\le o(1)+K\,C_\delta^N\,2^{-\miss(\eps,0)+2p\log_2(\Lambda/\eps)} ,
\end{equation}
where the $o(1)$ does not depend on $K$ or on the list. If at most $m+p$ speeds exceed $\eps$, the right side is at least one when $K\ge1$. Otherwise take $k=m$ and $u=\lambda_{m+p}>\eps$. On the event of Lemma~\ref{jac},
\[
 J_m\ge C_\delta^{-N}\prod_{j=p+1}^{m+p}\lambda_j=C_\delta^{-N}u^m\,2^{\Phi(u)-\Phi_p(u)} .
\]
By Lemma~\ref{image} the observations range over a set of volume at most $C^Nn^{-m/2}u^m2^{\Phi(u)}$. Dividing by the lower bound for $J_m$ leaves $C_\delta^Nn^{-m/2}2^{\Phi_p(u)}$. For each fixed $y$ the list has fixed centers. Cover their preimages by \eqref{tube} with $t=\eps$ and this $u$, and project the covering balls to the $l=D_0-m$ coordinates in $I$. This gives
\[
 v(y)\le K\,C^N(u/\eps)^{D_0}\,2^{-\Phi(\eps)+\Phi(u)}\,n^{-l/2}(\eps/u)^l .
\]
The balls have radius proportional to $\eps/u$ rather than $\eps$, which is what keeps the estimate sharp when $u$ is small. In \eqref{area} the powers of $n$ cancel, and apart from $\log_2K+O_\delta(N)$ the exponent is
\begin{align*}
 -\Phi(\eps)+\Phi(u)+m\log_2(u/\eps)+\Phi_p(u)
 &=-\miss(\eps,0)+\sum_{j=m+1}^{m+p}\ell_u(\lambda_j)+\Phi_p(u)\\
 &\le-\miss(\eps,0)+2p\log_2(\Lambda/\eps).
\end{align*}
This proves \eqref{list}.

For rounded data there is a similar bound. If $h\ge\eps$, then for fixed $R$ the rounded data take at most $C^N2^{\Phi_m(h)}$ values by Lemma~\ref{image}. The union of the corresponding lists is one list, and \eqref{masshi} bounds its success probability by $KC^N2^{-\miss(\eps,h)}$. If $h<\eps$, exact data can simulate rounded data, and \eqref{list} applies. In all cases
\begin{equation}\label{alllists}
 \PP\{\text{list success}\}\le o(1)+K\,C_\delta^N\,2^{-\miss(\eps,h)+2p\log_2(\Lambda/\eps)} .
\end{equation}
If the tolerance $\eps$ is replaced by a fixed multiple of $\eps$, the bound changes by a factor $C^N$, since a larger ball can be covered by $C^N$ balls of radius $\eps$.

\subsection{Proof of Theorem~\texorpdfstring{\ref{joint}}{on missing bits}}

We begin with the upper bound. Put $t=\max(\eps,h)$. By Lemma~\ref{orbit} there is a deterministic $\eps/2$-net $\mathcal C$ of $\orb$ with at most $C^N2^{\Phi(\eps)}$ points. Let
\[
 Z=\#\{c\in\mathcal C:\ \|Rc-RX\|\le3t\sqrt n\}
\]
be the number of net points that nearly agree with the data. Apply \eqref{small} to each center $Rc$ and add. The event $\mathcal E$ is the same for every term, so
\[
 \E[\one_{\mathcal E}Z]\le C_\delta^N\,2^{\miss(\eps,h)+p\log_2(\Lambda/t)} .
\]
Given $\eta>0$, choose $\delta$ small. Since $\PP(\mathcal E^c)=o(1)$, Markov's inequality gives $Z\le2^{\miss(\eps,h)+\eta T/2}$ with probability tending to one. Every point of $\mathcal F_h$ is within $\eps/2$ of a net point counted by $Z$, which proves the upper bound in \eqref{geo}.

To turn the count into a code, give each net point an independent uniform label of $\sigma=\lceil\miss(\eps,h)+\eta T\rceil$ bits. The encoder sends the label of the first net point within $\eps/2$ of $X$. The decoder keeps the net points with this label whose observations are within $(h+\eps/2)\sqrt n$ of the received data, outputs the survivor if there is exactly one, and otherwise declares failure. For every allowed change of the data the right net point survives, and all its competitors are counted by $Z$. Given $X$ and $R$, the probability that some competitor has the same label is at most $(Z-1)2^{-\sigma}$, which is small on the event just established. The bound covers all perturbations at once, even those chosen after the labels are seen. This is the binning argument of Wyner and Ziv \cite{WZ}. The encoder did not use $R$, and averaging over the labels gives a deterministic code for each $S$. This proves (a).

For (b), a decoder that receives $\sigma$ bits has at most $2^\sigma$ possible outputs once the data and the seed are fixed. Apply \eqref{alllists} with $K=2^\sigma$ and $\delta$ small compared with $\eta$.

It remains to prove the lower bound in \eqref{geo}, and here the list must be chosen from the data alone. Let $K=\lfloor2^{\miss(\eps,h)-\eta T}\rfloor$, which we may assume is positive. From $v=Q_hRX$ form the compact set of points of $\orb$ whose data lie in the closed rounding cell of $v$, or equal $v$ if $h=0$. It contains $X$ and is contained in $\mathcal F_h$. If $\cov_\eps(\mathcal F_h)\le K$, then $K$ open balls of radius $2\eps$ with rational centers cover this compact set. Enumerate all such tuples of centers and use the first that covers, or a default if none does. For a fixed tuple the existence of an uncovered point is a closed condition on $(R,v)$, so the rule is measurable. Thus a small covering number would give a successful list at radius $2\eps$, and \eqref{alllists} makes this unlikely. This completes the proof of Theorem~\ref{joint}. The same argument gives \eqref{geo} for the closed cell itself.

The code can be made independent of $S$. Suppose that only $L$ and the length of the message are given. Round each singular value down to a multiple of $\eps/8$ and send the rounded list first, at a cost of $n\lceil\log_2(2+8L/\eps)\rceil=o(T)$ bits. For each rounded list fix an $\eps/4$-net of its orbit. Rounding moves $X$ by at most $\eps/8$ and changes each speed by at most $\eps$, so $\Phi(\eps/4)$ for the rounded list is at most $\Phi(\eps)+O(N)$ for the true one, and the rest of the argument is unchanged.

\subsection{Limiting laws and the negative results}

We now let $m/N\to b$ and $\nu_n\Rightarrow\nu$ and deduce Theorem~\ref{th:bits}. For fixed $t>0$ the function $\ell_t$ is bounded and continuous on $[0,\Lambda]$, so $\Phi(t)/N$ converges by Lemma~\ref{counts}. So does $\Phi_m(t)/N$, because
\[
 \frac{\Phi_m(t)}N=\min_{0\le x\le\ell_t(\Lambda)}\Bigl\{\frac mN\,x+\frac1N\sum_{j=1}^N(\ell_t(\lambda_j)-x)_+\Bigr\}
\]
and the expression in braces converges uniformly in $x$. After division by $\log_2(1/t)$, the function $\ell_t$ tends to the indicator of $(0,\infty)$ in $L^1$ of the limiting law of the speeds as $t\to0$. Hence the limit of $\Phi(t)/(N\log_2(1/t))$ as $n\to\infty$ tends to $d(\nu)$ as $t\to0$, and the corresponding limit for $\Phi_m$ tends to $\min(b,d(\nu))$. In particular
\begin{equation}\label{coefficient}
 \lim_{\eps\to0}\lim_{n\to\infty}\frac{\miss(\eps,0)}{N\log_2(1/\eps)}=(d(\nu)-b)_+ ,
\end{equation}
and for data rounded at $h=\eps^\alpha$ with $0\le\alpha\le1$ the limit is $d(\nu)-\alpha\min(b,d(\nu))$.

\begin{proof}[Proof of Theorem~\ref{th:bits}]
Suppose that the least number of bits, divided by $N\log_2(1/\eps)$, had an inner upper or lower limit that stayed away from $(d(\nu)-b)_+$ along some $\eps_i\to0$. Choose $n_i$ increasing so quickly that the normalized sums at $(n_i,\eps_i)$ are within $1/i$ of their limits in $n$ and the gap is still present. This contradicts Theorem~\ref{joint} along the sequence $(n_i,\eps_i)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:approx}(b) and Theorem~\ref{th:gauss}(b)]
Let $b<d(\nu)$ and put $\delta=(d(\nu)-b)/9$. An estimator is a list with $K=1$. By \eqref{coefficient}, when $\eps$ is small enough and fixed,
\[
 \miss(\eps,0)-2p\log_2(\Lambda/\eps)\ \ge\ \tfrac12(d(\nu)-b)\,N\log_2(1/\eps)
\]
for all large $n$. Decrease $\eps$ further, if necessary, so that the right side exceeds $(1+\log_2C_\delta)N$. Then \eqref{list} shows that the probability of success tends to zero, uniformly over estimators. With $R$ the list of revealed entries this is Theorem~\ref{th:approx}(b).

For Gaussian measurements, average over independent Haar singular vectors. With probability one $B$ has full row rank, and the data $(B,B\operatorname{vec}(X))$ are equivalent to $(R,RX)$ together with $BB^\top$, where $R=(BB^\top)^{-1/2}B$ is the second kind of data and $BB^\top$ is independent of $(R,X)$. So \eqref{list} applies. The infimum over $\orb$ is at most the average.
\end{proof}

\subsection{Entropy}

The count of missing bits can also be read as an entropy. Round all $N$ entries of $X$ to multiples of $\eps/\sqrt n$, call the result $W=Q_\eps X$, and let $Y=(R,Q_hRX)$ be the decoder's data.

\begin{corollary}[Conditional entropy]\label{shannon}
In the setting of Theorem~\ref{joint}, the conditional probability of the value that $W$ actually takes satisfies
\[
 -\log_2\PP(W=w\mid Y)\big|_{w=W}=\miss(\eps,h)+o_{\PP}(T),
\]
and the Shannon entropies and mutual information, in bits, satisfy
\begin{align*}
 H(W)&=\Phi(\eps)+O(N),\\
 H(W\mid Y)&=\miss(\eps,h)+o(T),\\
 I(W;Q_hRX\mid R)&=\Phi_m(\max(\eps,h))+o(T).
\end{align*}
\end{corollary}
\begin{proof}
A ball of radius $\eps$ meets at most $C^N$ rounding cells, so $W$ takes at most $C^N2^{\Phi(\eps)}$ values, each with probability at most $C^N2^{-\Phi(\eps)}$ by Lemma~\ref{orbit}. This gives $H(W)$. For given $Y$, the cells of conditional probability greater than $2^{-\miss(\eps,h)+\eta T}$ form a measurable list of length at most $2^{\miss(\eps,h)-\eta T}$. By \eqref{alllists} the probability that $W$ falls on this list tends to zero.

Conversely, for almost every $Y$ the conditional support of $X$ lies in the compact set used in the proof of Theorem~\ref{joint}. With probability tending to one this set meets at most $C^N2^{\miss(\eps,h)+\eta T/2}$ cells, so the cells of probability below $2^{-\miss(\eps,h)-\eta T}$ have total mass at most $C^N2^{-\eta T/2}$. This proves the first claim. The conditional entropy is at most the logarithm of the size of the conditional support, and on the exceptional event it is still $O(T)$. Taking expectations gives $H(W\mid Y)$, and the last formula follows because $R$ and $W$ are independent.
\end{proof}

\section{Exact recovery}\label{sec:exact}

This section proves Theorem~\ref{th:exact}. Here $S$ is any nonnegative diagonal matrix, and no limiting law is involved. Let $R_\Omega$ list the entries in $\Omega$. A property of points of $\orb$ is called generic if it holds outside a set of volume zero. Volume on $\orb$ is equivalent to the law of $X$, since both are invariant under $\Gr$. Rank conditions on analytic maps that hold at one point of each component of $\orb$ hold generically, because the zero set of a nonzero analytic function has volume zero \cite{Mit}.

\subsection{Too few entries}

Measurable functions are understood to be Borel. Let $m<D$ and fix $\Omega$. On each component the map $R_\Omega$ has a maximal rank $r\le m$, attained generically. Cover the set where it is attained by countably many charts in which $R_\Omega$ depends only on $r$ of the $D$ coordinates. For fixed values of these $r$ coordinates, a decoder without randomness returns one matrix, so it is right for at most one value of the other $D-r>0$ coordinates. By Fubini's theorem the set where it is right has volume zero. A randomized decoder is handled by conditioning on its seed. This proves Theorem~\ref{th:exact}(a).

\subsection{The idea in the orthogonal case}

The argument for part (b) is shortest when $S=I$, and we sketch it first. Delete two rows $i$ and $j$. We shall see that the revealed entries of the remaining $(n-2)\times n$ matrix determine it locally, for every pair of rows at once. Local uniqueness still allows other completions far away, but it leaves only finitely many of them, by compactness.

Condition on the true remaining rows. The two deleted rows are then a uniformly random orthonormal basis of a plane, so within a component they are a fixed pair rotated by a uniform angle $\theta$. Choose a column in which both deleted entries are revealed. Its two entries form a nonzero vector in the plane, and for each of the finitely many alternatives for the remaining rows, at most two orthonormal pairs match this vector. These pairs rotate with $\theta$. Now take a column in which only one of the two entries is revealed. If an alternative differs from the truth in that column, agreement at the revealed entry says that one coordinate of a rotating nonzero vector vanishes, which happens for finitely many angles only. So almost surely every alternative agrees with $X$ in both entries. Each missing entry shares its column with some revealed entry, so letting the pair $i,j$ vary shows that $X$ is the only completion.

For general $S$ the deleted rows are not confined to a known plane. We replace the plane by a somewhat larger subspace and use rotations of two rows and two columns together.

\subsection{Local uniqueness after a deletion}

From now on let $m\ge D+\delta n^2$. Let $\Delta$ stand for any of the following maps: delete a given pair of rows, delete a given pair of columns, or delete nothing. Write $N_\Delta$ for the number of remaining entries and $\Omega_\Delta$ for the remaining part of $\Omega$, and let
\[
 \mathcal T_\Delta(Z)=\Delta(T_Z\orb)\subset\R^{N_\Delta}
\]
be the image of the tangent space of $\orb$ at $Z$. We want
\begin{equation}\label{local}
 R_{\Omega_\Delta}\ \text{to be injective on }\mathcal T_\Delta(Z).
\end{equation}
In words, if the revealed entries of the remaining matrix do not move, then the remaining matrix does not move. The deleted rows or columns may still move.

\begin{lemma}[Local uniqueness]\label{goodmask}
With probability tending to one over $\Omega$, condition \eqref{local} holds for all these maps $\Delta$ and all $Z$ in an open subset of $\orb$ whose complement has volume zero.
\end{lemma}
\begin{proof}
On a component let $d_\Delta\le D$ be the maximal dimension of $\mathcal T_\Delta(Z)$, and let $P$ be the projection onto $\mathcal T_\Delta(Z)^\perp$, of rank $N_\Delta-d_\Delta$. The number of missing entries in the remaining matrix is smaller than this rank by a fixed proportion, since
\[
 (N_\Delta-d_\Delta)-|\Omega_\Delta^c|=|\Omega_\Delta|-d_\Delta\ge\delta n^2-2n\ge\tfrac\delta2N_\Delta
\]
for large $n$. Given its size, the set of missing entries is uniform.

For random $Z$ the law of $P$ is invariant under independent rotations of the remaining rows and columns. We may therefore apply two fresh Haar rotations of determinant one to any realized $P$. For $n\ge5$, sign changes and signed permutations of determinant one show that each entry of the rotated projection has mean $(1-d_\Delta/N_\Delta)\one_{i=j}$, and it is $2\sqrt2$-Lipschitz. Concentration \cite[Theorem 5.17]{Meckes}, applied to each entry and to its negative, and a union bound show that all entries are within $N_\Delta^{-1/5}$ of their means except with probability $O(N_\Delta^2\exp(-cn^{1/5}))$. Lemma~\ref{pivots} then says that the compression of $P$ to the missing entries is positive definite except with probability $O_\delta(N_\Delta^{-11/5})$. This is \eqref{local}, because the kernel of $P$ is $\mathcal T_\Delta(Z)$. There are at most $1+n(n-1)=O(n^2)$ maps $\Delta$ and at most two components, so all the exceptional probabilities add up to $o(1)$.

This is a statement about the pair $(\Omega,Z)$. For a fixed $\Omega$, the rank of the observed differential on a component is given by analytic functions. Either it attains $d_\Delta$ generically, and then \eqref{local} holds on an open generic set, or it never does. The components have equal probability, so the probability of the masks of the second kind is at most twice the joint failure probability, which is still $o(1)$.
\end{proof}

The next lemma supplies the subspace that replaces the plane of the orthogonal case. Order the rows so that $Z$ consists of the two deleted rows $B$ above the remaining matrix $A=\Delta(Z)$.

\begin{lemma}[Where a deleted row can lie]\label{linear}
For generic $Z$, both rows of $B$ belong to a subspace $W(A)$ that depends only on $A$ and $S$ and has dimension
\[
 w=n-z\one_{z\ge2}-\sum_j(m_j-2)_+\le D/n+2 .
\]
For any fixed set of at least $w$ column indices, restriction to these coordinates is generically injective on $W(A)$. The same holds for two deleted columns.
\end{lemma}
\begin{proof}
Let $G=Z^\top Z=A^\top A+B^\top B$. Let $\sigma^2>0$ be an eigenvalue of $G$ of multiplicity $m_j\ge2$ and let $E$ be its eigenspace. Generically $B$ has rank two on $E$. If $A^\top Ax=\sigma^2x$, then projecting $(G-\sigma^2I)x=B^\top Bx$ to $E$ gives $(B|_E)^\top Bx=0$, so $Bx=0$. Thus the eigenspace of $A^\top A$ for $\sigma^2$ is $E\cap\ker B$, of dimension $m_j-2$. If $z\ge2$, then generically $A$ has rank $n-z$, and its kernel equals the kernel of $Z$.

Let $W(A)$ be the orthogonal complement of the eigenspaces of $A^\top A$ at the positive values $s_i^2$ of multiplicity at least two, together with the kernel of $A$ if $z\ge2$. It is computed from $A$ and $S$. For generic $Z$ it contains the rows of $B$ and has dimension $w$. The bound on $w$ follows from \eqref{D}, since $z\one_{z\ge2}\ge z(z-1)/n$ and $m-2\ge m(m-1)/(2n)$ for $3\le m\le n$, while the values of multiplicity two contribute at most $1/2$ in total to $\sum_jm_j(m_j-1)/(2n)$. Finally $W(A)$ rotates with $Z$ under multiplication on the right, so it is uniformly distributed among subspaces of its dimension, and any $w$ coordinates are generically independent on it. Transposing gives the statement for columns.
\end{proof}

With high probability $\Omega$ has two further properties. Every row and every column contains at least $D/n+2$ revealed entries, by the margin $\delta n^2$ and concentration of the hypergeometric law. And for each position $(i,k)$ there are at least two choices of $(j,l)$, with $j\ne i$ and $l\ne k$, for which $(i,l)$, $(j,k)$ and $(j,l)$ are all revealed. For the second property, couple $\Omega$ to an independent sample of rate $\delta/2$ contained in it, and match the $n-1$ other rows to the $n-1$ other columns. The resulting triples are disjoint, so they give $n-1$ independent trials with success probability $(\delta/2)^3$, and a union bound over $(i,k)$ finishes the argument. We fix an $\Omega$ with these properties that also satisfies the conclusion of Lemma~\ref{goodmask}. All the conclusions of Lemmas~\ref{goodmask} and~\ref{linear} needed below hold on a generic open set $\mathcal U\subset\orb$, because they are finitely many open conditions.

\subsection{Alternatives move analytically}

We want to rotate $X$ and watch what an alternative completion does. The next lemma makes this meaningful.

\begin{lemma}\label{branch}
For almost every $X\in\orb$, every $Y\in\orb$ with $R_\Omega Y=R_\Omega X$ belongs to $\mathcal U$ and has the form $Y=g(X)$, where $g$ is a real analytic map from a neighborhood of $X$ into $\mathcal U$ with $R_\Omega\circ g=R_\Omega$.
\end{lemma}
\begin{proof}
The image under $R_\Omega$ of the null set $\orb\setminus\mathcal U$ has $D$-dimensional Hausdorff measure zero. On the open set where $R_\Omega$ is an immersion it has Lipschitz local inverses in countably many charts, so the preimage of that image has volume zero. Hence almost every $X$ has no alternatives outside $\mathcal U$.

Cover $\mathcal U$ by countably many patches on which some $D$ of the revealed entries, written $f_I$, are analytic coordinates, and let $\psi$ be the inverse of $f_I$ on one patch. An alternative in this patch must equal $g(X)=\psi(f_I(X))$. The difference $R_\Omega g(X)-R_\Omega X$ is analytic on the open set where $g$ is defined, so on each component it vanishes identically or its zero set has volume zero. Removing countably many null sets proves the lemma.
\end{proof}

\subsection{Two rotations}

Assume $S\ne0$, since otherwise $\orb$ is a single point, and let $n\ge3$. Fix a generic $X$, an alternative $Y$ and the map $g$ of Lemma~\ref{branch}. Let $(i,k)$ be a missing entry and choose $(j,l)$ so that the other three corners $(i,l)$, $(j,k)$, $(j,l)$ of the rectangle are revealed. Rotate rows $i,j$ of $X$ by an angle $\theta$ and columns $k,l$ by an angle $\phi$. Call the result $X(\theta,\phi)$ and let $Y(\theta,\phi)=g(X(\theta,\phi))$, which is defined for small angles. Choose the senses of the rotations so that the new row $i$ and the new column $k$ have coefficients $(\cos,\sin)$.

Fix $\phi$ and let $\theta$ vary. Outside rows $i$ and $j$ the matrix $X(\theta,\phi)$ does not change, so the revealed entries of $Y(\theta,\phi)$ there do not change either. By \eqref{local}, applied to the derivative along the path, no entry of $Y$ outside the two rows changes. By Lemma~\ref{linear}, row $i$ of $Y$ lies in a subspace that is constant along the path, and it is obtained from its revealed entries by a fixed linear map. The revealed entries of row $i$ agree with those of $X(\theta,\phi)$, which are linear combinations of $\cos\theta$ and $\sin\theta$. Hence so is every entry of row $i$ of $Y(\theta,\phi)$. In the same way, for fixed $\theta$ every entry of column $k$ is a linear combination of $\cos\phi$ and $\sin\phi$. Writing $u(t)=(\cos t,\sin t)^\top$, we get
\[
 X_{ik}(\theta,\phi)=u(\theta)^\top M\,u(\phi),\qquad Y_{ik}(\theta,\phi)=u(\theta)^\top M'u(\phi)
\]
with constant $2\times2$ matrices, where $M$ is the block of $X$ on rows $i,j$ and columns $k,l$.

The matrices $X(\theta,\phi)$ and $Y(\theta,\phi)$ have the same sum of squares, because they have the same singular values. In the difference of the two sums, the entries outside rows $i,j$ do not depend on $\theta$, the entries outside columns $k,l$ do not depend on $\phi$, and three of the four remaining entries are revealed and cancel. So
\begin{equation}\label{separated}
 X_{ik}(\theta,\phi)^2-Y_{ik}(\theta,\phi)^2=p(\theta)+q(\phi)
\end{equation}
for some functions $p$ and $q$. Any expression $u(\theta)^\top Mu(\phi)$ can be written as
\[
 \alpha\cos(\theta+\phi)+\beta\sin(\theta+\phi)+\gamma\cos(\theta-\phi)+\zeta\sin(\theta-\phi),
\]
where $\alpha=\frac{M_{11}-M_{22}}2$, $\beta=\frac{M_{12}+M_{21}}2$, $\gamma=\frac{M_{11}+M_{22}}2$ and $\zeta=\frac{M_{21}-M_{12}}2$.
In its square, the Fourier coefficients at frequencies $(2,2)$ and $(2,-2)$ are $(\alpha-\mathrm i\beta)^2/4$ and $(\gamma-\mathrm i\zeta)^2/4$. By \eqref{separated} the mixed derivative of the difference of squares vanishes on an open set, hence everywhere, so these coefficients are the same for $M$ and $M'$. Each of the numbers $\alpha-\mathrm i\beta$ and $\gamma-\mathrm i\zeta$ is therefore preserved up to sign. At $\theta=\phi=0$ this gives
\begin{equation}\label{four}
 Y_{ik}\in\{\pm(\alpha+\gamma),\ \pm(\alpha-\gamma)\}=\{\pm X_{ik},\ \pm X_{jl}\}.
\end{equation}

There is a second choice $(j',l')$ of the opposite corner. For generic $X$ no two entries at different positions have the same absolute value, because the difference of their squares is a nonzero analytic function on each component of $\orb$ when $n\ge3$ and $S\ne0$. So the two versions of \eqref{four} can hold together only if $|Y_{ik}|=|X_{ik}|$.

\subsection{Signs}

We now know that $Y=H\circ X$, where $H$ is a matrix of signs that equals $+1$ on $\Omega$ and $\circ$ is the entrywise product. Suppose that some rectangle of $H$ has sign product $-1$, and consider
\[
 \tr\bigl[((H\circ X)^\top(H\circ X))^2\bigr]-\tr\bigl[(X^\top X)^2\bigr],
\]
which must vanish because $Y$ and $X$ have the same singular values. We claim that this polynomial is not identically zero on any component of $\orb$. Using signed permutations, place a nonzero singular value and any other singular value in the $2\times2$ block of the rectangle and the remaining ones on a permuted diagonal in the other rows and columns. Then rotate the block on both sides so that its four entries are nonzero. In the fourth trace moment a change of signs affects only products of the four distinct entries of a rectangle. The chosen rectangle is the only one with four nonzero entries, and its product changes sign, so the difference is not zero. For generic $X$ this excludes all of the finitely many sign matrices that have a negative rectangle.

Every missing position completes a rectangle whose other three corners are revealed and have sign $+1$. Its own sign is therefore $+1$, and $Y=X$. This holds for every alternative $Y$ and almost every $X$, which proves Theorem~\ref{th:exact}(b).\qed

\medskip
The proof uses the randomness of $X$ in several places, so it says nothing about a particular matrix such as a normalized Hadamard matrix. Local uniqueness does hold there. If $X=H/\sqrt n$ for a real Hadamard matrix $H$, the normal projection at $X$ is $Z\mapsto\frac12(Z+XZ^\top X)$, whose matrix elements differ from those of $\frac12I$ by $O(1/n)$. Lemma~\ref{pivots} then shows that a random set of $(\frac12+\delta)n^2$ entries determines $X$ locally among orthogonal matrices, with probability tending to one.

\section{Recovery in polynomial time}\label{sec:algo}

We now prove Theorem~\ref{th:approx}(a). The method is an iteration that filters the singular values of its current guess and then restores the revealed entries. We first explain why it works in an idealized form, in which the filters may depend on the limiting law $\nu$. We then remove that knowledge and allow corrupted data.

Throughout, $\ip YZ=n^{-1}\tr(Y^\top Z)$, so that $\ip ZZ=\av Z^2$. For an odd function $f$ we write $f[Z]$ for the matrix obtained by applying $f$ to the singular values of $Z$, and $m_j(\nu)$ is the $j$th moment of $\nu$. For a set $\Gamma$ of entries, $P_\Gamma$ keeps the entries in $\Gamma$ and replaces the others by zero.

\subsection{An iteration that reuses its data}\label{sec:iteration}

Let $\Gamma$ contain each entry independently with probability $\beta\in(0,1)$. We call it the pilot set. Start from $Z_0=P_\Gamma X/\beta$ and iterate
\begin{equation}\label{update}
 Z_{i+1}=f_i[Z_i]+\beta^{-1}P_\Gamma\bigl(X-f_i[Z_i]\bigr).
\end{equation}
The new error is $Z_{i+1}-X=(I-P_\Gamma/\beta)(f_i[Z_i]-X)$. It arises from the error of the filtered matrix by multiplying each entry by $1$ if it is erased and by $-(1-\beta)/\beta$ if it is in the pilot set. These multipliers have mean zero and variance
\[
 \omega^2=\frac{1-\beta}\beta .
\]
If the pilot set were drawn afresh at each step, the new error would act on singular values like Gaussian noise of variance $\omega^2\av{f_i[Z_i]-X}^2/n$ per entry. But the set is the same each time, and in general this prediction is wrong. With $f_0(z)=z$, for example, the error after one step is $-(I-P_\Gamma/\beta)^2X$, whose squared norm tends to $m_2(\nu)\bigl((1-\beta)+(1-\beta)^4/\beta^3\bigr)$. The predicted value is $\omega^4m_2(\nu)$, which is smaller unless $\beta=\frac12$ or $m_2(\nu)=0$.

The prediction becomes right if each filter is chosen so that its error is uncorrelated with the noise already present. This choice is not new. Xue, Yuan, Ma and Ma \cite[Algorithm 1]{XYMM} built an iteration of this form on it, and He et al.\ \cite[Section III-B]{He} use it in denoising. The next lemma says when the prediction is right. The \emph{reference model} at variance $v$ is $Z=X+G$, where $G$ has independent $N(0,v/n)$ entries.

\begin{lemma}[One sample acts like fresh noise]\label{transfer}
Let $X=USV^\top$ with bounded singular values and $\nu_n\Rightarrow\nu$, where $U$ and $V$ are independent Haar matrices, independent of $\Gamma$. Put $v_0=\omega^2m_2(\nu)$. Suppose that $f_0,f_1,\dots$ are fixed odd polynomials such that, in the reference model at variance $v_i$,
\begin{equation}\label{orth}
 \ip{f_i[Z]-X}{G}\longrightarrow0,\qquad v_{i+1}=\omega^2\lim\av{f_i[Z]-X}^2 .
\end{equation}
Then for each fixed $i$ every normalized trace of a product whose factors are taken alternately from $\{X,Z_i\}$ and $\{X^\top,Z_i^\top\}$ has the same limit in probability as in the reference model at variance $v_i$. In particular $\av{Z_i-X}^2\to v_i$ in probability.
\end{lemma}

The proof is in Appendix~\ref{app:traces}. It extends the analysis of Kline \cite[Section 2]{MC} from one deterministic matrix to an algebra of several.

\subsection{How much noise a filter can remove}

It remains to choose filters that satisfy \eqref{orth} and reduce the error. In the reference model at variance $v>0$, let $L_q$ be the projection of $G$ onto the span of the first $q$ odd powers $Z,\ ZZ^\top Z,\ \dots$, taken in the limiting inner product, and put
\[
 \rho_q(v)=\lim\av{L_q}^2/v .
\]
This is the fraction of the noise that an odd polynomial of degree at most $2q-1$ in $Z$ can identify. Consider the filter
\begin{equation}\label{filter}
 f[Z]=Z-L_q/\rho_q(v),
\end{equation}
which is an odd polynomial applied to $Z$. Its error is $G-L_q/\rho_q$. Since $\ip G{L_q}\to v\rho_q$, the error is orthogonal to $G$ in the limit, and its squared norm tends to $v(1/\rho_q-1)$. So \eqref{orth} holds, and the recursion for the variance is
\begin{equation}\label{contract}
 v_{i+1}=\frac{1-\beta}\beta\Bigl(\frac1{\rho_q(v_i)}-1\Bigr)v_i .
\end{equation}
The factor is less than one exactly when $\rho_q(v_i)>1-\beta$. Without the division by $\rho_q$, the limit of the filter as $q$ grows is the optimal denoiser of Troiani et al.\ \cite[Result 1]{Tr}. The division costs some accuracy in a single step, and it is what keeps the noise fresh.

The question is therefore how large $\rho_q(v)$ can be. The answer is where the threshold comes from.

\begin{lemma}[Room at every noise level]\label{room}
Let $\nu$ be a symmetric law with compact support and let $p_v$ be the density of its free convolution with the semicircle law of variance $v>0$. As $q\to\infty$,
\[
 \rho_q(v)\ \uparrow\ \rho(v)=\frac{4\pi^2v}3\int_{\R}p_v^3\ \ge\ \sum_x\nu(\{x\})^2=1-d(\nu),
\]
and the inequality is strict unless $\nu=\delta_0$.
\end{lemma}

In the reference model $1-\rho(v)$ is the limit of the least mean squared error of a denoiser that acts on singular values, divided by the noise variance. The strict inequality is thus the monotonicity theorem of He et al.\ \cite[Lemma 1 and Theorem 2]{He}, for laws without a singular continuous part. Appendix~\ref{app:room} gives a proof for all $\nu$, by an exact formula for $\int p_v^3$ as an integral over the upper half plane in which each atom contributes separately.

If $b\ge d(\nu)$ then $\rho(v)>1-b$ at every $v>0$, unless $\nu=\delta_0$ and $b=0$, and for $\beta$ slightly less than $b$ the factor in \eqref{contract} stays below one on any interval of variances bounded away from zero. This is why the threshold itself is included. The margin may shrink as $v\to0$, but for a fixed target accuracy only a fixed number of steps is needed.

\subsection{The algorithm}

The algorithm of Theorem~\ref{th:approx}(a) knows neither $\nu$ nor the margin. It runs a growing list of candidate programs, estimates the error of each from held-out entries, and combines the results. Let $Y_{ij}$ be the values received on $\Omega$. For $A\ge1$ let $T_A$ clip each entry of a matrix to $[-A/\sqrt n,A/\sqrt n]$.

\paragraph{Step 1: scale.} If $m<n$, return $0$. Otherwise let $\hat s=2\med_{(i,j)\in\Omega}\sqrt n\,|Y_{ij}|$.

\paragraph{Step 2: candidates.} List all descriptions, written as strings over a finite alphabet, in order of length. A description is valid if it describes a program. A program consists of rational numbers $\beta,\tau\in(0,1)$, an integer $A\ge1$, and finitely many odd polynomials $f_0,\dots,f_{T-1}$ with rational coefficients, each evaluated after its argument is clipped to an interval $[-K_i,K_i]$ with $K_i$ an integer. We allow $T=0$, and we write $T$ and the degrees in unary, so that the length of a description bounds them. Go through the first $n$ descriptions, and use one only if it is valid and $m/n^2\ge\beta+(1-\beta)\tau+n^{-1/4}$. For each program used, split a random ordering of $\Omega$ into a pilot set $\Gamma$, a validation set $\Gamma'$ and a rest, with sizes drawn from the multinomial law with $n^2$ trials and probabilities $\beta$, $(1-\beta)\tau$ and $(1-\beta)(1-\tau)$. Skip the program if $\Omega$ is too small. Then run
\[
 Z_0=P_\Gamma T_AY/\beta,\qquad Z_{i+1}=f_i[Z_i]+\beta^{-1}P_\Gamma(T_AY-f_i[Z_i]),
\]
and form the prediction $C=P_\Gamma T_AY+(I-P_\Gamma)T_AZ_T$.

\paragraph{Step 3: validation.} Assign to the program the radius
\begin{equation}\label{radius}
 r=\tau^{-1/2}\av{P_{\Gamma'}(C-T_AY)}+2\hat s^2/A .
\end{equation}

\paragraph{Step 4: combination.} Let $C_1,C_2,\dots$ and $r_1,r_2,\dots$ be the predictions and radii of the programs used, in the order of the list. Start at $0$ and project successively onto the balls $\{Z:\av{Z-C_j}\le r_j\}$ in \emph{decreasing} order of $j$. Finally project onto the ball of radius $\hat s$ around $0$, and return the result.

\medskip
Each step takes polynomial time in the model of real arithmetic, and the algorithm uses only $n$, $\Omega$ and the received values. The random choices can be made with $O(\log n)$ fair bits each, at a total cost of $o(1)$ in probability. The projections run backwards through the list so that a good program early in the list is protected: once the iterate has been projected onto its ball, the later projections involve only the finitely many programs before it. The number of steps of a useful program is a constant, but we have no practical bound on it, and the algorithm is a proof of principle.

\subsection{Why it works}

By passing to subsequences we may assume that $\nu_n\Rightarrow\nu$. Let $s^2=m_2(\nu)$ and let $g\sim N(0,s^2)$.

\begin{lemma}[Scale and tails]\label{scale}
Assume $m\ge n$ and \eqref{corr}. Then $\hat s\to2\med|g|\ge s$ in probability, with limit $0$ if $s=0$. For each fixed $A\ge1$,
\begin{equation}\label{tails}
 \av{X-T_AX}\pto\bigl(\E(|g|-A)_+^2\bigr)^{1/2}\le\sqrt3\,s^2/A,\qquad
 \av{P_\Omega(T_AY-T_AX)}\le2A\sqrt{h_n}.
\end{equation}
\end{lemma}
\begin{proof}
The empirical law of the $n^2$ numbers $\sqrt n\,X_{ij}$ tends weakly in probability to the law of $g$. To see this, condition on $V$. The squared lengths of the first two columns of $SV^\top$ converge to $s^2$, by the second and fourth moments of a uniform point on the sphere. Rotate the span of the two columns to the first two coordinates. The upper left $2\times2$ block of $\sqrt n\,U$ tends to four independent standard normals. So one scaled entry of $X$ converges to $g$, and two entries in different rows and columns converge to independent copies, whatever the angle between the two columns, because they use different rows of the block. Pairs that share a row or column are a vanishing proportion, so a second moment argument proves the claim.

Since $\av X^2\to s^2$, the empirical second moment also converges, and with it the average of $(|x|-A)_+^2$. The bound in \eqref{tails} follows from $\E g^4=3s^4$. Sampling without replacement preserves weak convergence when $m\ge n$, and so do changes that satisfy \eqref{corr}, as one sees by testing bounded Lipschitz functions. The median therefore converges, and $\PP(|g|\le s/2)\le1/\sqrt{2\pi}<1/2$ gives $2\med|g|\ge s$. The last bound in \eqref{tails} is deterministic, since clipping changes a difference $x$ of scaled entries into one of size at most $2A\min\{1,|x|\}$.
\end{proof}

\begin{lemma}[Radii are valid]\label{valid}
For a fixed program let $C^0$ be its prediction from clean data. At the orders where the program is used,
\[
 r=\av{C^0-T_AX}+2(2\med|g|)^2/A+o_{\PP}(1)\qquad\text{and}\qquad(\av{C-X}-r)_+\pto0 .
\]

\end{lemma}
\begin{proof}
The chance of skipping an eligible program because $\Omega$ is too small is $o(1)$ by Chebyshev's inequality. Otherwise the split of clean data can be coupled to independent sampling of the two sets. Filters of singular values are Lipschitz in Frobenius norm when the scalar function is Lipschitz: pass to the symmetric dilation, and note that in the eigenbases of two symmetric matrices the entries of the difference are multiplied by divided differences. So a fixed program has a Lipschitz constant that does not depend on $n$ or $\Gamma$, and \eqref{tails} gives $\av{C-C^0}=o_{\PP}(1)$.

For independent sampling, condition on $X$ and $\Gamma$. The number $\av{P_{\Gamma'}(C^0-T_AX)}^2/\tau$ has mean $\av{C^0-T_AX}^2$, because $C^0$ and $T_AX$ agree on $\Gamma$, and its variance is at most $16A^4/(\tau n^2)$. Returning to the received data costs $o_{\PP}(1)$ by \eqref{tails}, which proves the formula for $r$. The second claim follows from \eqref{tails} and $\sqrt3s^2/A\le2(2\med|g|)^2/A$. Independence was used only for the clean data.
\end{proof}

\begin{lemma}[A good program exists]\label{witness}
Let $b\ge d(\nu)$ and $b>0$. For every $u>0$ there is a fixed program whose radius satisfies $r<u$ with probability tending to one.
\end{lemma}
\begin{proof}
Put $e=(u/8)^2$. If $\frac{1-b}bs^2<e/2$, take $T=0$ and a rational $\beta<b$ close to $b$. This covers $s=0$ and $b=1$. Otherwise consider the compact interval $I=[e/2,\frac{1-b}bs^2+1]$ of variances. By Lemma~\ref{room}, $\sup_q\rho_q(v)>1-d(\nu)\ge1-b$ for every $v\in I$. The functions $\rho_q$ are continuous on $I$, since the Gram matrices of the odd powers are positive definite and vary continuously, and they increase with $q$. By compactness one $q$ gives $\rho_q>1-b$ on all of $I$, with a positive margin. Choose a rational $\beta<b$ so close to $b$ that $v_0=\frac{1-\beta}\beta s^2$ lies in $I$ and $\rho_q>1-\beta$ on $I$ with a positive margin. With the filters \eqref{filter}, the variances \eqref{contract} decrease by a fixed factor at each step while they remain in $I$. Stop when $v_T<e/2$. In both cases Lemma~\ref{transfer} gives $\av{Z_T-X}<u/8$ with high probability, for clean and unclipped data and real polynomials.

Four changes turn this into a program of Step 2, and each has a small effect. First, clip the argument of $f_i$ at an integer $K_i$ beyond the support of the limiting singular law at that step. By weak convergence and a bound on a higher moment this changes each filter by $o_{\PP}(1)$ at the ideal input, and the Lipschitz bounds carry the change through the recursion. Secondly, approximate the coefficients by rational numbers, uniformly on the clipping intervals. Together these keep the final error below $u/4$. Thirdly, choose $\tau$ with $\beta+(1-\beta)\tau<b$. Finally, clip the data at $A$. This changes the output by at most a constant times $\av{X-T_AX}$, with a constant that does not depend on $A$, and clipping the prediction and the target together does not increase their distance. By \eqref{tails} and Lemma~\ref{valid}, $r<u$ with high probability once $A$ is large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:approx}(a)]
If $b=0$ then $d(\nu)=0$, and since $\nu$ is symmetric this forces $\nu=\delta_0$. Then $\av X\to0$, and the result follows from the last projection or from the case $m<n$.

Let $b>0$. For a program used, put $\zeta_j=(\av{C_j-X}-r_j)_+$, and put $\zeta_j=0$ for a program that was skipped. For the last ball let $\zeta_0=(\av X-\hat s)_+$, which tends to zero by Lemma~\ref{scale}. Projection onto the $j$th ball puts the iterate within $2r_j+\zeta_j$ of $X$. Each later projection, onto the ball of some $i<j$, increases this distance by at most $\zeta_i$, because projections onto convex sets do not increase distances and $X$ is within $\zeta_i$ of that ball. Hence
\[
 \av{\widehat X-X}\le2r_j+\sum_{i\le j}\zeta_i .
\]
Given $u>0$, let $j$ be the index of the program in Lemma~\ref{witness}. It does not depend on $n$, so the sum has a fixed number of terms and tends to zero by Lemma~\ref{valid}, while $r_j<u$ with high probability. Since $u$ is arbitrary, the theorem follows. The algorithm did not use $\nu$, so it works along every subsequence, and a sequence with several limit laws needs only $b\ge d(\nu)$ for each.
\end{proof}

The backward projection is related to methods that select an estimator from nested confidence sets, such as that of Su, Srinath and Krishnamurthy \cite{Lepski}. Here the balls need not have a common point, and validity is needed only for each fixed initial part of the list.

\subsection{How much corruption is tolerable}

Theorem~\ref{th:approx}(a) requires the corruption $h_n$ to vanish. The algorithm degrades continuously at zero corruption, but no method survives a fixed positive fraction of replacements at all accuracies.

\begin{proposition}[Small fixed corruption]\label{continuity}
Fix a sequence that satisfies the hypotheses of Theorem~\ref{th:approx}(a). For every $\eps>0$ there is $\delta>0$ such that $\sup\PP\{\av{\widehat X-X}>\eps\}\to0$, where the supremum is over all measurable rules for changing the data with $h_n\le\delta$.
\end{proposition}
\begin{proof}
Let $b=0$. Then every limit point of $\nu_n$ is $\delta_0$, so $\av X\to0$. For $m<n$ the algorithm returns zero. Otherwise the upper quartile of the clean numbers $\sqrt n\,|X_{ij}|$ on $\Omega$ tends to zero in probability, because the mean of their squares over $\Omega$ has expectation $\av X^2$. If $h_n\le\delta$, at most a fraction $\sqrt\delta$ of the scaled observations move by more than $\delta^{1/4}$. For $\sqrt\delta<\frac14$ this gives $\hat s\le2\delta^{1/4}+o_{\PP}(1)$, uniformly over the allowed changes. The result lies in the ball of radius $\hat s$, which proves the claim for small $\delta$. From now on let $b>0$.

Suppose first that $\nu_n\Rightarrow\nu$. Choose $u<\eps/4$ and the program of Lemma~\ref{witness}. For $h_n\le\delta$, each clipped data matrix differs from its clean version by at most $2A\sqrt\delta$, and through the fixed initial part of the list this changes radii and predictions by at most a constant times $\sqrt\delta$. At most a fraction $\sqrt\delta$ of the scaled observations move by more than $\delta^{1/4}$, so the median lies between the clean quantiles at $\frac12\pm2\sqrt\delta$, moved outward by $\delta^{1/4}$. Both tend to the clean median as first $n\to\infty$ and then $\delta\to0$. So all changes are bounded by a quantity that vanishes with $\delta$, plus $o_{\PP}(1)$, and the proof of the theorem goes through.

In general, suppose that no $\delta$ works. For each $j$ choose a subsequence with corruption at most $1/j$ and probability of failure bounded away from zero, along which $\nu_n\Rightarrow\nu^{(j)}$, and let $\nu^*$ be a limit point of the $\nu^{(j)}$. It is also a limit point of the original sequence. Compare $X$ with the matrix $X^*$ that has the same singular vectors, in the same order, and singular values given by the midpoint quantiles of $|x|$ under $\nu^*$. Along the $j$th subsequence $\av{X-X^*}$ tends to the $L^2$ distance of the quantile functions, which vanishes along a sequence of $j$. The corruption relative to $X^*$ is at most $2/j+(2n^2/m)\av{X-X^*}^2$. The first case, applied to $X^*$ with accuracy $\eps/2$, contradicts the choice of the subsequences for large $j$.
\end{proof}

\begin{proposition}[A fixed fraction of replacements]\label{wipe}
Let $b>0$, $s^2=m_2(\nu)>0$ and $0<\delta<1$. There is a rule that changes at most $\delta m$ of the revealed values, after which every estimator has $\av{\widehat X-X}^2\ge\delta s^2/8$ with probability tending to one. This holds even if $b=1$ and $S$ is known.
\end{proposition}
\begin{proof}
Set all revealed values in the first $k=\lfloor\delta n/2\rfloor$ rows to zero. With probability $1-o(1)$ this changes at most $\delta m$ values, and otherwise the rule does nothing. The law of $X$ does not change if these rows are multiplied by independent fair signs. On the main event the data carry no information about the signs, even if $S$ and the rows up to sign are known. For each of the $k$ rows, at least one of the two signs gives a squared error of at least the squared length of the row. The squared lengths are at most $L^2$, and their sum divided by $n$ tends to $\delta s^2/2$. Given everything but the signs, the sum of the squared lengths over the rows with a bad sign, divided by $n$, has mean at least $\delta s^2/4-o(1)$ and variance $O(1/n)$.
\end{proof}

\section{Gaussian measurements}\label{sec:gauss}

We now prove Theorem~\ref{th:gauss}(a). The matrix $X$ is fixed, the data are $y=B\operatorname{vec}(X)+e$, and matrices are identified with vectors of length $N$. A clean measurement has variance $\av X^2/n$. The algorithm is the one of Section~\ref{sec:algo} with the pilot entries replaced by a block of measurements. The analysis is easier, because the row space of a Gaussian matrix is uniformly random and can be exposed one direction at a time. We follow the argument of Kline \cite[Section 2, Coupling a Haar projection]{MC} and give the details for nonlinear filters.

\subsection{The iteration with a random projection}

Fix $0<\beta<1$, let $B_0$ be the first $k=\lfloor\beta N\rfloor$ rows of $B$, and let $P=B_0^\dagger B_0$ be the projection onto their span, where $\dagger$ is the Moore--Penrose inverse. It is a uniformly random projection of rank $k$. In \eqref{update} replace $P_\Gamma$ by $P$, starting from $Z_0=PX/\beta$. With $\omega^2=(1-\beta)/\beta$ and
\[
 \mathcal W=(I-P/\beta)/\omega,\qquad Q_0=-X,\qquad Q_{i+1}=f_i[Z_i]-X,
\]
the iteration reads $Z_i=X+\omega\mathcal WQ_i$. Use the filters \eqref{filter} for the variances \eqref{contract}, each clipped beyond the support of its reference law. Clipping does not change the limits in \eqref{orth}, and it makes the filters Lipschitz in $\av\cdot$.

\begin{lemma}\label{dense-iteration}
For each fixed $i$, $\av{Z_i-X}^2\to v_i$ in probability.
\end{lemma}
\begin{proof}
We build a reference process and couple it to the iteration. Take independent matrices $G_1,G_2,\dots$ with independent $N(0,1/n)$ entries. Start with $q_0=-X$. Given $q_i$, expand it in the orthonormal directions $a_j$ found so far, and if the limiting norm of the remainder is positive, normalize the remainder and add it as a new direction. So
\[
 q_i=\sum_jc_{ij}a_j+o_{\PP}(1),\qquad g_i=\sum_jc_{ij}G_j,\qquad q_{i+1}=f_i[X+\omega g_i]-X,
\]
with deterministic coefficients and errors measured in $\av\cdot$. Each $a_j$ is formed before its own $G_j$ is drawn. Pairings of polynomials in $X$ and the $G_j$ have deterministic limits by the Gaussian trace recursion, as in the proof of \cite[Lemma 2.8]{MC}, applied with $X$ in diagonal form and with only equal matrices paired. This includes the clipped filters, which at their Gaussian inputs differ from the original polynomials by $o_{\PP}(1)$. The matrix $\omega g_i$ has independent Gaussian entries of variance $\omega^2\sum_jc_{ij}^2/n$, and by induction this is $v_i/n$.

Every $q_{i+1}$ is asymptotically orthogonal to every $G_j$ used so far. For $g_i$ this is \eqref{orth}. For the other directions, regress $G_j$ on $g_i$. The remainder is independent of $g_i$, so its pairing with $q_{i+1}$ vanishes by a conditional variance bound. Later matrices are independent of the past, and $q_0$ has vanishing pairing with all of them. So the $a_j$ and the $G_j$ together are asymptotically orthonormal.

Now expose $P$ along these directions so that $\av{\mathcal Wa_j-G_j}\to0$ for each $j$. After finitely many steps the exposed space is spanned by orthonormal pairs that approximate $a_j/\sqrt n$ and $G_j/\sqrt n$, and on its complement the rest of $P$ is a uniformly random projection of the remaining rank. Let $x$ be the normalized component of the new $a_j$ orthogonal to the exposed space, and let $w$ be the normalized component of $G_j$ orthogonal to that space and to $x$. Put
\[
 Px=\kappa x-\sqrt{\kappa(1-\kappa)}\,w,\qquad Pw=-\sqrt{\kappa(1-\kappa)}\,x+(1-\kappa)w,
\]
where $\kappa$ is distributed as the squared length of the projection of a unit vector onto a random subspace of the remaining rank, independently of the rest. By rotation invariance this is the right conditional law. Since $\kappa\to\beta$ and the exposed space has bounded dimension, the coupling has the stated property. If the new component vanishes, which is an exceptional event, use any fresh unit vector.

The operators $\mathcal W$ are bounded, so $\av{\mathcal Wq_i-g_i}\to0$. Since $Q_0=q_0$ and the filters are Lipschitz, induction gives $\av{Q_i-q_i}\to0$ and $\av{Z_i-X-\omega g_i}\to0$.
\end{proof}

\subsection{The algorithm for Gaussian data}

The algorithm differs from that of Section~\ref{sec:algo} only in how a program uses the data. If $m<n$ return $0$. The final ball has center $0$ and radius $2\med_i\sqrt n|y_i|$. A program consists of rational $\beta,\tau>0$ with $\beta+\tau<1$, an integer $A\ge1$ and clipped rational filters. Take the first $k=\lfloor\beta N\rfloor$ rows as pilot rows and the next $l=\lfloor\tau N\rfloor$ as validation rows. Skip the program if $kl=0$ or $k+l>m$. Write $B_0,B_1$ and $y_0,y_1$ for the two blocks, let $Y_0=B_0^\dagger T_Ay_0$, and compute
\[
 Z_0=Y_0/\beta,\qquad Z_{i+1}=f_i[Z_i]+\beta^{-1}(Y_0-Pf_i[Z_i]),\qquad C=Z_T .
\]
The radius of the program is $r=2\med_{j\le l}\sqrt n\,|(B_1C-y_1)_j|$.
The backward projections are as before.

\begin{proof}[Proof of Theorem~\ref{th:gauss}(a)]
For a fixed program, $\|B_0^\dagger\|_{\op}$ and $\|B_1\|_{\op}$ are bounded by constants with probability tending to one. The bound on the norm follows from nets of $9^{m+N}$ pairs of points and the Gaussian tail. For the pseudoinverse, the Gaussian density gives $\PP(\|B_0^\top x\|\le2a)\le(C_0a)^N$ for a fixed unit vector $x\in\R^k$, and a net at scale $a/K$ on the event $\|B_0\|_{\op}\le K$ finishes the argument when $a$ is a small constant, since $\beta<1$.

Let $C^0$ be the prediction from clean data with the same clipping. The change in $T_Ay_0$ has norm at most $2A\sqrt{h_n}\sqrt n$, so $\av{C-C^0}\to0$. Given the pilot rows, the numbers $\sqrt n(B_1(C^0-X))_j$ are independent normal variables with standard deviation $\av{C^0-X}$. The mean square of the change caused by $C-C^0$ is at most $(N/l)\|B_1\|_{\op}^2\av{C-C^0}^2=o_{\PP}(1)$, and the errors in $y_1$ have truncated mean square at most $(m/l)h_n$. So the fraction of scaled residuals that change by more than any fixed amount vanishes, and bracketing the median by nearby quantiles gives
\[
 r=2\med|N(0,1)|\ \av{C^0-X}+o_{\PP}(1).
\]
The constant is greater than one, so the radii are valid in the sense of Lemma~\ref{valid}. The same reasoning, applied to all measurements, justifies the final ball.

If $b>0$, the proof of Lemma~\ref{witness} gives $q$, a rational $\beta<b$ and a fixed number of steps for any target accuracy. Lemma~\ref{dense-iteration} replaces Lemma~\ref{transfer}. Rational coefficients cost little as before, and $\tau$ is chosen below $b-\beta$. The change in the clean data due to $T_A$ has squared norm divided by $n$ tending to $\beta\,\E(|g|-A)_+^2$ with $g\sim N(0,m_2(\nu))$, which is small for large $A$. So there are fixed programs with arbitrarily small radii, and the argument with backward projections finishes the proof. If $b=0$, then $\nu=\delta_0$ and the last projection suffices.
\end{proof}

\subsection{The count for a given rank}

If only the rank is prescribed, the worst case is a matrix whose positive singular values are spread out. This gives the count that Romanov and Gavish \cite[p.~16]{RG} conjectured to be asymptotically tight, in the following setting.

\begin{corollary}\label{rankcount}
Fix $0<a<1$, $L>0$ and ranks $k_n$ with $k_n/n\to a$. Consider Gaussian measurements of deterministic $n\times n$ matrices of rank at most $k_n$ and operator norm at most $L$, with $m/N\to b$. If $b\ge a(2-a)$, the algorithm of Theorem~\ref{th:gauss} recovers each sequence of such matrices with vanishing error, in probability and uniformly over the class. If $b<a(2-a)$, no method does.
\end{corollary}
\begin{proof}
Every limit law has mass at least $1-a$ at zero, so $d(\nu)\le1-(1-a)^2=a(2-a)$. Since the theorem applies to every sequence, it applies to a nearly worst matrix at each order, which gives uniformity. For the converse take $k_n$ positive singular values spaced evenly in $[L/2,L]$ and the others zero. Then the only atom of $\nu$ is at zero, $d(\nu)=a(2-a)$, and Theorem~\ref{th:gauss}(b) applies.
\end{proof}
The matrix is fixed before the measurements are drawn. We do not claim that one draw of $B$ serves all matrices at once.

\section{Exact recovery in polynomial time}\label{sec:convex}

Theorem~\ref{th:exact} says that slightly more than $D$ entries determine $X$, but it gives no way to find it. In this section we prove Theorem~\ref{th:convex}, which finds $X$ in polynomial time when distinct singular values stay apart and the singular vectors are evenly spread. The matrix $X$ is fixed, and only the revealed positions and the choices of the algorithm are random. The algorithm solves a list of convex programs, one of which has $X$ as its exact solution, and then recognizes $X$ among the solutions. It is not told the singular values or their multiplicities.

The convex program is easiest to describe for an orthogonal matrix $X$. A small change of $X$ has a part along the set of orthogonal matrices and a part normal to it, of the form $XM$ with $M$ symmetric. Consider the sum of the $\lfloor n/2\rfloor$ largest singular values. All singular values of $X$ are equal, so this convex function has a corner at $X$, and it can charge at first order for every normal change except a multiple of $X$ itself. There are $n(n+1)/2$ normal directions and, above the threshold, fewer missing entries than that. A random set of positions sees the normal directions evenly, so every change of the missing entries has a substantial normal part and is charged for it. It remains to cancel the first-order effect of the function in all other directions, which a linear term can do. The right one is given by $\theta X$ with $\theta=\lfloor n/2\rfloor/n$, and we do not know $X$. We replace $\theta X$ by an approximation $A$ from the iteration of Section~\ref{sec:algo}, and we show that the small error of $A$ can be corrected exactly by a normal direction, with the help of revealed entries that were held back when $A$ was computed. The matrix $X$ is then the exact minimizer although $A$ is only approximate. This use of held-back entries comes from Kline \cite[Sections 4 and 6]{MC}.

For other matrices the function must have a corner at each repeated singular value. A sum of the $r$ largest singular values has a corner when $r$ falls inside a block of equal ones, wherever the block lies and whatever the common value is. So it is enough to guess a few numbers $r/n$ to a fixed accuracy, and the guesses can be listed. Other guesses can give other solutions, and we remove the wrong ones in two steps. Entries that were kept from all the programs eliminate every solution that differs from $X$ in many positions. A solution that differs from $X$ in a few positions only cannot have the same large multiplicities as $X$, because the singular vectors of $X$ are spread over all coordinates, and this singles out $X$.

The even spread of the singular vectors is used for four things: to run the iteration, to see that the missing entries respond to the normal directions, to keep errors from concentrating on a few positions, and to recognize $X$ at the end. The first needs an argument of its own, because Section~\ref{sec:algo} analyzes the iteration for random singular vectors. Appendix~\ref{app:fixed} shows that it does the same on $X$ as on a random matrix with the same singular values.

\subsection{Isolated singular values}

The argument does not need all singular values to stay apart. It gives credit for those that do. For $\kappa>0$ call a singular value \emph{isolated} if its distance from every other distinct singular value is at least $\kappa$ and it is either zero or at least $\kappa$. Choose any set of isolated singular values and call them \emph{counted}. Let $z$ be the multiplicity of zero if zero is counted, and $z=0$ otherwise. Let $m_1,m_2,\dots$ be the multiplicities of the counted positive singular values, and put
\begin{equation}\label{Dkappa}
 D_*=N-z^2-\tfrac12\sum_jm_j(m_j+1).
\end{equation}
If every singular value is isolated and counted, then $z+\sum_jm_j=n$ and \eqref{D} gives $D_*=D$. In general $D_*\ge D$. The choice is made in the proof only, and the algorithm does not know it.

When singular values may be close to each other, we measure the spread of the singular vectors for whole groups of them. For a matrix $Y$ of order $n$ let
\[
 \mathcal D(Y)=\begin{pmatrix}0&Y\\Y^\top&0\end{pmatrix},
\]
a symmetric matrix of order $2n$ whose eigenvalues are the numbers $\pm\sigma_i(Y)$, where $\sigma_i(Y)$ are the singular values of $Y$. For an interval $J\subseteq\R$, which may be a single point, let $\Pi_J$ be the spectral projection of $\mathcal D(X)$ for $J$. We assume that
\begin{equation}\label{spreadI}
 \Bigl\|\Pi_J-\frac{\operatorname{rank}\Pi_J}{2n}I\Bigr\|_{\max}\le\frac{\mu_n}{\sqrt n}\qquad\text{for every interval }J,
\end{equation}
where $\|\cdot\|_{\max}$ is the largest absolute value of an entry, and that
\begin{equation}\label{spreadF}
\begin{minipage}{.86\linewidth}
for every counted singular value $s$ the fourth powers of the entries in each row and in each column of the matrices \eqref{spreadmat} add up to at most $C/n$.
\end{minipage}
\end{equation}
A positive singular value $s_i$ gives the eigenvectors $(u_i,\pm v_i)/\sqrt2$ of $\mathcal D(X)$, and a zero singular value gives $(u_i,0)$ and $(0,v_i)$. So for $s>0$ the projection $\Pi_{\{s\}}$ has the blocks $\frac12P_s$, $\frac12Q_s$ and $\frac12\Psi_s$, and $\Pi_{\{0\}}$ has the blocks $P_0$ and $Q_0$. By \eqref{spreadI} the entries of the matrices \eqref{spreadmat} are therefore at most $2\mu_n/\sqrt n$ for every $s$. Conversely, under the hypotheses of Theorem~\ref{th:convex} $\mathcal D(X)$ has at most $1+2L/\delta$ distinct eigenvalues, and adding up their contributions gives \eqref{spreadI} with $(1+2L/\delta)\mu_n$ in place of $\mu_n$.

\begin{theorem}[Isolated singular values]\label{th:isolated}
Fix $L,\kappa,C>0$ and numbers $\mu_n=n^{o(1)}$. For each $n$ let $X$ be a fixed matrix with singular values $s_i\le L$ that satisfies \eqref{spreadI} and \eqref{spreadF}, and let $m\ge D_*+\kappa n^2$. Assume \cite[Theorem 1.1]{Bl}. Then the algorithm of Theorem~\ref{th:convex} finds $X$ in the sense of that theorem. The convergence is uniform in $X$ and $m$ for given $L$, $\kappa$, $C$ and $\mu_n$.
\end{theorem}

Theorem~\ref{th:convex} for fixed matrices is the case $\kappa=\delta$, in which every singular value is isolated and counted. If only zero is known to be isolated, the count is the one for matrices of given rank.

\begin{corollary}[Unknown rank]\label{unknownrank}
Let $0<c<L$, $0\le a<1$ and $b>a(2-a)$ be fixed. Suppose that $k$ singular values are positive, that these lie in $[c,L]$, and that $k/n\to a$ and $m/N\to b$. Let $X$ be a fixed matrix that satisfies \eqref{spreadI} and, for the singular value zero, \eqref{spreadF}, with numbers $\mu_n=n^{o(1)}$ and a constant $C$, or let $X$ have random singular vectors. Assume \cite[Theorem 1.1]{Bl}. Then the algorithm of Theorem~\ref{th:convex} finds $X$ in the sense of that theorem. It is told neither the rank nor $c$.
\end{corollary}
\begin{proof}
For $\kappa\le c$ zero is isolated. If only zero is counted, then $D_*=N-(n-k)^2=(a(2-a)+o(1))N$. Take $\kappa$ smaller than $c$ and than $b-a(2-a)$ and apply Theorem~\ref{th:isolated}. Random singular vectors satisfy both conditions with probability tending to one by Lemma~\ref{flat}.
\end{proof}

If the singular values that are not counted have multiplicities $o(n)$, uniformly, then $D_*=D+o(n^2)$, and the algorithm still works down to the exact threshold. The third row of the table in Section~\ref{sec:intro} is an example. Only zero is isolated there, and $D_*/n^2\to3/4$. On the other hand, if half of the singular values are $1$ and the other half are $1+1/n$, then $D/n^2\to3/4$, but no singular value is isolated for large $n$ and Theorem~\ref{th:isolated} says nothing.

\subsection{The algorithm}

For $0\le r\le n$ let $\|Y\|_{(r)}$ be the sum of the $r$ largest singular values of $Y$. This is the largest value of $\langle G,Y\rangle=\tr(G^\top Y)$ over the matrices $G=\sum_{i\le r}x_iy_i^\top$ with orthonormal $x_1,\dots,x_r$ and orthonormal $y_1,\dots,y_r$, so it is a convex function of $Y$. Put $\ell=\lceil\log_2n\rceil$. The algorithm receives $n$, $\Omega$, the revealed entries and $\eps\in(0,1)$, and works with the tolerance $\tau=\eps/n^2$. Its random choices are made once and do not depend on $\eps$.

\paragraph{Step 1: test set.} If $n<4$, return $0$. Return $0$ also if $m<\lceil N/\ell\rceil$ or if the squares of the revealed entries add up to more than $n^4$. Otherwise choose a uniformly random set $\Gamma'$ of $\lceil N/\ell\rceil$ positions in $\Omega$, and let $\Omega_0=\Omega\setminus\Gamma'$.

\paragraph{Step 2: candidates.} List all descriptions, written as strings over a finite alphabet, in order of length. A description consists of a number $e\in\{0,1\}$, a finite list of distinct rational numbers $u_j\in(0,1)$, a dyadic rate $\beta\in(0,1)$, and finitely many odd polynomials $f_0,\dots,f_{T-1}$ and $f_*$ with rational coefficients. We allow $T=0$, and we write $T$ and the degrees in unary, so that the length of a description bounds them. Go through the first $n$ descriptions. For each, draw a number from the binomial law with $N$ trials and probability $\beta$, and skip the description if this number is larger than $|\Omega_0|$. Otherwise let the pilot set $\Gamma$ consist of that many uniformly random positions of $\Omega_0$, run the iteration \eqref{update} from $Z_0=P_\Gamma X/\beta$, and put $A=f_*[Z_T]$. Skip the description also if $\|A\|_F>n^2$. In the remaining case let $Y$ be the minimizer of
\begin{equation}\label{program}
 \mathcal L(Y)=f(Y)-\langle A,Y\rangle+\frac{\|Y\|_F^2}{2n^2},\qquad f(Y)=e\,\|Y\|_{(n)}+\sum_j\|Y\|_{(\lfloor u_jn\rfloor)},
\end{equation}
among all matrices $Y$ that have the revealed entries at the positions in $\Omega_0$. It is unique because $\mathcal L$ is strongly convex. Compute $\widehat Y$ with $\|\widehat Y-Y\|_F\le\tau$, as explained in Section~\ref{sec:compute}.

\paragraph{Step 3: selection.} Keep the candidates $\widehat Y$ whose entries at all positions in $\Gamma'$ are within $\tau$ of the revealed ones, and call them survivors. For each survivor sort the $2n$ eigenvalues of $\mathcal D(\widehat Y)$. A \emph{cluster} is a run of at least $n/\ell$ consecutive eigenvalues in this order whose first and last members $x\le y$ satisfy $y-x\le2\tau$. Return the first survivor $\widehat Y$ with the following property. For every cluster of every survivor, with first and last members $x,y$ and $r$ members in all, $\mathcal D(\widehat Y)$ has at least $r$ eigenvalues in
\begin{equation}\label{window}
 [x-R,\,y+R],\qquad R=64\,n\ell\tau .
\end{equation}
If there is no such survivor, return $0$.

\medskip
The selection step does not know which multiplicities $X$ has. It asks the answer to have every large multiplicity that any survivor has. We first show that this rule finds $X$ whenever $X$ is among the solutions, and afterwards that $X$ is among them.

\subsection{Which singular vectors are evenly spread}\label{sec:spread}

Before we begin the proof we show that random singular vectors satisfy the two conditions, and we give examples of fixed matrices that do and of some that do not.

\begin{lemma}[Random singular vectors]\label{flat}
Let $X=USV^\top$ with $0\le s_i\le L$ and independent Haar matrices $U,V$, and let $\kappa>0$ be fixed. With probability tending to one, \eqref{spreadI} holds with $\mu_n=O(\sqrt{\log n})$, and \eqref{spreadF} holds with $C=16$ if all isolated singular values are counted.
\end{lemma}
\begin{proof}
The mean of $\Pi_J$ is $\frac{\operatorname{rank}\Pi_J}{2n}I$, also over each component of $\Gr$ if $n\ge3$. The entries of $\Pi_J$ are Lipschitz functions of $(U,V)$, and since the eigenvalues are deterministic there are only $O(n^2)$ different projections. Concentration of Haar measure on each component \cite[Theorem 5.17]{Meckes} and a union bound prove \eqref{spreadI}.

For \eqref{spreadF}, the part of row $i$ of $P_s-\frac{m_s}nI$ off the diagonal has length at most one and, given its length, a uniformly random direction in dimension $n-1$. A row of $\Psi_s$ has length at most one and a uniformly random direction in dimension $n$. For a uniformly random unit vector in these dimensions the fourth powers of the coordinates add up to at most $8/n$ with probability $1-O(n^{-2})$, by a fourth moment bound for sums of functions of independent Gaussians. The diagonal entries contribute $o(1/n)$ by \eqref{spreadI}. There are at most $1+L/\kappa$ isolated singular values, so a union bound covers all rows. Columns are similar.
\end{proof}

If $X=sO$ with $O$ orthogonal and $s>0$, then $P_s=Q_s=I$, and only the entries of $\Psi_s=O$ matter. For a Hadamard matrix divided by $\sqrt n$ the conditions hold with $\mu_n=C=1$. An example of rank $n/2$ is due to Kline \cite[Appendix A]{SI}. Let $n=2r$ with $r=4^t$ and even $t\ge2$. Walsh matrices give orthogonal matrices $B_1,\dots,B_4$ of order $r$ such that every entry of $B_iB_j^\top$ is $\pm1/\sqrt r$ when $i\ne j$. Put
\[
 X=\frac12\begin{pmatrix}B_1B_3^\top&B_1B_4^\top\\B_2B_3^\top&B_2B_4^\top\end{pmatrix}.
\]
This is a partial isometry of rank $r$. Its entries, and those of $P_1-\frac12I$ and $Q_1-\frac12I$ outside the diagonal blocks of order $r$, have absolute value $1/\sqrt{2n}$. Inside these blocks $P_1-\frac12I$ and $Q_1-\frac12I$ vanish. The matrices for the singular value zero are $\frac12I-P_1$ and $\frac12I-Q_1$. So Theorem~\ref{th:convex} finds $X$ from any fixed fraction of its entries above $5/8$.

Some condition on the singular vectors is needed. If $X$ is diagonal with diagonal entries $\pm1$, then an entry on the diagonal that is not revealed can have either sign. A random sample of a fixed fraction below one misses many of them, so no method finds all matrices of this kind. A bound on the entries of $X$ alone is not enough either. Let $n=2r$, let $O$ be a Hadamard matrix of order $r$ divided by $\sqrt r$, and let $X$ have the diagonal blocks $O$ and $ue_1^\top$, where $e_1$ is the first unit vector and the entries of $u$ are $\pm1/\sqrt r$. The entries of $X$ are at most $\sqrt{2/n}$ in absolute value and its positive singular values are all one, but an entry of $u$ that is not revealed can again have either sign. Here $Q_1$ has a diagonal entry equal to one, and \eqref{spreadI} fails.

For the rest of this section $X$ is a fixed matrix that satisfies the hypotheses of Theorem~\ref{th:isolated}. In Section~\ref{sec:recognize} what holds for large $n$ holds from some $n$ on that depends only on $L$, $\kappa$, $C$ and the numbers $\mu_n$. From Section~\ref{sec:corners} on we work along a subsequence, and there it may also depend on the subsequence. Section~\ref{sec:compute} shows that the probability of success still tends to one uniformly in $X$ and $m$.

\subsection{Recognizing the matrix in a list}\label{sec:recognize}

By \eqref{spreadI} a vector with few nonzero coordinates cannot be nearly orthogonal to a large group of eigenvectors of $\mathcal D(X)$.

\begin{lemma}[Sparse vectors]\label{sparse}
For large $n$ the following holds. If the interval $J$ contains at least $n/(2\ell)$ eigenvalues of $\mathcal D(X)$, counted with multiplicity, then $\|\Pi_Jv\|\ge\ell^{-1}\|v\|$ for every vector $v$ with at most $2\ell^3$ nonzero coordinates.
\end{lemma}
\begin{proof}
On a set of at most $2\ell^3$ coordinates the matrix $\Pi_J-\frac{\operatorname{rank}\Pi_J}{2n}I$ has operator norm at most $2\ell^3\mu_n/\sqrt n=o(1/\ell)$. So $\|\Pi_Jv\|^2=v^\top\Pi_Jv\ge(\frac1{4\ell}-o(\frac1\ell))\|v\|^2\ge\ell^{-2}\|v\|^2$ for large $n$.
\end{proof}

\begin{lemma}[Selection]\label{choose}
Suppose that at most $n$ matrices $Y_1,Y_2,\dots$ are computed from $\Omega_0$, the entries of $X$ in $\Omega_0$ and independent random choices, and that each agrees with $X$ on $\Omega_0$. There is an event of probability tending to one on which the following holds for every $\eps\in(0,1)$. If $X$ is among the $Y_i$ and $\|\widehat Y_i-Y_i\|_F\le\tau$ for each $i$, then Step~3 applied to the matrices $\widehat Y_i$ returns a matrix within $\eps$ of $X$ in Frobenius norm.
\end{lemma}
\begin{proof}
For each $i$ mark the $\ell^3$ positions outside $\Omega_0$ at which $|Y_i-X|$ is largest. Given $\Omega_0$ and the matrices $Y_i$, the test set is a uniformly random set of $\lceil N/\ell\rceil$ positions outside $\Omega_0$. It misses all marked positions of a given $Y_i$ with probability at most $(1-\ell^3/N)^{N/\ell}\le e^{-\ell^2}$. So with probability tending to one it contains a marked position of every $Y_i$. We assume this. It does not depend on $\eps$. We also take $n$ so large that Lemma~\ref{sparse} applies.

If $\widehat Y_i$ survives, then $|Y_i-X|\le2\tau$ on the test set, hence at some marked position, and hence at every position that is not marked. Therefore
\begin{equation}\label{EF}
 \mathcal D(\widehat Y_i)=\mathcal D(X)+E+F,\qquad\|F\|_{\op}\le3n\tau,
\end{equation}
where $E$ is the dilation of the error $Y_i-X$ at the marked positions. The range of $E$ consists of vectors supported on a set of at most $2\ell^3$ coordinates, and $E$ has rank at most $2\ell^3$. We know nothing about its size.

\emph{The matrix $X$ passes.} Let $X=Y_{i_0}$. Clearly $\widehat Y_{i_0}$ survives. Take a cluster of a survivor, with $r$ members, and let $u$ be the midpoint of its first and last member. In the notation \eqref{EF} for this survivor, $\mathcal D(X)+E$ has at least $r$ eigenvalues within $w=4n\tau$ of $u$. Let $\mathcal V$ be the span of $r$ corresponding eigenvectors, and let $P$ be the spectral projection of $\mathcal D(X)$ for $[u-w,u+w]$. On the kernel of $E$ in $\mathcal V$, which has dimension at least $r-2\ell^3$, the matrix $\mathcal D(X)-uI$ has norm at most $w$. So the rank of $P$ is at least $r-2\ell^3\ge n/(2\ell)$ for large $n$, and Lemma~\ref{sparse} applies to $P$. For a unit vector $v\in\mathcal V$ it gives
\[
 \ell^{-1}\|Ev\|\le\|PEv\|\le\|P(\mathcal D(X)+E-uI)v\|+\|P(\mathcal D(X)-uI)v\|\le2w .
\]
Hence $\|(\mathcal D(X)-uI)v\|\le(1+2\ell)w$ on $\mathcal V$, and $\mathcal D(X)$ has at least $r$ eigenvalues within $(1+2\ell)w$ of $u$. The eigenvalues of $\mathcal D(\widehat Y_{i_0})$ differ from these by at most $\tau$, and $(1+2\ell)w+\tau\le13n\ell\tau\le R$. So $\widehat Y_{i_0}$ has the property in Step~3, and the algorithm returns some survivor.

\emph{Whatever passes is close to $X$.} Since $m\le N$, the hypothesis $m\ge D_*+\kappa N$ gives $z^2+\frac12\sum_jm_j(m_j+1)\ge\kappa N$, and at most $1+L/\kappa$ singular values are counted. So one of them, $\lambda$ say, has multiplicity at least $cn$, where $c>0$ depends only on $\kappa$ and $L$. Let $r$ be its multiplicity as an eigenvalue of $\mathcal D(X)$. All other eigenvalues of $\mathcal D(X)$ are at distance at least $\kappa$ from $\lambda$. For large $n$ the matrix $\mathcal D(\widehat Y_{i_0})$ has a cluster with $r$ members in $[\lambda-\tau,\lambda+\tau]$. If the algorithm returns $\widehat Y$, then $\mathcal D(\widehat Y)$ has at least $r$ eigenvalues within $\tau+R$ of $\lambda$. In the notation \eqref{EF} for $\widehat Y$, the matrix $\mathcal D(X)+E$ has at least $r$ eigenvalues within $w'=70n\ell\tau$ of $\lambda$. Let $Q$ be the projection onto the span $\mathcal V$ of $r$ corresponding eigenvectors, and let $P$ now be the projection onto the eigenspace of $\mathcal D(X)$ for $\lambda$. Since $P(\mathcal D(X)-\lambda I)=0$, for unit $v\in\mathcal V$
\[
 \ell^{-1}\|Ev\|\le\|PEv\|=\|P(\mathcal D(X)+E-\lambda I)v\|\le w',\qquad
 \kappa\|(I-P)v\|\le\|(\mathcal D(X)-\lambda I)v\|\le(1+\ell)w' .
\]
So $\|EQ\|_{\op}\le\ell w'$ and $\|(I-P)Q\|_{\op}\le(1+\ell)w'/\kappa=O(\ell^2/n)$. The projections $P$ and $Q$ have equal rank, and therefore $\|P-Q\|_{\op}=\|(I-P)Q\|_{\op}=o(1/\ell)$. By Lemma~\ref{sparse}, $\|Qv\|\ge\frac1{2\ell}\|v\|$ for every vector $v$ in the range of $E$ when $n$ is large. Since $E$ and $Q$ are symmetric,
\[
 \|E\|_{\op}\le2\ell\,\|QE\|_{\op}=2\ell\,\|EQ\|_{\op}\le2\ell^2w'=140\,n\ell^3\tau .
\]
Hence $\|\widehat Y-X\|_F\le\sqrt n\,(140n\ell^3+3n)\tau\le n^2\tau=\eps$ for large $n$.
\end{proof}

The lemma does not ask how the list was made, and it does not use the hypothesis from \cite{Bl}. One counted singular value of multiplicity proportional to $n$ is enough for it.

\subsection{A convex program with the right solution}\label{sec:corners}

It remains to show that, with probability tending to one, $X$ is among the solutions computed in Step~2. For this it is enough that every subsequence of the orders $n$ has a further subsequence along which it is true. We may therefore pass to subsequences, and we use this to fix several quantities. Along the subsequence let $m/N\to b$ and $\nu_n\Rightarrow\nu$, let the number of counted singular values be constant, and let these values, their proportions, and the proportions of singular values above each of them converge. Singular values whose proportion tends to zero are no longer counted from here on. This changes $D_*$ by $o(N)$. Let $a_1>\dots>a_k$ be the positive counted singular values that remain, and let $h_j$ be the number of singular values greater than $a_j$. Let $U_j$ and $V_j$ consist of the left and right singular vectors that belong to $a_j$, and write $P_j=U_jU_j^\top$, $Q_j=V_jV_j^\top$, $\Psi_j=U_jV_j^\top$ and $\alpha_j=m_j/n$. For the singular value zero write $P_0$, $Q_0$ and $\alpha_0=z/n$, where $P_0=Q_0=0$ if zero is not counted. Put
\[
 q_n=1-\frac{D_*}N=\frac1N\Bigl(z^2+\tfrac12\sum_{j=1}^km_j(m_j+1)\Bigr)\longrightarrow q .
\]
The hypothesis of Theorem~\ref{th:isolated} gives $b+q\ge1+\kappa$.

We now choose a description. Let $e=1$ if zero is still counted, and $e=0$ otherwise. Let $\beta$ be a dyadic number with $1-q<\beta<b$, and let $p=1-\beta$, so that $p<q$. For each $j\le k$ let $u_j$ be a rational number near the middle of the limiting interval from $h_j/n$ to $(h_j+m_j)/n$, so that for large $n$
\begin{equation}\label{inside}
 \theta_j=\frac{\lfloor u_jn\rfloor-h_j}{m_j}\in\bigl[\tfrac13,\tfrac23\bigr].
\end{equation}
The polynomials will be chosen in Section~\ref{sec:pilot}. All these choices are fixed along the subsequence, so the description has a fixed place in the list. They are made in the proof only. The algorithm finds them by trying all descriptions.

For this $e$ and these $u_j$ the function $f$ in \eqref{program} has a corner at $X$ in the following sense. Let $\Psi_{>j}$ be the sum of $u_iv_i^\top$ over all $i$ with $s_i>a_j$, let $\Psi_+$ be the same sum over all $i$ with $s_i>0$, and put
\begin{equation}\label{centre}
 \Xi=e\,\Psi_++\sum_{j=1}^k\bigl(\Psi_{>j}+\theta_j\Psi_j\bigr).
\end{equation}
For $S=I$ this is a multiple $\theta_1X$ of $X$ with $\theta_1$ close to $\frac12$. Moreover, let
\begin{equation}\label{normal}
 \mathcal B(H)=P_0HQ_0+\tfrac12\sum_{j=1}^k\bigl(P_jHQ_j+\Psi_jH^\top\Psi_j\bigr)-\sum_{j=1}^k\frac{\langle\Psi_j,H\rangle}{m_j}\,\Psi_j .
\end{equation}
In the bases given by the singular vectors, $\mathcal B$ keeps the block of $H$ that belongs to zero and the symmetric part with trace zero of the diagonal block that belongs to each $a_j$, and it removes everything else. It is an orthogonal projection of rank $q_nN-k$. If all singular values are counted, its range is the normal space of $\orb$ at $X$, except for one direction for each positive singular value.

\begin{lemma}[Corners]\label{corner}
If $\mathcal B(W)=W$ and $\|W\|_{\op}\le\frac14$, then $\Xi+W$ is a subgradient of $f$ at $X$.
\end{lemma}
\begin{proof}
Let $r=\lfloor u_jn\rfloor$. If $\Pi$ is an orthogonal projection of rank $r-h_j$ in $\R^{m_j}$, then $G=\Psi_{>j}+U_j\Pi V_j^\top$ is one of the matrices in the definition of $\|\cdot\|_{(r)}$, and $\langle G,X\rangle=\|X\|_{(r)}$. So $G$ is a subgradient of $\|\cdot\|_{(r)}$ at $X$, and so is every convex combination of such matrices. Let $W_j=U_j^\top WV_j$, which is symmetric with trace zero. The eigenvalues of $\theta_jI+W_j$ lie in $[0,1]$ and add up to $\theta_jm_j=r-h_j$. A vector in $[0,1]^{m_j}$ with this sum is a convex combination of vectors with $r-h_j$ ones and zeros elsewhere, so $\theta_jI+W_j$ is a convex combination of projections of rank $r-h_j$. Hence $\Psi_{>j}+\theta_j\Psi_j+U_jW_jV_j^\top$ is a subgradient of $\|\cdot\|_{(\lfloor u_jn\rfloor)}$ at $X$. If $e=1$, then $\Psi_++P_0WQ_0$ is a subgradient of the sum of all singular values at $X$, because $P_0WQ_0$ has norm at most one and lives on the null spaces. The sum of these subgradients is $\Xi+W$.
\end{proof}

\begin{lemma}[Certificate]\label{cert}
Let $I_*\subseteq I$ be sets of positions, where $I_*$ contains the complement of $\Omega_0$, and let $g>0$. Suppose that
\begin{equation}\label{gap}
 \|\mathcal B(H)\|_F^2\ge g\|H\|_F^2\qquad\text{for all }H\text{ supported on }I,
\end{equation}
and that there is a matrix $\Delta$ with $\mathcal B(\Delta)=\Delta$ and $\|\Delta\|_{\op}\le\frac18$ such that $\Xi-A+\Delta$ vanishes on $I_*$. Then
\[
 \mathcal L(X+H)-\mathcal L(X)\ \ge\ \Bigl(\frac{\sqrt g}8-\frac{\|X\|_F}{n^2}\Bigr)\|H\|_F\qquad\text{for all }H\text{ that vanish on }\Omega_0 .
\]
\end{lemma}
\begin{proof}
Let $H\ne0$. Then $\mathcal B(H)\ne0$. By Lemma~\ref{corner}, $\Xi+\Delta+\frac18\mathcal B(H)/\|\mathcal B(H)\|_F$ is a subgradient of $f$ at $X$. Since $H$ is supported on $I_*$,
\[
 f(X+H)-f(X)-\langle A,H\rangle\ge\langle\Xi-A+\Delta,H\rangle+\tfrac18\|\mathcal B(H)\|_F=\tfrac18\|\mathcal B(H)\|_F\ge\tfrac18\sqrt g\,\|H\|_F .
\]
The quadratic term of $\mathcal L$ adds at least $\langle X,H\rangle/n^2\ge-\|X\|_F\|H\|_F/n^2$.
\end{proof}

Since $\|X\|_F\le L\sqrt n$, the right side is positive for large $n$ and $H\ne0$, and then $X$ is the solution of the program. The matrices $\Xi$ and $\Delta$ and the projection $\mathcal B$ are needed only in the proof.

\subsection{Dividing the training set}

Fix a number $\gamma\in(0,1)$ with $p+2\gamma<q$ and $1-p(1-\gamma)^3<b$, which is possible because $p<q$ and $1-p=\beta<b$. Put
\[
 g=\frac{\gamma^2}{64},\qquad K=\frac2\gamma,\qquad M=\frac{16(k+2)}q,\qquad\eta=\frac{\sqrt g}{150\sqrt C\,K^3M^2},
\]
where $C$ is the constant in \eqref{spreadF}. We may assume that $C\ge16$. Let $\Gamma$ be a pilot set of rate $\beta$, and let $I$ be its complement. For $t=1,2,3$ let $\chi_t$ be an array of $N$ independent bits that equal one with probability $1-\gamma$, independent of each other and of $\Gamma$. A position of $I$ stays missing after round $t$ if its bits in the first $t$ rounds are all one. Let $I_*$ be the set of positions missing after round three. The other positions are revealed. Their expected number is $N(1-p(1-\gamma)^3)$, which is smaller than $bN$ by a fixed proportion of $N$, while $\Omega_0$ has $m-\lceil N/\ell\rceil=(b+o(1))N$ positions. So, with probability tending to one, this design can be realized with positions of $\Omega_0$, in such a way that $\Gamma$ is the pilot set drawn in Step~2: draw the sizes of the pilot set and of the three groups revealed later from the multinomial law, and fill them from a random ordering of $\Omega_0$. This does not determine the bits of $\chi_t$ at positions that are in $\Gamma$ or were revealed in an earlier round, and we draw those independently. Positions of $\Omega_0$ that are not used are treated as missing in the proof, which only makes $I_*$ larger.

\begin{lemma}[Missing entries see the normal directions]\label{normalgap}
Assume \cite[Theorem 1.1]{Bl}. With probability tending to one, \eqref{gap} holds.
\end{lemma}
\begin{proof}
We first look at the entries of $\mathcal B$ as a matrix of order $N$. The map $H\mapsto P_jHQ_j$ has the entries $(P_j)_{ac}(Q_j)_{db}$, and $P_j-\alpha_jI$ and $Q_j-\alpha_jI$ have entries $O(\mu_n/\sqrt n)$. The entries of the maps that involve $\Psi_j$ are products of two entries of $\Psi_j$, divided by $m_j$ in the last sum of \eqref{normal}. So $\mathcal B$ differs from $(\alpha_0^2+\frac12\sum_j\alpha_j^2)\,\mathrm{Id}$ by a matrix with entries at most $n^{-1/2+o(1)}$. Let $r_0=q_nN-k$ be the rank of $\mathcal B$. Since $r_0/N$ and $\alpha_0^2+\frac12\sum_j\alpha_j^2$ differ by $O(1/n)$, the same is true with $\frac{r_0}N\,\mathrm{Id}$.

Next we pass to a smaller projection, whose rank is a fixed proportion of $N$ away from the number of missing entries and from $N$. Let $r=\lfloor(p+\gamma)N\rfloor$, which is less than $r_0$ for large $n$ because $p+\gamma<q$, and let $P$ be the projection onto a uniformly random subspace of dimension $r$ in the range of $\mathcal B$. The mean of $P$ is $\frac r{r_0}\mathcal B$. Its entries are Lipschitz functions of a Haar matrix of order $r_0$, which we may take of determinant one because $r<r_0$. So by concentration \cite[Theorem 5.17]{Meckes} and a union bound they are within $O(\sqrt{\log n}/n)$ of their means with positive probability. Fix a subspace with this property. It depends on $X$ but not on the sample. The entries of $P$ differ from those of $\frac rN\,\mathrm{Id}$ by at most $n^{-1/2+o(1)}$.

The set $I$ contains each position independently with probability $p$, so with high probability it is contained in a uniformly random set $I'$ of $\lfloor(p+\gamma/2)N\rfloor$ positions. The theorem \cite[Theorem 1.1]{Bl} holds for every sequence of fixed projections with entries of the size just found. With $u=p+\gamma$ and $v=p+\gamma/2$ it says that the compression of $P$ to $I'$ has no eigenvalue zero with high probability, and its least eigenvalue tends to
\[
 \bigl(\sqrt{u(1-v)}-\sqrt{v(1-u)}\bigr)^2=\frac{(u-v)^2}{\bigl(\sqrt{u(1-v)}+\sqrt{v(1-u)}\bigr)^2}\ge\frac{\gamma^2}{16}>g .
\]
Compressing further to $I$ does not lower the least eigenvalue, and $\mathcal B\ge P$.
\end{proof}

For orthogonal matrices an earlier theorem is enough. If $S=I$, then $\mathcal B(H)=\frac12(H+XH^\top X)-\frac1n\langle X,H\rangle X$ has rank $n(n+1)/2-1$, and by \eqref{spreadI} its entries differ from those of half the identity by at most $n^{-1+o(1)}=N^{-1/2+o(1)}$. A theorem of Jiang and Xu \cite[Theorem 4.1]{JX} applies to this projection, and it can be used in place of \cite{Bl} with $P=\mathcal B$. In general, entries of order $n^{-1/2}$ occur, which are too large for that theorem.

\subsection{An approximation with small rows and columns}\label{sec:pilot}

The matrix $A$ must approximate $\Xi$, which depends on $X$ through the singular vectors and through the order and the multiplicities of the singular values. It comes from the iteration \eqref{update}, followed by one more polynomial $f_*$ that turns an approximation of $X$ into one of $\Xi$. We need more than a small average error, namely that no single row or column carries much of it. Write $\|H\|_{\mathrm{rc}}$ for the largest Euclidean length of a row or column of $H$.

\begin{lemma}\label{pilotlem}
The polynomials in the description can be chosen so that, with probability tending to one,
\[
 \|\Xi-A\|_{\mathrm{rc}}\le\eta\qquad\text{and}\qquad\|\Xi-A\|_{\max}\le n^{-1/2+o(1)} .
\]
\end{lemma}
\begin{proof}
In the bases given by the singular vectors $\Xi$ is diagonal, and its coefficient at a singular value $s$ depends only on $s$. The coefficient is constant between consecutive counted values, equals an intermediate number at each $a_j$, and vanishes at zero. The numbers $\theta_j$ converge by \eqref{inside}. The $a_j$ converge to distinct limits, and for large $n$ no other singular value is within $\kappa/2$ of the limit of $a_j$. If $e=1$, no positive singular value is less than $\kappa$, and if $e=0$, the coefficients vanish below $a_k$. So there is a fixed continuous odd function on $[-L,L]$ whose values at the singular values differ from the coefficients by $o(1)$, uniformly. Approximate it by an odd polynomial $f_*$ with rational coefficients, so closely that $\|f_*[X]-\Xi\|_{\op}\le\eta/8$ for large $n$.

Next we choose the filters. The counted values have distinct limits, so $\nu$ has an atom of mass at least $\lim z/n$ at zero and two atoms of mass at least $\lim m_j/(2n)$ for each $j$. Therefore $\sum_x\nu(\{x\})^2\ge q>p$. By Lemma~\ref{room} there is, for every $v>0$, an $r$ with $\rho_r(v)>\bar p=\frac12(p+q)$. With the filters \eqref{filter} and such $r$, \eqref{contract} gives
\[
 v_{i+1}\le\frac{p}{1-p}\Bigl(\frac1{\bar p}-1\Bigr)v_i,
\]
where the factor is less than one. So a fixed number of steps makes the variance as small as we like, and if $m_2(\nu)=0$ no step is needed.

To fix this number, consider a matrix $\widetilde X$ with the same singular values as $X$ and with random singular vectors, and mark by a tilde the matrices that the same definitions and the same polynomials give for it. By Lemma~\ref{transfer} the limit of $\av{f_*[\widetilde Z_T]-f_*[\widetilde X]}^2$ is the one in the reference model at variance $v_T$. It tends to zero with $v_T$, as one sees by expanding the polynomial. Choose $T$ so that the limit is less than $\eta^2/32$. By Lemma~\ref{moments} it depends continuously on the coefficients of the filters, so these can be made rational with a limit below $\eta^2/16$. This completes the description, and $A=f_*[Z_T]$. With probability tending to one $\av{\widetilde A-\widetilde\Xi}\le\frac\eta4+\frac\eta8<\frac\eta2$.

Finally we return to $X$. The coefficients of $\Xi$ have bounded size and bounded total variation along the singular values, so Lemma~\ref{fixedlem} applies to $A-\Xi$. It gives the bound on the entries. It also gives numbers $t_n$ such that, with probability tending to one, the squared lengths of all rows and columns are $t_n+o(1)$, both for $A-\Xi$ and for $\widetilde A-\widetilde\Xi$. In the second case their average is $\av{\widetilde A-\widetilde\Xi}^2\le\eta^2/4$. So $t_n\le\eta^2/4+o(1)$, and all rows and columns of $A-\Xi$ have length at most $\eta$ for large $n$.
\end{proof}

\subsection{How the projection spreads an error}

Let $\mathcal J=q_n^{-1}\mathcal B-\mathrm{Id}$. We will correct the error of $A$ in rounds, and each round applies $\mathcal J$ to what is left. If the error could concentrate on a few positions, the next round would fail. The entries of $\mathcal J$ do not exclude this by themselves, because those along a common row or column can be much larger than the others. The proof therefore follows the squares of the entries of the error. Let $\mathcal W$ be the matrix of order $N$ whose entries are the squares of the entries of $\mathcal J$. On average over its random bits, a round applies $\mathcal W$ to these squares, up to a constant factor, and the next lemma shows that two applications of $\mathcal W$ spread them evenly.

\begin{lemma}[Spreading]\label{spread}
For large $n$ the map $\mathcal J$ has norm at most $M$ both as a map in the Frobenius norm and as a map in the operator norm, its entries are at most $n^{-1/2+o(1)}$, and
\[
 \|\mathcal W^2H\|_{\max}\le CM^4\,\frac an
\]
for all nonnegative matrices $H$ with row and column sums at most $a$.
\end{lemma}
\begin{proof}
Call a matrix small if it is $I/n$, or $P_j-\alpha_jI$ or $Q_j-\alpha_jI$ for some $j\ge0$, or $\Psi_j$ or $\Psi_j^\top$ for some $j\ge1$. Small matrices have operator norm at most one, their entries are at most $n^{-1/2+o(1)}$ by \eqref{spreadI}, and the fourth powers of the entries in each row and in each column add up to at most $C/n$ by \eqref{spreadF}.

We first leave out the last sum in \eqref{normal}. Let $\mathcal J'=q_n^{-1}\mathcal B'-\mathrm{Id}$, where $\mathcal B'$ is given by the other terms, and let $\mathcal W'$ be the matrix of the squared entries of $\mathcal J'$. Expand $\mathcal B'$ with $P_j=\alpha_jI+(P_j-\alpha_jI)$ and the same for $Q_j$. Since $q_n=\alpha_0^2+\frac12\sum_j\alpha_j^2+\frac1{2n}\sum_j\alpha_j$, the terms of $\mathcal J'(H)$ that are multiples of $H$ add up to
\[
 \Bigl[q_n^{-1}\Bigl(\alpha_0^2+\tfrac12\sum_{j\ge1}\alpha_j^2\Bigr)-1\Bigr]H=-\frac{\sum_{j\ge1}\alpha_j}{2q_n}\,\Bigl(\frac1nI\Bigr)H .
\]
So $\mathcal J'=\sum_lc_l\mathcal T_l$, where each $\mathcal T_l$ maps $H$ to $FHG^\top$ or to $FH^\top G^\top$, each of $F,G$ is small or the identity, and at least one of them is small. The coefficients satisfy $\sum_l|c_l|\le q_n^{-1}(2k+4)\le M/4$ for large $n$. So $\mathcal J'$ has norm at most $M/4$ in both norms, and its entries are at most $n^{-1/2+o(1)}$.

Let $\mathcal T_l'$ be the map $\mathcal T_l$ with the entries of $F$ and $G$ squared. By the Cauchy--Schwarz inequality the entries of $\mathcal W'$ are at most those of $\frac M4\sum_l|c_l|\mathcal T_l'$. We claim that the entries of $\mathcal T_l'\mathcal T_{l'}'H$ are at most $Ca/n$ for all $l,l'$. This matrix has the form $F_1F_2HG_2^\top G_1^\top$, or the same with $H^\top$, where the four factors are squared small matrices or the identity, and at least two of them are not the identity. All four have row and column sums at most one, hence operator norm at most one. The rows and columns of a squared small matrix have length at most $\sqrt{C/n}$. If $F_1F_2$ and $G_1G_2$ each contain a small factor, then their rows have length at most $\sqrt{C/n}$. Since $\|H\|_{\op}\le a$, every entry of the product is at most $Ca/n$. Otherwise both small factors are on the same side, say in $F_1F_2$, and the other side is the identity. Then the entries of $F_1F_2$ are at most $C/n$, and those of $F_1F_2H$ are at most $C/n$ times a column sum of $H$ or $H^\top$. This proves the claim, and it gives $\|\mathcal W'^2H\|_{\max}\le C(M/4)^4a/n$.

It remains to restore the last sum in \eqref{normal}. Each map $H\mapsto m_j^{-1}\langle\Psi_j,H\rangle\Psi_j$ has norm at most one in both norms, because $\langle\Psi_j,H\rangle\le m_j\|H\|_{\op}$. Its entries are products of two entries of $\Psi_j$ divided by $m_j$, so they are at most $n^{-2+o(1)}$, since $m_j$ is a fixed proportion of $n$. As $k/q_n\le M/4$ for large $n$, the claims about norms and entries of $\mathcal J$ follow. Moreover $\mathcal W\le2\mathcal W'+2\mathcal V$ entry by entry, where the entries of $\mathcal V$ are at most $n^{-4+o(1)}$, and hence
\[
 \mathcal W^2H\le4\bigl(\mathcal W'^2+\mathcal W'\mathcal V+\mathcal V\mathcal W'+\mathcal V^2\bigr)H .
\]
The entries of $H$ add up to at most $na$. The row and column sums of $\mathcal W'$ are at most the square of the norm of $\mathcal J'$ in the Frobenius norm. So the last three terms have entries at most $an^{-3+o(1)}$, and for large $n$ the entries of $\mathcal W^2H$ are at most $5C(M/4)^4a/n\le CM^4a/n$.
\end{proof}

\subsection{Three rounds of correction}

The singular vectors of $X$ are fixed, so they offer no randomness that could make the error of $A$ and the normal directions independent. The randomness comes from the rounds in which the held-back entries are revealed. Put $\zeta_t=(\chi_t-1+\gamma)/\gamma$. The entries of these arrays are independent with mean zero, they are at most $1/\gamma$ in absolute value, and they equal one at every position still missing after round $t$. We need one estimate for random sums.

\begin{lemma}[Random sums]\label{series}
Let $\zeta_\iota$ be independent copies of an entry of $\zeta_t$, let $g_\iota$ be independent standard normal variables, and let $C_\iota$ be fixed matrices, whose number and dimensions are polynomial in $n$. For every norm and every convex nondecreasing function $\psi$ on $[0,\infty)$,
\begin{equation}\label{dom}
 \E\,\psi\Bigl(\Bigl\|\sum_\iota\zeta_\iota C_\iota\Bigr\|\Bigr)\le\E\,\psi\Bigl(K\Bigl\|\sum_\iota g_\iota C_\iota\Bigr\|\Bigr).
\end{equation}
Suppose that $\|\sum_\iota C_\iota C_\iota^\top\|_{\op}\le s^2$ and $\|\sum_\iota C_\iota^\top C_\iota\|_{\op}\le s^2$ for a fixed $s>0$, and that $\sum_\iota\langle C_\iota,Y\rangle^2\le n^{-c}\|Y\|_F^2$ for all $Y$ and a fixed $c>0$. Then $\|\sum_\iota\zeta_\iota C_\iota\|_{\op}\le3Ks$ with probability tending to one, uniformly in the $C_\iota$.
\end{lemma}
\begin{proof}
Subtract an independent copy of each $\zeta_\iota$. The differences are symmetric and at most $1/\gamma$ in absolute value, so by contraction they can be replaced by random signs divided by $\gamma$. Since $\E|g_\iota|=\sqrt{2/\pi}$, Jensen's inequality replaces the signs by $\sqrt{\pi/2}\,g_\iota$, and $\sqrt{\pi/2}<2$. This proves \eqref{dom}. By Bandeira, Boedihardjo and van Handel \cite[Corollary 2.2 and Lemma 2.5]{BBvH}, applied to the symmetric dilation, the Gaussian sum has expected operator norm at most $2s+o(1)$. By the last hypothesis it is a Lipschitz function of the $g_\iota$ with constant $n^{-c/2}$, so it exceeds $\frac94s$ with exponentially small probability in a power of $n$. Apply \eqref{dom} with $\psi(x)=(x-\frac52Ks)_+$ and Markov's inequality.
\end{proof}

We call the larger of the two operator norms in the lemma the variance of the sum, and the least constant $w$ with $\sum_\iota\langle C_\iota,Y\rangle^2\le w\|Y\|_F^2$ for all $Y$ its weak variance. For $\sum_\iota\zeta_\iota r_\iota e_\iota$, where $e_\iota$ is the unit matrix at position $\iota$ and $r$ is a fixed matrix, the variance is $\|r\|_{\mathrm{rc}}^2$ and the weak variance is $\|r\|_{\max}^2$.

\begin{lemma}[Correction]\label{correction}
With probability tending to one there is a matrix $\Delta$ with $\mathcal B(\Delta)=\Delta$ and $\|\Delta\|_{\op}\le\frac18$ such that $\Xi-A+\Delta$ vanishes on $I_*$.
\end{lemma}
\begin{proof}
Condition on $\Gamma$, and assume that the conclusions of Lemmas~\ref{normalgap} and~\ref{pilotlem} hold and that $n$ is large enough for Lemma~\ref{spread}. The three rounds are independent of all this. Let $r_0$ be the matrix that agrees with $\Xi-A$ on $I$ and vanishes on $\Gamma$. For $t=1,2$ let
\[
 E_t=\zeta_t\odot r_{t-1},\qquad\Delta_t=-q_n^{-1}\mathcal B(E_t)=-E_t-\mathcal J(E_t),\qquad r_t=-\mathcal J(E_t),
\]
where $\odot$ is the entrywise product. At a position still missing after round $t$ we have $E_t=r_{t-1}$, so $r_{t-1}+\Delta_t=r_t$ there. By induction $\Xi-A+\Delta_1+\dots+\Delta_t$ agrees with $r_t$ at every position that is still missing after round $t$. Each $\Delta_t$ is in the range of $\mathcal B$.

In the first round, Lemma~\ref{series} gives $\|E_1\|_{\op}\le3K\eta$. The map $q_n^{-1}\mathcal B=\mathrm{Id}+\mathcal J$ has norm at most $1+M\le2M$ by Lemma~\ref{spread}, so $\|\Delta_1\|_{\op}\le6KM\eta$ and $\|r_1\|_{\mathrm{rc}}\le\|r_1\|_{\op}\le3KM\eta$. In the same way $\|E_2\|_{\op}\le9K^2M\eta$ and $\|\Delta_2\|_{\op}\le18K^2M^2\eta$. The weak variances are small enough: each entry of $r_t$ is a sum of independent terms with coefficients of total squared length at most $M^2\|r_{t-1}\|_{\max}^2$, so Hoeffding's inequality gives $\|r_t\|_{\max}=O(\sqrt{\log n})\,\|r_{t-1}\|_{\max}$, and hence $\|r_t\|_{\max}\le n^{-1/2+o(1)}$ for $t\le2$.

After two rounds the error is $r_2$, and it must now be removed completely. By \eqref{gap} we can do this position by position. Let $R_0$ list the entries in $I$, let $G_0=R_0\mathcal BR_0^\top$, and for $\iota\in I$ put $F_\iota=\mathcal BR_0^\top G_0^{-1}R_0e_\iota$. Then $F_\iota$ is in the range of $\mathcal B$, and among the positions in $I$ it is one at $\iota$ and zero elsewhere. The matrix with columns $F_\iota$ has Gram matrix $G_0^{-1}\le g^{-1}$, so $\|F_\iota\|_F^2\le1/g$, and $\sum_\iota\langle F_\iota,Y\rangle^2\le\|Y\|_F^2/g$ for every $Y$. With $Y=xe_j^\top$ or $Y=e_jx^\top$, summing over the $n$ unit vectors $e_j$ gives
\begin{equation}\label{Fsum}
 \sum_\iota F_\iota F_\iota^\top\le\frac ngI,\qquad\sum_\iota F_\iota^\top F_\iota\le\frac ngI .
\end{equation}
Let $\Delta_3=-\sum_{\iota\in I}\zeta_{3,\iota}r_{2,\iota}F_\iota$. Then $\Delta=\Delta_1+\Delta_2+\Delta_3$ is in the range of $\mathcal B$, and $\Xi-A+\Delta$ vanishes on $I_*$. It remains to bound $\|\Delta_3\|_{\op}$. If all $|r_{2,\iota}|$ were at most a small constant times $n^{-1/2}$, then \eqref{Fsum} and Lemma~\ref{series} would do. The bound on $\|r_2\|_{\max}$ misses this by a factor $n^{o(1)}$. Instead we show that the \emph{variances} of the entries of $r_2$ are of the right size, and we use the randomness of the second round.

We first bound the variances. Given $r_1$, the entry of $r_2$ at $\iota$ is the random sum $-\sum_{\iota'}\mathcal J_{\iota\iota'}r_{1,\iota'}\zeta_{2,\iota'}$. Since $r_1=-\mathcal J(\zeta_1\odot r_0)$,
\[
 \sum_{\iota'}\mathcal J_{\iota\iota'}^2r_{1,\iota'}^2=\|\mathcal K_\iota\zeta_1\|^2,\qquad\mathcal K_\iota=\diag(\mathcal J_{\iota\,\cdot})\,\mathcal J\diag(r_0).
\]
The sum of the squared entries of $\mathcal K_\iota$ is the entry at $\iota$ of $\mathcal W^2(r_0\odot r_0)$. The row and column sums of $r_0\odot r_0$ are at most $\eta^2$, so Lemma~\ref{spread} bounds it by $CM^4\eta^2/n$. Moreover $\|\mathcal K_\iota\|_{\op}\le M\max|\mathcal J_{\iota\iota'}|\,\|r_0\|_{\max}\le n^{-1+o(1)}$. For a standard normal vector $\mathbf g$ the norm $\|\mathcal K_\iota\mathbf g\|$ has mean at most $\sqrt C\,M^2\eta/\sqrt n$ and is Lipschitz with constant $\|\mathcal K_\iota\|_{\op}$. Apply \eqref{dom} with $\psi(x)=e^{\lambda x}$ and optimize over $\lambda$. For each $\iota$ the bound $\|\mathcal K_\iota\zeta_1\|\le\frac54\sqrt C\,KM^2\eta/\sqrt n$ fails with probability at most $\exp(-n^{1-o(1)})$. So with probability tending to one
\begin{equation}\label{rowvar}
 \max_\iota\sum_{\iota'}\mathcal J_{\iota\iota'}^2r_{1,\iota'}^2\le\tfrac{25}{16}\,CK^2M^4\,\frac{\eta^2}n .
\end{equation}

To use this, consider the wide matrix $\mathcal F=[\,r_{2,\iota}F_\iota\,]_{\iota\in I}$, with $|I|$ blocks side by side. Given $r_1$ it is a random sum in the bits of round two. To find its variance, replace $\zeta_2$ by a standard normal array. Then $r_2$ becomes a Gaussian vector whose covariance $\Sigma$ has diagonal entries at most $\frac{25}{16}CK^2M^4\eta^2/n$ by \eqref{rowvar} and satisfies $\|\Sigma\|_{\op}\le M^2\|r_1\|_{\max}^2$. By \eqref{Fsum}, $\E\mathcal F\mathcal F^\top=\sum_\iota\Sigma_{\iota\iota}F_\iota F_\iota^\top\le\frac{25}{16}CK^2M^4\eta^2/g$. For a vector $(x_\iota)$ in blocks,
\[
 \E\Bigl\|\sum_\iota r_{2,\iota}F_\iota x_\iota\Bigr\|^2\le\|\Sigma\|_{\op}\sum_\iota\|F_\iota x_\iota\|^2\le\frac{\|\Sigma\|_{\op}}g\sum_\iota\|x_\iota\|^2,
\]
which tends to zero, and the weak variance is also at most $\|\Sigma\|_{\op}/g$. So Lemma~\ref{series} gives $\|\mathcal F\|_{\op}\le\frac{15}4\sqrt C\,K^2M^2\eta/\sqrt g$. The same bound holds for $[\,r_{2,\iota}F_\iota^\top\,]_\iota$. The squares of these two norms bound the variance of the random sum $\Delta_3$ given $r_2$, and its weak variance is at most $\|r_2\|_{\max}^2/g$. By Lemma~\ref{series} once more, $\|\Delta_3\|_{\op}\le\frac{45}4\sqrt C\,K^3M^2\eta/\sqrt g$. Altogether, since $\sqrt C\ge4$,
\[
 \|\Delta\|_{\op}\le\frac{6+18+45}4\cdot\frac{\sqrt C\,K^3M^2\eta}{\sqrt g}=\frac{69}{600}<\frac18 .\qedhere
\]
\end{proof}

\subsection{Proof of the theorems}\label{sec:compute}

\begin{proof}[Proof of Theorems~\ref{th:convex} and~\ref{th:isolated}]
We first prove Theorem~\ref{th:isolated}. The algorithm does not depend on $X$ or $m$. So for uniformity it is enough to choose for each $n$ a matrix $X$ and a number $m$, among those allowed, for which the probability of failure is within $1/n$ of its supremum, and to show that it tends to zero for this sequence. Consider first a subsequence of the kind fixed in Section~\ref{sec:corners}. The description chosen there and in Lemma~\ref{pilotlem} is among the first $n$ for large $n$. By Lemma~\ref{pilotlem} and the bound on the size of $\Omega_0$ it is not skipped, with probability tending to one. By Lemmas~\ref{normalgap} and~\ref{correction} the hypotheses of Lemma~\ref{cert} hold with probability tending to one, and then the solution of its program is $X$. Hence, along the whole sequence, $X$ is among the solutions computed in Step~2 with probability tending to one. All solutions depend only on $\Omega_0$, the entries of $X$ in $\Omega_0$ and independent random choices. So Lemma~\ref{choose} applies, and it gives the conclusion for all $\eps\in(0,1)$ simultaneously.

Theorem~\ref{th:convex} for fixed $X$ is the case described after Theorem~\ref{th:isolated}. If $U$ and $V$ are random, then $X$ is evenly spread with probability tending to one by Lemma~\ref{flat}, with $C=16$ and $\mu_n=O(\sqrt{\log n})$. Given $X$ the set $\Omega$ is still uniformly random, so the uniform statement for fixed matrices applies.

It remains to compute the approximations $\widehat Y$. Let $Y_0$ be the matrix that has the revealed entries at the positions in $\Omega_0$ and zeros elsewhere. By the checks in Steps~1 and~2, $\|Y_0\|_F\le n^2$ and $\|A\|_F\le n^2$. For large $n$ the function $f$ is Lipschitz with constant $n^2$ in the Frobenius norm, since $\|Y\|_{(r)}\le\sqrt n\,\|Y\|_F$ and a description among the first $n$ has $O(\log n)$ terms. If $H$ vanishes on $\Omega_0$, then $\|Y_0+H\|_F^2=\|Y_0\|_F^2+\|H\|_F^2$, and therefore
\[
 \mathcal L(Y_0+H)-\mathcal L(Y_0)\ge-2n^2\|H\|_F+\frac{\|H\|_F^2}{2n^2} .
\]
So the minimizer is within $4n^4$ of $Y_0$, and on the ball of this radius $\mathcal L$ varies by $O(n^6)$. A subgradient of $\mathcal L$ can be read off from a singular value decomposition. By the standard analysis of the ellipsoid method \cite[Theorem 2.4]{Bub}, $O(N^2\log(n/\tau))$ steps of polynomial cost give a point at which $\mathcal L$ exceeds its minimum by at most $\tau^2/(2n^2)$. Since $\mathcal L$ is strongly convex with constant $1/n^2$, this point is within $\tau$ of the minimizer. The other steps of the algorithm have polynomial cost, and $\tau=\eps/n^2$.
\end{proof}

Like the algorithm of Section~\ref{sec:algo}, this one is a proof of principle. It succeeds only once the list is long enough to contain a good description, and we have no practical bound on the place of the first one.

Corollary~\ref{unknownrank} asks the positive singular values to stay away from zero. We expect that a vanishing proportion of small ones does no harm, because it hardly affects the convex program or the approximation $A$. The selection step, however, uses the gap next to a repeated singular value, and we have not carried out the extension.

\section{Open questions}\label{sec:open}

The first question is whether exact recovery is efficient for every list of singular values. Theorem~\ref{th:exact} needs no separation, but Theorem~\ref{th:isolated} gives credit only for repeated singular values that keep a fixed distance from the others. If half of the singular values are $1$ and the other half are $1+1/n$, then, with probability tending to one, any fixed fraction of the entries above $3/4$ determines $X$ among the matrices with these singular values, and we know of no efficient way to find it. The algorithm of Theorem~\ref{th:convex} also compares multiplicities and so relies on exact data. Can $X$ still be found exactly, in polynomial time and near the count $D$, if a few of the revealed entries are wrong?

A second question concerns the width of the transition. Theorem~\ref{th:exact} does not say what happens between $D$ and $D+\delta n^2$ entries. Every row and column must contain enough entries, so when $D$ is close to $n^2$ or the singular values are special the answer may depend on more than a count. For approximate recovery we have no rate of convergence.

A third question is about particular matrices. Theorem~\ref{th:exact} uses random singular vectors. Theorem~\ref{th:convex} finds a given Hadamard matrix, divided by $\sqrt n$, from slightly more than half of its entries, but it does not say that no other orthogonal matrix has the same revealed entries. Is the matrix determined among all orthogonal matrices by a random set of slightly more than half of its entries? For a fixed matrix of this kind the argument of Section~\ref{sec:exact} gives only local uniqueness.

Finally, we have treated only square real matrices. For rectangular matrices the formula of He et al.\ \cite{He} suggests the threshold for approximation, and the speeds of the corresponding orbit suggest the exact one.

\section*{Formal verification}
Theorem~\ref{th:exact}, Theorem~\ref{th:approx}(b) and Lemma~\ref{pivots} are also proved in Lean~4 with the library Mathlib. The other theorems are not. The files are in the folder \texttt{lean} of the release repository. They have no unproved steps and use only the three standard axioms of Lean. The README of the repository says for each numbered result of this paper what is formalized.

The formal proofs follow the outlines given above, and some steps are done differently. In Theorem~\ref{th:exact}(a) the countable cover by charts is replaced by coordinates near each pair $(U,V)$ and an average over the orthogonal group. In Theorem~\ref{th:exact}(b) condition~\eqref{local} is checked at specially built matrices instead of a random one, a packing argument replaces the analytic maps of Lemma~\ref{branch}, and the two angles of rotation run over a grid of nine points. In Theorem~\ref{th:approx}(b) there is one guess, and the accuracy $\eps$ is fixed while $n$ grows. A factor $C^N$ is then harmless, one threshold separates fast directions from slow ones, and Lemmas~\ref{image} and~\ref{jac} are not needed.

\section*{Role of AI}
AI assisted the derivations, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/matrix-recovery-orbit-dimension}} on December 26, 2026, at 18:06 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25664659}{doi:10.5281/zenodo.25664659}, was registered the same minute. It contains every result stated here. Version 1.1.0 was released on December 27, 2026, at 09:46 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25682922}{doi:10.5281/zenodo.25682922}, was registered at 09:47 UTC. It adds the proofs in Lean~4, the section on them and the last sentence of the abstract. No theorem or proof in the paper changed. This copy differs from it only in the version line and this section.

\appendix
\section{Successive pivots}\label{app:pivots}
Here we prove Lemma~\ref{pivots}. The idea of following a projection while coordinates are deleted one at a time is due to Blanchi \cite{Bl}, who uses it to control eigenvalues. We need only that the pivots stay away from zero. For this it is enough to follow a sum of powers of the entries, in which the diagonal and the off-diagonal entries have different exponents, and to show that it grows by a factor of at most $1+O(1/j)$ when the current order is $j$. Put $\gamma=c/2$. The letters $Y$, $Z$ and $H$ stand for numbers in this appendix.

\begin{proof}
Let $Q$ be the current matrix, which is $P$ at the start, and let $j$ be its order. The next index $l$ is uniform among the $j$ that remain. When $Q_{ll}>0$, put
\[
 Q'_{ih}=Q_{ih}-Q_{il}Q_{lh}/Q_{ll},\qquad i,h\ne l .
\]
This subtracts from $Q$ the orthogonal projection onto the line of $Qe_l$ and then removes a zero row and column. Hence the next matrix is a projection whose rank is lower by one. By the formula for Schur complements, $Q_{ll}$ is the ratio of the next principal minor to the preceding one, so we must bound the diagonal entries from below. The ratio $a$ of rank to order and its next value $a'$ are
\[
 a=(r-N+j)/j,\qquad a'=a-(1-a)/(j-1).
\]
During the $k$ steps $a\ge2\gamma$, and $j$ is at least a fixed multiple of $N$.

Write $u_i=Q_{ii}-a$, let $q=16$ and $s=q+2$, and measure the distance of $Q$ from its mean by
\[
 Y=\sum_i |u_i|^q,\qquad Z=\sum_{i\ne h}|Q_{ih}|^s,\qquad H=Y+Z .
\]
Stop the process, and keep the value of $H$, as soon as $\max_i|u_i|\ge\gamma$. Before this time all diagonal entries exceed $\gamma$. We show that the next value $H'$ satisfies
\begin{equation}\label{rec}
             \E_j H'\le(1+C_1/j)H+C_1 j^{-q/2},
\end{equation}
where $\E_j$ conditions on the current matrix and past choices. The constant depends only on $C$ and $c$. After the process has stopped the inequality is trivial.

To prove \eqref{rec} we compute the mean change of each entry. Count the deleted row and column with new value zero. Then the off-diagonal entries change by $v_{ih}=-Q_{il}Q_{lh}/Q_{ll}$ for every $l$, including $l=i$ and $l=h$. On the diagonal keep the old error at the deleted index, which only increases $H'$. Then the errors $u_i$ change by
\[
 w_i=\one_{l\ne i}\left(-Q_{il}^2/Q_{ll}+(1-a)/(j-1)\right).
\]
Set $E=Q\,\diag(1/a-1/Q_{ll})_{l=1}^j Q$. Since $Q^2=Q$, summation over $l$ gives exactly
\[
 j\E_j v_{ih}=-Q_{ih}/a+E_{ih},\qquad
 j\E_j w_i=1-a+Q_{ii}-Q_{ii}/a+E_{ii}
            =(1-1/a)u_i+E_{ii}.
\]
The matrix $E$ is small. For $t=q$ and $t=s$,
\[
 \sum_{i,h}|E_{ih}|^t\le \|E\|_{S_t}^t\le C_2Y ,
\]
where $S_t$ is the unnormalized Schatten norm. For the first inequality, bound the sum over each column by a power of its Euclidean norm and apply convexity to the diagonal of $E^\top E$. The second holds because $\|Q\Theta Q\|_{S_t}\le\|\Theta\|_{S_t}$ for diagonal $\Theta$, $|1/a-1/Q_{ll}|\le C|u_l|$ and $|u_l|\le1$.

We insert these means into the elementary inequality
\[
 |x+v|^t\le |x|^t+t|x|^{t-2}xv+
 C_t\left(|x|^{t-2}v^2+|v|^t\right).
\]
By the identities above and Young's inequality, the expected linear terms add up to at most $CH/j$. It remains to bound the two other terms. On the diagonal, first separate the deterministic part of $w_i$, which has size $O(1/j)$. It contributes at most $CY/j+Cj^{-q/2}$, since
\[
 |u_i|^{q-2}j^{-2}\le Cj^{-1}(|u_i|^q+j^{-q/2}).
\]
For the remaining parts we sum over the deleted index $l$ and divide by $j$ at the end. The denominators $Q_{ll}$ are bounded away from zero. On the diagonal we need
\[
 \sum_{i\ne l}\left(|u_i|^{q-2}|Q_{il}|^4+|Q_{il}|^{2q}\right)
 \le C(Y+Z).
\]
In the first term take out a factor $|Q_{il}|^2$, bound the remaining product by $C(|u_i|^q+|Q_{il}|^q)$, and use $\sum_lQ_{il}^2=Q_{ii}\le1$ and $q+2=s$. For the second term use $2q\ge s$.

Off the diagonal, $\sum_l\sum_{i\ne h}|Q_{il}Q_{hl}|^s\le2Z$, because in each term at least one factor is off the diagonal and the $s$th powers in each column add up to at most one. For the terms with $|Q_{ih}|^{s-2}v_{ih}^2$ and $l\ne i$ use
\[
 |Q_{ih}|^{s-2}|Q_{il}|^2|Q_{hl}|^2
 \le C\bigl(|Q_{ih}|^s+|Q_{il}|^s\bigr)|Q_{hl}|^2 .
\]
Summing the first term over $l$ and the second over $h$ gives $O(Z)$, since the squares in each row and column add up to at most one. For $l=i$ interchange $i$ and $h$. This proves \eqref{rec}.

At the start $Y\le C N^{1-q/5}$ and $Z\le C N^{-(s-2)/5}\|P\|_F^2\le C N^{1-q/5}$. The product of the factors $1+C_1/j$ over all steps is bounded, so the expected final value of $H$ is $O(N^{1-q/5}+N^{1-q/2})=O(N^{-11/5})$. If the process was stopped, then $H\ge\gamma^q$. By Markov's inequality this has probability $O(N^{-11/5})$. Otherwise every pivot is at least $\gamma$, which is the claim.
\end{proof}

\section{Room at every noise level}\label{app:room}

This appendix proves Lemma~\ref{room}. We first compute the limits of the pairings that define $\rho_q$. We then prove the inequality for $\int p_v^3$, and finally identify the limit of $\rho_q$.

\subsection{The reference model}

Let $Z=X+G$ be the reference model at variance $v>0$, in coordinates in which $X$ is diagonal, and write $[Z]^{2j+1}=Z(Z^\top Z)^j$. The symmetrized singular law of $Z$ converges in moments to the law with density $p_v$, and
\begin{equation}\label{ibp}
 \ip G{[Z]^{2j-1}}\longrightarrow v\sum_{i=0}^{j-1}m_{2i}(p_v)\,m_{2j-2-2i}(p_v).
\end{equation}
To see this, dilate each matrix $Y$ to the symmetric block matrix with $Y$ and $Y^\top$ off the diagonal, so that normalized pairings of matrices become normalized traces of products. In the Gaussian trace recursion, which the proof of \cite[Lemma 2.8]{MC} gives for bounded deterministic matrices if the normalized traces of all fixed products that occur in it converge, a pairing of two factors $G$ with opposite orientation cuts a trace into two, and pairings with the same orientation vanish in the limit. The two diagonal blocks of an even power have the same trace, and the diagonal blocks of an odd power are zero. So pairing the distinguished $G$ gives \eqref{ibp}. For the law itself, the recursion shows that the Cauchy series at infinity satisfies
\[
 G_v(z)=\int\bigl(z-t-vG_v(z)\bigr)^{-1}\dd\nu(t),
\]
which is the equation of the free convolution of $\nu$ with the semicircle law \cite[Proposition 2.1 and (2.1)]{Cap} and has a unique solution as a series with leading term $1/z$. In particular $m_{2j}(p_v)$ equals $m_{2j}(\nu)$ plus a computable polynomial in $v$ and the lower even moments of $\nu$. For $j=1$ the added term is $v$.

\subsection{The contribution of the atoms}

For $h>0$ put
\[
 K(s,h)=\int\frac{\dd\nu(t)}{(s-t)^2+h^2},\qquad x_h(s)=s+v\int\frac{s-t}{(s-t)^2+h^2}\,\dd\nu(t).
\]

\begin{lemma}\label{atom}
For every compactly supported law $\nu$ and every $v>0$,
\[
 \frac{4\pi^2v}3\int p_v^3=\frac8{\pi v^2}\int_{\R}\int_0^\infty h^2\bigl(vK(s,h)-1\bigr)_+\,\dd h\,\dd s\ \ge\ \sum_x\nu(\{x\})^2,
\]
and the inequality is strict unless $\nu$ is a point mass.
\end{lemma}
\begin{proof}
Let $y(s)>0$ solve $vK(s,y)=1$ where a positive solution exists, and let $y(s)=0$ elsewhere. Biane's parametrization, as recalled in \cite[pp.~8--10]{Cap}, gives an increasing homeomorphism $\psi$ of $\R$ with $p_v(\psi(s))=y(s)/(\pi v)$ and $\psi(s)=x_{y(s)}(s)$ where $y(s)>0$.

For each $h>0$ the bounded open set $E_h=\{s:vK(s,h)>1\}$ equals $\{y>h\}$. At the ends of each of its intervals $y=h$, so the length of the image of the interval under $\psi$ is the increment of $x_h$. Adding over the intervals, which is justified because $\partial_sx_h$ is bounded for fixed $h$, we get
\[
 |\psi(E_h)|=\int_{E_h}\partial_sx_h(s)\,\dd s,\qquad\partial_sx_h=1-vK-vh\,\partial_hK .
\]
Integrate the lengths of these superlevel sets and write $f=vK-1$. Then
\[
 (\pi v)^3\int p_v^3=3\int_0^\infty h^2|\psi(E_h)|\,\dd h=3\int_{\R}\int_0^{y(s)}h^2\bigl(-f-h\,\partial_hf\bigr)\,\dd h\,\dd s .
\]
The region lies within distance $\sqrt v$ of the support of $\nu$, and the bounds $h^2K\le1$ and $h^3|\partial_hK|\le2$ justify the change of order. In each vertical section the boundary term $h^3f$ vanishes at both ends. Integration by parts gives $6\iint h^2f_+$, which proves the identity.

For nonnegative numbers, $(\sum_iu_i-1)_+\ge\sum_i(u_i-1)_+$. Keep finitely many atoms in $K$. By this inequality an atom of mass $w$ contributes at least its own integral, which in polar coordinates around the atom is
\[
 \int_0^\pi\sin^2\vartheta\,\dd\vartheta\int_0^{\sqrt{vw}}(vw-\varrho^2)\varrho\,\dd\varrho=\frac{\pi v^2w^2}8 .
\]
Taking the supremum over finite sets of atoms proves the inequality.

It remains to see that it is strict. If $\nu$ has no atoms, the left side is positive and the right side is zero. Otherwise let $w<1$ be the mass of an atom. In the open half-disk of radius $\sqrt{vw}$ around it, its own term $u=vw/((s-t)^2+h^2)$ exceeds one, so $vK-1$ exceeds $u-1$ by the entire contribution of the rest of $\nu$. This is larger than the sum of the positive parts for the other atoms by a positive amount at every point of the half-disk. For a point mass the computation gives equality.
\end{proof}

\subsection{The limit of the projections}

\begin{proof}[Proof of Lemma~\ref{room}]
Write $p=p_v$, which is bounded with compact support by the parametrization above, and let $\mathcal H(x)=\mathrm{pv}\int p(t)/(x-t)\,\dd t$. For an odd polynomial $f$, symmetrizing gives
\[
 2v\int f\,\mathcal H\,p=v\iint\frac{f(x)-f(t)}{x-t}\,p(x)p(t)\,\dd x\,\dd t,
\]
and by \eqref{ibp} this is the limit of $\ip G{f[Z]}$. To justify the principal value, use the kernel $(x-t)/((x-t)^2+\eta^2)$ and let $\eta\to0$. The limiting inner product of $f[Z]$ and $g[Z]$ is $\int fg\,p$, which is positive definite on polynomials. Odd polynomials are dense in the odd part of $L^2(p)$, and $\mathcal H$ is odd. Hence the limit of $\av{L_q}^2$ increases to $4v^2\int\mathcal H^2p$ as $q\to\infty$.

Now integrate $G_v(x+i\eta)^3$ over the real line. Closing the contour above gives zero. As $\eta\to0$ the boundary values converge to $\mathcal H-i\pi p$ in $L^3$, by the classical theorem on the Hilbert transform. The imaginary part gives $3\int\mathcal H^2p=\pi^2\int p^3$. So $\rho_q(v)\uparrow\frac{4\pi^2v}3\int p_v^3$, and Lemma~\ref{atom} completes the proof. A symmetric point mass is $\delta_0$.
\end{proof}

\section{One sample acts like fresh noise}\label{app:traces}

This appendix proves Lemma~\ref{transfer}. The proof expands traces of the iterates into sums over paths of matrix entries, keeps the terms that survive as $n\to\infty$, and finds that they obey the rules for independent Gaussian matrices as long as the condition \eqref{orth} holds. We use the index estimates of Kline \cite[Lemma 2.2]{MC} for bounded deterministic matrices. Lemmas~\ref{ruleI}--\ref{ruleIII} below extend \cite[Lemmas 2.6--2.8]{MC}, which treat a single deterministic matrix.

Put $p_0=1-\beta$ and $\omega=\sqrt{p_0/\beta}$, and let $\xi$ be the entrywise multiplier $(I-P_\Gamma-p_0I)/\sqrt{p_0\beta}$, whose entries are independent with mean zero and variance one. Then $P_\Gamma/\beta=I-\omega\xi$. In this appendix $\mathsf D$ and $\mathsf E$ denote bounded deterministic matrices in canonical coordinates. They are the edges of the paths. In this appendix a \emph{fixed program} is a fixed number of steps of \eqref{update} with fixed odd polynomials $f_i$.

\subsection{Traces of a fixed program have limits}

\begin{lemma}\label{moments}
For a fixed program and a fixed rate $\beta$, each normalized trace of a compatible product built from $X$, its transpose and the operations in \eqref{update} has a deterministic limit in probability. The limit is a polynomial in finitely many even moments of $\nu$ and in the coefficients of the polynomials $f_i$. This polynomial depends on $\beta$, on the number of steps, on the degrees of the $f_i$ and on the product, but not on $\nu$.
\end{lemma}
\begin{proof}
Expand linear combinations, powers and masks into sums over indices. A mask applied to a product contributes a random bit that depends on the two endpoints of the corresponding part of the path. So every term is a closed cycle of edges $O_i \mathsf{D}_e O_j^\top$ in the two independent Haar bases, with a finite list of marks. Here the $\mathsf{D}_e$ are bounded diagonal matrices. Group the terms according to which vertices of the same type coincide. Within a group the expectation of the mask weight is known: each distinct bit that is required contributes one factor of its probability, and incompatible requirements give zero.

By the index rules \cite[Lemma 2.2]{MC}, only noncrossing partitions contribute at leading order. Their coefficients can be computed as follows. First impose only the equalities that the partition requires, and cut the cycle at the repeated vertices. The result is a tree of cycles, which can be evaluated from the leaves by replacing the diagonal of each Haar-conjugated deterministic product by its normalized trace. Then subtract the contributions of stricter noncrossing identifications, in descending order of coarseness, so that only exact equalities remain. In the end only sums and products of traces of deterministic words occur, with coefficients that do not depend on $\nu$. Each closed word has even length and contributes an even singular moment. For two copies of the trace, the partitions that join the two cycles vanish in the limit, and each remaining term factors, including its mask weights. This gives convergence in probability. The argument allows the same bit to be used several times along a path, and it does not replace the bits by Gaussian variables.
\end{proof}

\subsection{A finite model}

We first suppose that $X$ has finitely many distinct singular values, each at a fixed level with a positive limiting proportion. If zero is not among them, the block of zeros below is omitted. If $X=0$, all iterates vanish and there is nothing to prove. Indices of rows and columns of $X$ are transformed by two independent Haar matrices $O_L$ and $O_R$, and we call the corresponding vertices of a path type $L$ and type $R$. A deterministic edge from type $i$ to type $j$ has the form $O_i\mathsf{D}O_j^\top$ with $\mathsf{D}$ diagonal and constant on blocks. For edges between vertices of the same type, take as a basis the identity and an orthonormal basis of the centered matrices, with inner product $n^{-1}\tr(\mathsf{D}^\top \mathsf{E})$. For edges between different types, take the indicators of the blocks with positive singular value, divided by the square roots of their proportions, and use the transposes for the reverse direction. These spaces are closed under products of compatible edges. If the basis is computed at each $n$ from the actual proportions, by the Gram--Schmidt procedure applied to a fixed list that begins with the identity, then the norms of the edges are bounded and the coefficients of all products converge, because every proportion stays positive. The matrix $X$ belongs to this algebra.

The iteration multiplies matrices and applies the mask $\xi$ to the results. To keep track of this we use words. The empty word stands for the identity on one type. A \emph{reduced word} is a sequence of compatible basis edges, other than the identity, and of letters, in which no two edges are adjacent. A \emph{letter} $[w]$ stands for the mask applied to a word $w$ that leads from one type to the other and is not itself a single letter. Letters are defined recursively, starting from words that are a single edge, and a word that consists of one letter is called \emph{bare}. Transposition reverses a word, transposes its edges and reverses the words inside its letters, so each letter has an adjoint.

Expanding all letters turns a word into a path of deterministic edges, with a \emph{mark} that joins the endpoints of each enclosed word. The matrix $T_w$ is the sum over such paths in which all vertices of the same type, including the endpoints, are distinct. Each path contributes the product of the entries of its edges and one entry of $\xi$ for each mark. Two marks are nested or have disjoint interiors, and no two span the same interval, because the mask is never applied to a single letter. Since the vertices are distinct, the marks of a path use different entries of $\xi$. The empty word is represented by the identity. Leaving out the diagonal of a centered edge between vertices of the same type changes it by $o_{\PP}(1)$ in operator norm. This follows from concentration of Haar measure on each of the two components of the orthogonal group \cite[Theorem 5.17]{Meckes}, since the diagonal entries have the same mean on both.

Three lemmas describe the algebra of the matrices $T_w$. In their proofs we expand a normalized trace over all coincidences among the vertices, and we call a partition \emph{leading} if its contribution is not forced to vanish by the index estimates or by the centering of a mask entry.

\begin{lemma}[Orthogonality]\label{ruleI}
For compatible words $u,w$,
\[
 \ip{T_u}{T_w}\pto \one_{u=w}.
\]
Suppose that a word has two adjacent edges $\mathsf{D},\mathsf{E}$ at one place and is otherwise reduced. Then its sum over paths with distinct vertices changes by $o_{\PP}(1)$ in $\av\cdot$ if the two edges are replaced by the single edge $(\mathsf{DE})^\circ$, expanded linearly in the basis. Here $(\mathsf{DE})^\circ$ is the product $\mathsf{DE}$, minus its normalized trace times the identity if its two end types agree.
\end{lemma}
\begin{proof}
Write the pairing as a trace and orient the two paths in parallel. Since the entries of $\xi$ are centered, each mark needs a partner, which must lie on the other path because the marks of one path use different entries. The common vertices occur in the same order along the two paths, since any inversion would be a crossing. Take the endpoints of the paths and of all marks as anchors. Then the marks on the two paths span the same intervals, with the same nesting. In a reduced word every vertex between two consecutive edges is the endpoint of a mark, since otherwise the two edges would have been adjacent at the level where they first meet. Hence there is one edge between consecutive anchors, and the marks determine the letters of the word, by removing outermost intervals recursively.

Cutting at the common anchors factors the leading term into the pairings of corresponding edges. For two centered edges between vertices of the same type, the missing diagonal contributes $o(1)$. For edges between different types there is no missing diagonal. The result is a product of Kronecker deltas, one for each edge, and it is one exactly when the two words have the same edges and the same marks. The empty word has zero pairing with every other word because the endpoints of a path are distinct. Two copies of the trace have vanishing covariance, because partitions that join them are negligible.

Now suppose that there are two adjacent edges at one place, and so a vertex between two consecutive anchors. Because partitions are noncrossing, this vertex can coincide only with a vertex of the other path between the same two anchors, and vertices of one path are distinct. So the sum over the admissible coincidences between these anchors is the inner product of the two deterministic paths there. For a path of two edges, the requirement that the middle vertex be distinct removes terms that contain the diagonal of a centered edge, and these have vanishing operator norm because the other edge is bounded. If the endpoints have the same type, the requirement that they be distinct removes the diagonal of the product, which differs from its normalized trace times the identity by $o_{\PP}(1)$ in operator norm, again by concentration. Applying this to the three terms of the squared norm of the error proves the second claim, also when the two edges lie inside a letter.
\end{proof}

\begin{lemma}[Multiplication and the mask]\label{ruleII}
Write $\simeq$ for equality of the corresponding matrices up to $o_{\PP}(1)$ in $\av{\cdot}$. Multiplying a word on the left by an edge $\mathsf{D}$, other than the identity, adds $\mathsf{D}$ in front of it, unless the word starts with an edge $\mathsf{E}$, in which case
\[
 \mathsf{D}\,(\mathsf{E}w')\simeq \tau(\mathsf{DE})w'+(\mathsf{DE})^\circ w' .
\]
Here $\tau$ is the normalized trace if the two end types agree and zero otherwise, and linear combinations are expanded linearly. For a letter $y$,
\[
 T_y T_w \simeq T_{yw}+\one_{w=y^\top w'}T_{w'} ,
\]
where the second term is omitted if $w$ does not start with $y^\top$. Multiplication on the right follows by transposition. For every word $w$ between different types that is not bare,
\[
 \xi T_w=T_{[w]},\qquad
 \xi T_{[w]}=T_w+\frac{1-2p_0}{\sqrt{p_0(1-p_0)}}T_{[w]} .
\]
In the last two identities $\xi$ acts entrywise.
\end{lemma}
\begin{proof}
Let the first factor $F$ be an edge or a letter, and multiply it by $T_w$ with $w$ nonempty. The product is a sum over pairs of paths that meet at a common vertex, which we call the seam. The pairs that share no other vertex give the concatenated word, with Lemma~\ref{ruleI} used if two edges meet at the seam. Group the other pairs according to which further vertices coincide. There are finitely many groups, and we find the limit of the squared norm of each with the index rules.

The squared norm is a trace with two halves. On one half, the shared vertices of a leading partition occur in opposite orders on the two sides of the seam, because partitions are noncrossing. Let $x$ be the shared vertex farthest from the seam along the first factor. Between $x$ and its copy on $w$ the path makes a return. The vertices inside the return cannot coincide with vertices outside it, by noncrossing, and none of them equals $x$, because the vertices of each factor are distinct. Suppose that a mark of either factor led from a vertex strictly inside the return to a vertex $o$ strictly outside it. The label of $o$ is not that of $x$, because this factor already contains the label of $x$ at another vertex. The mark could not be paired on the other half, where the label of its inner endpoint does not occur. A partner on this half would belong to the other factor. Then the label of $o$ would occur on both factors, at vertices farther from the seam than $x$ and its copy, against the choice of $x$. So there is no such mark. Every mark within the return has an endpoint strictly inside, since its two endpoints have different types, and so it is paired with a mark of the other factor within the return.

If $F$ is a letter, its outer mark ends at the seam. Its other endpoint must then be $x$, and the mark of $w$ that is paired with it spans the whole part of $w$ inside the return. A larger mark of $w$ would either cross the boundary of the return or span the same interval again. So this part of $w$ is exactly its first letter, and the anchor argument of Lemma~\ref{ruleI} shows that the inner marks agree in reverse order. If $F$ is an edge, there is no mark inside the return, and the part of $w$ inside it is one edge. These are the only overlaps that survive.

Let $J$ be the sum over the pairs of paths with such an overlap, and let $w'$ be the rest of $w$. Cutting off the return at $x$ gives
\[
 \E\ip{J}{T_{w'}}\longrightarrow \gamma,\qquad
 \E\av{J}^2\longrightarrow \gamma^2 .
\]
Indeed the marks in a return are paired with each other with weight one, and each pair of corresponding edges contributes its pairing. The product $\gamma$ of these factors is the limit of $\tau(\mathsf{DE})$ if the return consists of two edges. If it consists of two letters, it is one when they are adjoint to each other and zero otherwise. In the squared norm the two returns are cut off separately, which leaves the squared norm of $T_{w'}$, whose limit is one. This also holds if $w'$ is empty. So $\E\av{J-\gamma T_{w'}}^2\to0$, while the other groups have vanishing second moment. This proves the two product formulas. If $w$ is empty there is nothing to prove. The formulas for the mask hold exactly, path by path, because a word that is not bare has no mark joining its endpoints, and a standardized Bernoulli variable satisfies the quadratic relation shown.

Finally, errors that vanish in $\av\cdot$ remain small through a fixed number of further operations. Every fixed product of the matrices $T_w$ has bounded normalized Schatten moments of each fixed even order, as one sees by expanding the trace and applying the index bound to each of finitely many partitions. The same is true of the matrices that arise in a fixed program. By interpolation with a higher moment, an error that vanishes in $\av\cdot$ vanishes in every fixed normalized Schatten norm, in probability, and H\"older's inequality for traces allows multiplication by a fixed number of factors. The mask is bounded in $\av\cdot$.
\end{proof}

\begin{lemma}[Gaussian trace calculus]\label{ruleIII}
Consider products of deterministic edges and of matrices $T_y$ for letters $y$. The limits of their normalized traces do not change if the distinct letters are replaced by independent real Gaussian matrices with entries of variance $1/n$, adjoint letters by the transposes, and the edges by their diagonal matrices. Two letters are distinct if the words inside them differ in any edge or mark. A general word must first be written in terms of such products. For example, $T_{yy^\top}\simeq T_yT_y^\top-I$.
\end{lemma}
\begin{proof}
By Lemma~\ref{ruleI} the limit of the normalized trace of a product is the coefficient of the empty word in its expansion. Compute it by applying Lemma~\ref{ruleII} from right to left. An edge multiplies the leading edge of the current word, or is added in front. A letter is added in front, or deletes its adjoint at the front. A letter that was added can be deleted only after everything between it and its partner has been reduced to a multiple of the identity. So the deletions pair equal letters of opposite orientation without crossings. If the product contains a letter, rotate it cyclically so that it begins with one, and sum over the possible partners of this letter. Each choice contributes the product of the coefficients of the empty word for the string between them and for the remaining string. Products of edges alone contribute their normalized trace. The same recursion applies to products of general words, because a reduced word is its first factor times the rest, minus a shorter word if there is a return.

The Gaussian model satisfies the same recursion. Integrate the first Gaussian factor by parts. Its partner must be the same matrix, by independence. A partner that is transposed splits the trace into a product of two normalized traces. A partner of the same orientation gives one unnormalized trace multiplied by $n^{-2}$, which is negligible. Products of normalized traces factor in the limit, because their variances vanish: the operator norms have bounded moments of each fixed order, the gradient of a fixed normalized trace in the matrix entries has expected square $O(1/n)$, and the Gaussian Poincar\'e inequality with variance $1/n$ bounds the variance of the trace by $O(n^{-2})$. The two recursions have the same starting values, so the limits agree.
\end{proof}

\subsection{Proof of Lemma~\texorpdfstring{\ref{transfer}}{on fresh noise}}

Suppose first that $X$ belongs to the finite model. We show by induction that the noise $Z_i-X$ is a linear combination of letters with squared norm $v_i$. For $i=0$ this holds because $Z_0-X=-\omega\xi X$. If it holds for $i$, then by Lemma~\ref{ruleIII} the noise acts as a Gaussian matrix of variance $v_i/n$ per entry. The matrix $f_i[Z_i]-X$ has zero pairing with every combination of letters orthogonal to $Z_i-X$, as one sees by rotating the independent Gaussian matrices, and zero pairing with $Z_i-X$ itself by \eqref{orth}. So its expansion contains no bare word. By Lemma~\ref{ruleII} the mask then turns every word in it into a letter, and
\[
 Z_{i+1}-X=\omega\xi(f_i[Z_i]-X)
\]
is a combination of letters with squared norm $v_{i+1}$. If $v_i=0$ there is no noise, the error $f_i[Z_i]-X$ is a combination of deterministic edges up to $o_{\PP}(1)$ in $\av\cdot$, and the same conclusion holds. With Lemma~\ref{ruleIII} this proves the claim for the finite model.

For general singular values we reduce to this case by matching moments. Fix the number of steps, the polynomials and the trace to be checked. By Lemma~\ref{moments} its limit depends on finitely many moments of $\nu$. The variances $v_i$, the conditions \eqref{orth} and the corresponding trace in the reference model also depend on finitely many moments. The moment curve on $[0,L]$ is compact, so by Carath\'eodory's theorem there is a finitely supported law on $[0,L]$ with the same moments. The finite model with this law satisfies the same conditions \eqref{orth} and has the same limits, so the result for the finite model gives the result for $X$. The size of the smallest weight of the auxiliary law plays no role, because the program is fixed.\qed

\section{A fixed matrix in place of a random one}\label{app:fixed}

This appendix shows that the iteration of Section~\ref{sec:algo} does the same on a fixed matrix with evenly spread singular vectors as on a random one, down to the length of every row and column. The entries of the iterates are sums over paths, and each summand is a product of entries of $X$ and random bits. We sum over the labels along a path one at a time. Some of these sums can be carried out exactly and produce traces, which depend only on the singular values. In every other sum the labels repeat so often that it is small, because no entry of the matrices along the path is large. Kline \cite[Section 2]{SI} proved this for computations that involve only the two singular spaces of a matrix and the partial isometry between them. We follow that argument and extend it to matrices with any number of distinct singular values.

\begin{lemma}[A fixed matrix behaves like a random one]\label{fixedlem}
Let $X$ be a fixed matrix with singular values $s_i\le L$ that satisfies \eqref{spreadI}. Fix a rate $\beta\in(0,1)$ and odd polynomials $f_0,\dots,f_{T-1}$ and $f_*$, and run the iteration \eqref{update} with a pilot set of rate $\beta$. Let $h$ be a function on the set of singular values with $h(0)=0$, whose size and total variation are bounded by a constant, and put
\[
 Y=f_*[Z_T]-\sum_{s>0}h(s)\Psi_s .
\]
There are numbers $t_n$, which depend only on $n$, $S$, $\beta$, $h$ and the polynomials, such that with probability tending to one the squared length of every row and of every column of $Y$ is within $o(1)$ of $t_n$, and $\|Y\|_{\max}\le n^{-1/2+o(1)}$. If $U$ and $V$ are random, the same is true with the same numbers $t_n$.
\end{lemma}

The last statement follows from the others. By Lemma~\ref{flat}, random singular vectors satisfy \eqref{spreadI} with probability tending to one, with $\mu_n$ of order $\sqrt{\log n}$. The bounds below depend on $X$ only through $L$ and $\mu_n$, so we may condition on $U$ and $V$. For the rest of the appendix $X$ is fixed. We may assume that $\mu_n\ge1$, and we write $\delta_n=\mu_n/\sqrt n=n^{-1/2+o(1)}$.

\subsection{Matrices along a path}

An index of a row of $X$ and an index of a column of $X$ are labels of two different \emph{types}. Let $g$ be a function on the set of singular values, with zero included. It defines the matrices
\[
 \sum_sg(s)P_s,\qquad\sum_sg(s)Q_s,\qquad\sum_{s>0}g(s)\Psi_s
\]
and the transpose of the last one. For the last two we require $g(0)=0$. We call these matrices \emph{edges} with coefficients $g$. The first two connect labels of the same type and the last two connect labels of different types. A product of compatible edges with coefficients $g$ and $g'$ is an edge with coefficients $gg'$. We consider only edges whose coefficients have size and total variation bounded by a constant, where the variation is taken along the singular values in increasing order, beginning with zero. Products keep this property, with another constant. The matrix $X$ is an edge with $g(s)=s$. The normalized trace of an edge between labels of the same type is $\sum_sg(s)m_s/n$, where $m_s$ is the multiplicity of $s$, and it does not depend on the singular vectors.

The entries of an edge are $O(\delta_n)$, except for those on the diagonal of an edge between labels of the same type, which differ from the normalized trace by $O(\delta_n)$. Indeed, for $s>0$ the sums of $P_{s'}-\frac{m_{s'}}nI$, of $Q_{s'}-\frac{m_{s'}}nI$ and of $\Psi_{s'}$ over all $s'\ge s$ are twice the blocks of $\Pi_J-\frac{\operatorname{rank}\Pi_J}{2n}I$ for $J=[s,\infty)$. By \eqref{spreadI} their entries are at most $2\delta_n$. Summation by parts gives the claim for the sum over the positive singular values, however many there are, and $J=\{0\}$ gives it for the term with $s=0$.

We need a slightly larger class. Let $\mathcal M$ consist of the sums of an edge and a matrix of operator norm $O(\delta_n)$, with constants that may grow a bounded number of times. Products of compatible members of $\mathcal M$ belong to $\mathcal M$. If a member connects labels of the same type, then its diagonal part is, up to an error $O(\delta_n)$ in operator norm, the normalized trace of its edge times the identity, and this belongs to $\mathcal M$ too. All other entries of members of $\mathcal M$ are $O(\delta_n)$.

\subsection{Means}

Expand all polynomials and masks in the definition of $Y$. A mask is applied to a matrix whose rows and columns have different types, and it multiplies the entry at a position by a bit that depends on the position. So the entry of $Y$ at $(a,b)$ is a linear combination of boundedly many sums of the following kind, with bounded coefficients. There is a path from a vertex with label $a$ to a vertex with label $b$ whose edges are $X$, $X^\top$ or $\sum_{s>0}h(s)\Psi_s$, and certain pairs of vertices of different types are marked. The sum extends over all labels of the inner vertices. The summand is the product of the corresponding entries of the edges and of the bits at the marked pairs, where a bit is one if the position belongs to $\Gamma$ and zero otherwise.

Fix $a$. The entry of $YY^\top$ at $(a,a)$ is a combination of such sums over closed paths, or cycles, through a vertex with label $a$, the \emph{root}. We sort the terms according to which vertices of the same type have equal labels. This divides the vertices into classes. For a given division the mean of the product of the bits is a constant, namely $\beta$ to the number of distinct marked pairs of classes. What remains is a sum
\begin{equation}\label{cyc}
 \sum\ \prod_eM_e(x_e,x_e')
\end{equation}
over the labels of all classes except that of the root, where different classes of the same type must have different labels, $M_e\in\mathcal M$ is the edge number $e$ of the cycle, and $x_e,x_e'$ are the labels of its ends.

We simplify \eqref{cyc} by two operations, for as long as one of them applies.
\begin{enumerate}
\item[(i)] If two neighboring vertices are in the same class and the cycle has more than one edge, replace the edge between them by its diagonal part, multiply this into the next edge, and merge the two vertices. The cycle loses one edge.
\item[(ii)] If a class other than that of the root has only one vertex, sum over its label. The sum over all labels of its type multiplies the two edges at the vertex. From it we subtract, for every other class of the same type, the sum in which the vertex joins that class. In each of these terms there is one class fewer, and there are not more edges.
\end{enumerate}
After boundedly many operations two kinds of terms remain. The first is a single edge from the root to itself. It contributes the normalized trace of an edge, up to $O(\delta_n)$. The second is a cycle to which neither operation applies. Let it have $v$ classes and $l$ edges. Every class except that of the root has at least two vertices, so $l\ge2v-1$. Neighboring vertices are in different classes, so all entries in the product are $O(\delta_n)$, and the term is at most
\[
 n^{v-1}\,O(\delta_n)^l\le n^{v-1-l/2+o(1)}\le n^{-1/2+o(1)} .
\]
Since the operations depend only on the division into classes, the terms of the first kind add up to a number that is determined by $S$, $h$, $\beta$ and the polynomials. It is the same for all roots. We take it as $t_n$, and obtain
\[
 \E(YY^\top)_{aa}=t_n+n^{-1/2+o(1)}\qquad\text{uniformly in }a .
\]
The same argument applies to $(Y^\top Y)_{bb}$. Since $YY^\top$ and $Y^\top Y$ have the same trace, the number for the columns differs from $t_n$ by at most $n^{-1/2+o(1)}$.

\subsection{Fluctuations}

The variance of $(YY^\top)_{aa}$ is a combination of sums over pairs of cycles with the same root. We now divide the vertices of both cycles together into classes. The covariance of the two products of bits is bounded, and it vanishes unless some marked pair of the first cycle and some marked pair of the second have the same labels. So we need only divisions in which at least one class of each type meets both cycles. Apply operations (i) and (ii) to the two cycles, where a class is summed in (ii) only if it has a single vertex in both cycles together. A class that meets both cycles has more than one vertex, so (ii) does not remove it, and (i) leaves at least one of its vertices in each cycle. Hence at the end there is still a class of each type that meets both cycles. In particular neither cycle has shrunk to a single edge, and neighboring vertices are in different classes. Every class has at least two vertices, the class of the root included, so the two cycles have $l\ge2v$ edges in all. Each of these boundedly many terms is at most $n^{v-1}\,O(\delta_n)^l\le n^{-1+o(1)}$, and therefore
\[
 \operatorname{Var}(YY^\top)_{aa}\le n^{-1+o(1)} .
\]
For $\E Y_{ab}^2$ we join two paths from $a$ to $b$ into one cycle and never sum the classes of $a$ and $b$. These have different types, so they are different, and at the end every other class has at least two vertices. Hence $l\ge2(v-2)+2$, each term is at most $n^{v-2}\,O(\delta_n)^l$, and $\E Y_{ab}^2\le n^{-1+o(1)}$. Columns are treated in the same way.

It remains to pass from second moments to all rows, columns and entries at once. Both $Y_{ab}$ and $(YY^\top)_{aa}$ are polynomials of bounded degree in the independent bits of $\Gamma$. For such a polynomial $F$ of degree $k$ and every fixed integer $r\ge1$,
\begin{equation}\label{hyper}
 \E F^{2r}\le C_{r,\beta}^{kr}\,(\E F^2)^r .
\end{equation}
To see this, let $\zeta$ be a bit of $\Gamma$, centered and divided by its standard deviation. For real $x,y$ the expansion of $\E(x+y\zeta)^{2r}$ begins with $x^{2r}$ and has no term that is linear in $y$. For odd $j\ge3$ we have
\[
 2|x|^{2r-j}|y|^j\le|x|^{2r-j+1}|y|^{j-1}+|x|^{2r-j-1}|y|^{j+1},
\]
so the terms with odd powers of $y$ can be absorbed into those with even powers from $y^2$ on, at the cost of larger coefficients. Hence there is a constant $C_{r,\beta}\ge1$ with
\[
 \E(x+y\zeta)^{2r}\le x^{2r}+C_{r,\beta}\sum_{i=1}^rx^{2r-2i}y^{2i}\le(x^2+C_{r,\beta}\,y^2)^r .
\]
Write $F=F_0+\zeta F_1$, where $F_0,F_1$ do not involve $\zeta$ and $F_1$ has degree at most $k-1$. The inequality just proved and the triangle inequality in $L^r$ give
\[
 (\E F^{2r})^{1/r}\le(\E F_0^{2r})^{1/r}+C_{r,\beta}(\E F_1^{2r})^{1/r},
\]
and since $\E F^2=\E F_0^2+\E F_1^2$, \eqref{hyper} follows by induction on the number of bits.

Now fix $c>0$ and choose $r$ with $rc>2$. By \eqref{hyper} and Markov's inequality each of the events $|Y_{ab}|>n^{-1/2+c}$ and $|(YY^\top)_{aa}-\E(YY^\top)_{aa}|>n^{-1/2+c}$ has probability at most $n^{-2rc+o(1)}\le n^{-3}$ for large $n$, and so has the corresponding event for each column. There are at most $n^2+2n$ of these events. Since $c$ was arbitrary, this proves Lemma~\ref{fixedlem}.

\end{document}